\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{cite}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=green!45!black,urlcolor=blue!55!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage{keytheorems}

\newkeytheorem{theorem}[name=Theorem,numberwithin=section]
\newkeytheorem{proposition}[name=Proposition,numberlike=theorem]
\newkeytheorem{lemma}[name=Lemma,numberlike=theorem]
\newkeytheorem{corollary}[name=Corollary,numberlike=theorem]
\newkeytheorem{definition}[name=Definition,numberlike=theorem,style=definition]
\newkeytheorem{remark}[name=Remark,numberlike=theorem,style=remark]
\newkeytheorem{example}[name=Example,numberlike=theorem,style=definition]
\newtheorem*{claim}{Claim}
\newenvironment{claimproof}
  {\begin{proof}[Proof of the claim]}
  {\end{proof}}

\numberwithin{equation}{section}
\allowdisplaybreaks

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\ent}{ent}
\DeclareMathOperator{\RIS}{RIS}
\DeclareMathOperator{\spn}{sp}
\DeclareMathOperator{\res}{res}        
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\coo}{c_{00}}              
\newcommand{\coop}{c_{00}^{+}}         
\newcommand{\cP}{\mathcal{P}}          
\newcommand{\EC}{\mathrm{EC}}
\newcommand{\leB}{\le_{\mathrm{B}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\dfc}{\Delta}              

\title[A non-locally compact abelian Polish group with essentially countable actions]{A non-locally compact abelian Polish group whose Borel actions are all essentially countable}
\DeclareRobustCommand{\producedby}{{\normalfont\small\itshape Produced by AI under the direction of}\vadjust{\vskip 5pt}}
\author[Konstantin Slutsky]{\producedby\\ Konstantin Slutsky}
\date{}

\begin{document}

\begin{abstract}
We show that there is a non-locally compact abelian Polish group all of whose Borel actions on standard Borel spaces have essentially countable orbit equivalence relations and admit countable complete Borel sections. This answers a question of Kechris. The group is the quotient, by a discrete subgroup, of the quasi-Banach space constructed by Kalton in his solution of the basic sequence problem. The proof has two parts. First, we characterize the abelian Polish groups that have a Borel action whose orbit equivalence relation is not essentially countable as those carrying a continuous invariant pseudo-length of a special kind. Second, we show that Kalton's space carries no such pseudo-length that is nonzero on its distinguished line, which we derive from an estimate for the quasi-linear functional that defines the space. We also show that an abelian Polish group is locally compact if and only if all its Borel actions admit complete Borel sections that are lacunary with respect to a single neighbourhood of the identity.
\end{abstract}

\maketitle

\begin{center}
\begingroup
\setlength{\fboxsep}{9pt}
\fbox{\begin{minipage}{0.92\textwidth}
\small
\textbf{Use of AI.}
The statements, proofs and text of this paper were produced by frontier AI
models of OpenAI, Anthropic and Google, accessed through Codex, Claude Code
and Antigravity.
Konstantin Slutsky organized and edited this work and claims no mathematical
contributions.
\end{minipage}}
\endgroup
\end{center}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
\label{sec:intro}

Let $G$ be a Polish group acting in a Borel way on a standard Borel space $X$, and let $E_G^X$ be the orbit equivalence relation of the action. A \emph{countable complete Borel section} for the action is a Borel set $C\subseteq X$ that meets every orbit in a nonempty countable set. The orbit equivalence relation is \emph{essentially countable} if it is Borel reducible to a Borel equivalence relation with countable classes (\cref{sec:actions-background}). An action that admits a countable complete Borel section and has a Borel orbit equivalence relation is essentially countable, and its study reduces in many respects to the theory of countable Borel equivalence relations~\cite{Kechris2024}.

Kechris proved that every Borel action of a locally compact Polish group admits a countable complete Borel section, and consequently has an essentially countable orbit equivalence relation (see~\cite[Theorem~1.1 and Corollaries~1.2 and~1.3]{Kechris1992}; for another proof of essential countability see~\cite{HallbackMalickiTsankov2023}). He asked whether this property characterizes locally compact groups~\cite[p.~286]{Kechris1992} (see also~\cite[Problem~1.2]{KMPZ2022} and~\cite[Problem~4.16]{Kechris2024}). We say that a Polish group $G$ has property $\EC(G)$ if every Borel action of $G$ on a standard Borel space has an essentially countable orbit equivalence relation (\cref{def:ec}). An essentially countable orbit equivalence relation is Borel, and Borel orbit equivalence relations are idealistic~\cite[p.~285]{Kechris1992}, so it admits a countable complete Borel section (see~\cite[Theorem~4.6]{Kechris2024}). Hence a non-locally compact group with property $\EC(G)$ answers the question both in terms of essential countability and in terms of countable sections.

The answer is known to be positive for many classes of groups. Thompson showed that a Polish group $G$ with $\EC(G)$ admits a compatible complete left-invariant metric~\cite{Thompson2006}. Together with a theorem of Zielinski (see~\cite[Corollary~17]{Zielinski2021}), this gives a positive answer for locally Roelcke precompact groups. Kechris, Malicki, Panagiotopoulos and Zielinski~\cite{KMPZ2022} proved that $\EC(G)$ fails for every non-locally compact Polish group $G$ that is isomorphic to a closed subgroup of the isometry group of a locally compact separable metric space~\cite[Theorem~1.3]{KMPZ2022}, in particular for every non-locally compact non-archimedean Polish group, and, as a variant of a theorem of Solecki~\cite{Solecki2000}, showed that every infinite-dimensional separable Banach space has a continuous action on a Polish space whose orbit equivalence relation is Borel and not essentially countable~\cite[Theorem~1.4]{KMPZ2022}. Further classes of groups are treated in~\cite{Malicki2016,AvrahamReemRoy2025}. For actions of tsi Polish groups, a class that contains all abelian Polish groups, Greb\'ik characterized the essentially countable orbit equivalence relations among the Borel ones that are classifiable by countable structures~\cite{Grebik2021tsi}.

\subsection{Main results}
\label{sec:intro-results}

We show that the answer to the question of Kechris is negative. Our example is a quotient of the quasi-Banach space $Y$ that Kalton constructed in his solution of the basic sequence problem~\cite{Kalton1995}. This space contains a line $L$ such that $Y/L$ is isomorphic to $\ell^1$, and we write $\pi\colon Y\to\ell^1$ for the corresponding quotient map. The space $Y$ is the completion of $\R\oplus\coo$, where $\coo$ is the space of finitely supported real sequences, with respect to the quasi-norm
\[
N(\alpha,u)=\abs{\alpha-\Phi(u)}+\norm{u}_1 ,
\]
where $\Phi\colon\coo\to\R$ is a certain homogeneous functional that is far from being linear. The definitions of $\Phi$ and $Y$ are recalled in \cref{sec:kalton}.

\getkeytheorem{thm-main}

The groups $Y/D$ are abelian. The additive group of $Y$ itself does not have property $\EC(Y)$: by~\cite[Theorem~1.4]{KMPZ2022}, there is a Polish $\ell^1$-space whose orbit equivalence relation is Borel and not essentially countable, and $Y$ acts on it through $\pi$ with the same orbits. Dividing by a subgroup $D$ with $\pi(D)$ dense destroys this map onto $\ell^1$, while a discrete $D$ leaves the local structure of $Y$ unchanged.

The proof of \cref{thm:main} has a descriptive set-theoretic part and an analytic part. The first part is a criterion for $\EC(G)$ that applies to all abelian Polish groups. It is a modification of the method that Kechris, Malicki, Panagiotopoulos and Zielinski~\cite{KMPZ2022} used to show that $\EC(G)$ fails for every infinite-dimensional separable Banach space $G$, and it follows their ideas closely. The main change is that the norm metric is replaced by a continuous invariant pseudo-length, which may vanish on a nontrivial subgroup and whose topology may be strictly coarser than the topology of $G$. The criterion is stated in terms of continuous invariant pseudo-lengths $\ell$ on $G$, that is, functions $\ell\colon G\to[0,\infty)$ with $\ell(0)=0$, $\ell(-g)=\ell(g)$ and $\ell(g+h)\le\ell(g)+\ell(h)$. We call such a pseudo-length \emph{stormy} if for every open neighbourhood $V$ of $0$ there are an open neighbourhood $W$ of $0$ and a sequence $(g_n)$ in $V$, outside the set $W+\{g : \ell(g)=0\}$, such that $\liminf_n\ell(a+g_n)\ge\ell(a)$ for every $a\in G$ (\cref{def:stormy-length}). The terminology comes from the stormy actions of Hjorth~\cite{Hjorth2005}, which are recalled in \cref{sec:actions}. A continuous action of $G$ on a Polish space is \emph{stormy} if for every nonempty open set $U\subseteq G$ and every point $x$ the map $g\mapsto g\cdot x$ from $U$ onto $U\cdot x$ is not open.

\getkeytheorem{thm-criterion}

The implication from (iii) to (ii) is the construction of~\cite[Section~3]{KMPZ2022}, carried out with a stormy pseudo-length in place of the norm metric of a Banach space. The translation action on $1$-Lipschitz functions, the Baire category argument and the verification of storminess are theirs. We use a countable power of the compact space of $[0,1]$-valued $1$-Lipschitz functions in place of their space of all real-valued $1$-Lipschitz functions. The authors of~\cite{KMPZ2022} asked whether every non-locally compact abelian Polish group admits a compatible invariant metric with the property of the norm metric that their argument uses~\cite[Question~3.4]{KMPZ2022}. For such a metric $d$, the function $g\mapsto d(0,g)$ is a stormy pseudo-length, so \cref{thm:main,thm:criterion} show that the answer is negative (\cref{cor:kmpz}). The new part of \cref{thm:criterion} is the converse implication, from (i) to (iii), and it is the one used in the proof of \cref{thm:main}. It rests on the dichotomy theorem of Hjorth for essential countability~\cite{Hjorth2005}, and it is possible because a stormy pseudo-length need not induce the topology of $G$: the pseudo-lengths produced in its proof measure how far translations move the points of a single orbit.

The analytic part of the proof shows that Kalton's space carries no stormy pseudo-length that is nonzero on the line $L$ (\cref{thm:no-stormy}). This is derived from the following property of the functional $\Phi$. A \emph{block sequence} is a sequence $(u_i)$ of nonzero vectors of $\coo$ such that the support of $u_i$ lies entirely to the left of the support of $u_{i+1}$ for every $i$. For vectors $u_1,\dots,u_n\in\coo$ we write $\dfc_\Phi(u_1,\dots,u_n)=\sum_t\Phi(u_t)-\Phi(\sum_t u_t)$ for the \emph{additivity defect} of $\Phi$, and we call $\norm{u}_1$ the \emph{mass} of $u$.

\getkeytheorem{thm-defect}

Thus $\Phi$ is not additive, even up to a bounded error, on the sums of small total mass of the members of any such block sequence. Kalton proved that $\Phi$ is unbounded on the vectors of $\ell^1$-norm $1$ of every infinite-dimensional subspace of $\coo$~\cite[Theorem~5.1]{Kalton1995}, and deduced, using~\cite[Theorem~2.1]{Kalton1995}, that every closed infinite-dimensional subspace of $Y$ contains the line $L$. In particular, $Y$ has no basic sequence~\cite[Theorem~1.1]{Kalton1995}. \Cref{thm:defect} differs from this result in that it allows only sums of subfamilies of a fixed block sequence, and not arbitrary linear combinations of its members. This restriction is the source of the main difficulty, and \cref{sec:bmd} is devoted to it. The rest of the proof of \cref{thm:defect}, given in \cref{sec:defect}, follows Kalton's argument closely. Within \cref{sec:bmd}, the estimate for the norm of a suppressed sequence is a variant of the tree analysis of Gowers and Maurey~\cite{GowersMaurey1993}, in the form used by Kalton~\cite[Lemmas~4.3 and~4.5]{Kalton1995}.

The theorem of Kechris for locally compact groups in fact produces a complete Borel section that is \emph{lacunary}: there is an open neighbourhood $U$ of the identity such that no two distinct points of the section are of the form $x$ and $g\cdot x$ with $g\in U$. For abelian groups this stronger property does characterize local compactness. The following theorem is proved in \cref{app:lacunary}. In its statement, $E_0$ is the equivalence relation of eventual equality on $2^\N$, and two equivalence relations are \emph{Borel bireducible} if each of them is Borel reducible to the other.

\getkeytheorem{thm-lacunary}

If the neighbourhood $U$ is allowed to vary from one part of the section to another, the resulting property follows from $\EC(G)$ by a theorem of Greb\'ik~\cite{Grebik2020} (see \cref{app:lacunary}), and so, by \cref{thm:main}, it does not imply local compactness.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\small, inner sep=4pt, text width=29mm, minimum height=15mm},
  lab/.style={font=\footnotesize, align=center, inner sep=2pt},
  arr/.style={-{Stealth[length=2mm]}, semithick}]
\node[box] (a) at (0,0) {some Borel action of $Y/D$ is not essentially countable};
\node[box] (b) at (5.4,0) {stormy pseudo-length on $Y/D$};
\node[box] (c) at (10.8,0) {stormy pseudo-length on $Y$, nonzero on $L$};
\node[box] (d) at (0,-3.1) {digit system in $Y$};
\node[box] (e) at (5.4,-3.1) {block sequence with bounded additivity defect of $\Phi$};
\node[box] (f) at (10.8,-3.1) {contradiction};
\draw[arr] (a) -- node[lab, above] {Thm.~\ref{thm:criterion}} node[lab, below] {(Sec.~\ref{sec:actions})} (b);
\draw[arr] (b) -- node[lab, above] {Prop.~\ref{prop:no-stormy-quotient}} (c);
\draw[arr, rounded corners=3pt] (c.south) -- ++(0,-7.5mm) -| node[lab, above, pos=0.25] {Lem.~\ref{lem:digits}} (d.north);
\draw[arr] (d) -- node[lab, above] {Lem.~\ref{lem:normalization}} (e);
\draw[arr] (e) -- node[lab, above] {Thm.~\ref{thm:defect}} node[lab, below] {(Secs.~\ref{sec:defect}, \ref{sec:bmd})} (f);
\end{tikzpicture}
\caption{The steps of the proof of \cref{thm:main} and the results that carry them out. \Cref{thm:defect} is proved in \cref{sec:defect} from \cref{thm:bmd}, which is proved in \cref{sec:bmd}.}
\label{fig:roadmap}
\end{figure}

\subsection{\texorpdfstring{Outline of the proof of \cref{thm:main}}{Outline of the proof of the main theorem}}
\label{sec:intro-outline}

\Cref{fig:roadmap} shows the structure of the argument. Suppose that some Borel action of $Y/D$ has an orbit equivalence relation that is not essentially countable. By \cref{thm:criterion}, the group $Y/D$ carries a stormy pseudo-length. The criterion is proved in \cref{sec:actions}. It combines the theorem of Becker and Kechris on topological realizations of Borel actions, a theorem of Sami and the dichotomy of Hjorth, applied to a universal compact space of Lipschitz functions on the group introduced by Hjorth. The pseudo-length measures the displacement, uniform along an orbit, of a point whose orbit map fails to be a local embedding.

Composing with the quotient map gives a stormy pseudo-length on $Y$. Its kernel contains $D$, and since $D+L$ is dense in $Y$, it cannot contain $L$. In \cref{sec:quotients} we show that such a pseudo-length produces a \emph{digit system}: a sequence of small elements of $Y$ whose projections to $\ell^1$ form a block sequence with masses tending to zero and infinite total mass, and whose signed finite sums of small mass remain bounded in $Y$. The sums remain bounded because they cannot approach a point $te$ of the line $L$ that the pseudo-length separates from $0$. After the digits are grouped into consecutive finite sets with suitably chosen signs, their projections form a block sequence on which the additivity defect of $\Phi$ is bounded on sums of small mass. This contradicts \cref{thm:defect}.

The proof of \cref{thm:defect} occupies \cref{sec:defect,sec:bmd}. \Cref{sec:kalton} recalls Kalton's construction and collects the properties of $\Phi$ and $Y$ that are used. The paper uses the results of~\cite{Kalton1995} on the norm of the underlying sequence space, quoted in \cref{thm:kalton}, but not the fact that $Y$ has no basic sequence.

\section{Borel actions of abelian Polish groups}
\label{sec:actions}

The goal of this section is \cref{thm:criterion}, a characterization of the abelian Polish groups all of whose Borel actions have essentially countable orbit equivalence relations. Only the implication from (i) to (iii) is needed for the proof of \cref{thm:main}: its contrapositive reduces $\EC(Y/D)$ to a statement about Kalton's space $Y$, proved in \cref{sec:quotients}. The implication from (iii) to (ii) is an adaptation of the argument of Kechris, Malicki, Panagiotopoulos and Zielinski for Banach spaces~\cite[Section~3]{KMPZ2022}.

\subsection{Background}
\label{sec:actions-background}

A \emph{Polish space} is a separable completely metrizable topological space, and a \emph{standard Borel space} is a measurable space isomorphic to a Polish space with its Borel $\sigma$-algebra. A \emph{Polish group} is a topological group whose topology is Polish. By the Birkhoff--Kakutani theorem (see~\cite[Theorem~1.1.1]{BeckerKechris1996}), every abelian Polish group $G$ admits a compatible \emph{invariant} metric $d$, that is, $d(a+c,b+c)=d(a,b)$ for all $a,b,c\in G$. Replacing $d$ by $\min(d,1)$, we may assume $d\le 1$. Throughout the paper $\N=\{1,2,\dots\}$.

A \emph{Borel action} of a Polish group $G$ on a standard Borel space $X$ is an action $G\times X\to X$, $(g,x)\mapsto g\cdot x$, that is a Borel map. We then call $X$ a \emph{Borel $G$-space}. If $X$ is a Polish space and the action is continuous, $X$ is a \emph{Polish $G$-space}. The \emph{stabilizer} of $x\in X$ is the subgroup $G_x=\{g\in G : g\cdot x=x\}$, which is closed by a theorem of Miller (see~\cite[Theorem~9.17]{Kechris1995}), and the \emph{orbit equivalence relation} of the action is
\[
E_G^X=\{(x,y)\in X\times X : y=g\cdot x \text{ for some } g\in G\}.
\]
It is an analytic subset of $X\times X$, but it need not be Borel.

Let $E$ and $F$ be equivalence relations on standard Borel spaces $X$ and $X'$. A \emph{Borel reduction} of $E$ to $F$ is a Borel map $\theta\colon X\to X'$ such that $x\mathrel{E}y$ if and only if $\theta(x)\mathrel{F}\theta(y)$, for all $x,y\in X$. If one exists, we write $E\leB F$. A \emph{countable Borel equivalence relation} is a Borel equivalence relation all of whose classes are countable. An equivalence relation $E$ is \emph{essentially countable} if $E\leB F$ for some countable Borel equivalence relation $F$. Such an $E$ is Borel, being the preimage of $F$ under $\theta\times\theta$. In~\cite{Kechris2024} these relations are called \emph{reducible to countable}~\cite[Remark~4.2]{Kechris2024}.

\begin{definition}[label=def:ec]
A Polish group $G$ has property $\EC(G)$ if for every Borel $G$-space $X$ the orbit equivalence relation $E_G^X$ is essentially countable.
\end{definition}

We use three results from the literature. By a theorem of Becker and Kechris~\cite[Theorem~1.1]{BK1993}, every Borel $G$-space $X$ carries a Polish topology, generating its Borel $\sigma$-algebra, in which the action is continuous. By a theorem of Sami~\cite{Sami1994} (see~\cite[Theorem~7.1.1]{BeckerKechris1996}), if $X$ is a Polish $G$-space and there is a countable ordinal $\alpha$ such that every orbit belongs to the multiplicative Borel class $\mathbf{\Pi}^0_\alpha(X)$, then $E_G^X$ is Borel. The third result is Hjorth's dichotomy, for the stormy actions defined in the introduction (in the definition, $U\cdot x=\{g\cdot x : g\in U\}$ carries the topology induced from $X$).

\begin{theorem}[label=thm:hjorth, name={Hjorth~\cite[Theorem~1.3]{Hjorth2005}}]
Let $G$ be a Polish group and let $X$ be a Polish $G$-space such that $E_G^X$ is Borel. Then exactly one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $E_G^X$ is essentially countable;
\item there are a nonempty $G$-invariant Borel set $X_0\subseteq X$ and a Polish topology on $X_0$, finer than the topology induced from $X$, for which the action of $G$ on $X_0$ is continuous and stormy.
\end{enumerate}
\end{theorem}

This theorem is also stated in~\cite[Theorem~4.8]{Kechris2024}. Applied with $X_0=X$ and the topology of $X$, \cref{thm:hjorth} shows that a nonempty stormy Polish $G$-space with Borel orbit equivalence relation has an orbit equivalence relation that is not essentially countable.

\subsection{The compact Lipschitz space}
\label{sec:actions-lipschitz}

From now on in this section $G$ is an abelian Polish group, written additively, and $d\le 1$ is a compatible invariant metric on $G$. All Borel $G$-spaces embed into countable powers of a single compact $G$-space, built from $1$-Lipschitz functions on $G$. This space, denoted $K_d$ below, was introduced by Hjorth, who observed that $K_d^\N$ is a Borel universal $G$-space~\cite[Section~1]{Hjorth1999}. Its use here follows~\cite{KMPZ2022}, where the space of all $1$-Lipschitz functions on a Banach space is used.

Let $K_d$ be the set of all $1$-Lipschitz functions $f\colon (G,d)\to[0,1]$, with the topology of pointwise convergence, and let $G$ act on $K_d$ by translation,
\[
(g\cdot f)(a)=f(a-g)\qquad (g,a\in G,\ f\in K_d).
\]
Let $G$ act on $K_d^\N$ coordinatewise. Fix a countable dense set $\{c_j : j\in\N\}\subseteq G$ and positive weights $w_{ij}$ ($i,j\in\N$) with $\sum_{i,j}w_{ij}=1$, and put
\begin{equation}
\label{eq:rho}
\rho\bigl((f_i)_i,(f'_i)_i\bigr)=\sum_{i,j\in\N}w_{ij}\,\abs{f_i(c_j)-f'_i(c_j)}\qquad \bigl((f_i)_i,(f'_i)_i\in K_d^\N\bigr).
\end{equation}
More generally, for a continuous invariant pseudo-metric $\delta$ on $G$ let $K_\delta$ be the set of functions $f\colon G\to[0,1]$ with $\abs{f(a)-f(b)}\le\delta(a,b)$, with the same topology and action, so that $K_d$ is the case $\delta=d$. The inequalities $\abs{f(a)-f'(a)}\le 2\delta(a,c_j)+\abs{f(c_j)-f'(c_j)}$ and $\abs{f_n(a-g_n)-f(a-g)}\le\delta(g_n,g)+\abs{f_n(a-g)-f(a-g)}$ show that pointwise convergence on $\{c_j\}$ implies pointwise convergence on $G$, so that the resulting space $K_\delta$, which is invariant under translations, is compact metrizable (a closed subset of $[0,1]^{\{c_j\}}$), a basic neighbourhood of a point of $K_\delta^\N$ is determined by finitely many coordinates evaluated at finitely many points $c_j$, $\rho$ is a compatible metric on $K_\delta^\N$, and the actions of $G$ on $K_\delta$ and $K_\delta^\N$ are continuous.

The next proposition is Hjorth's observation~\cite[Section~1]{Hjorth1999}. We include a proof for the reader's convenience, modelled on the universal Borel $G$-space of Becker and Kechris~\cite[Theorem~2.1]{BK1993}.

\begin{proposition}[label=prop:universal]
For every Borel $G$-space $X$ there is a $G$-equivariant Borel injection $\Psi\colon X\to K_d^\N$. In particular, $E_G^X\leB E_G^{K_d^\N}$.
\end{proposition}

\begin{proof}
By the theorem of Becker and Kechris we may assume that $X$ is a Polish $G$-space. Choose continuous functions $f_k\colon X\to[0,1]$ ($k\in\N$) separating the points of $X$, and for $k,n\in\N$ and $x\in X$ put
\[
F_{k,n}(x)=\inf_{h\in G}\bigl(f_k(h\cdot x)+n\,d(0,h)\bigr)\in[0,1].
\]
As an infimum of continuous functions, $F_{k,n}$ is upper semicontinuous, hence Borel. Taking $h=0$ gives $F_{k,n}\le f_k$, and $F_{k,n}(x)\to f_k(x)$ as $n\to\infty$ by continuity of $h\mapsto f_k(h\cdot x)$ at $0$, since $n\,d(0,h)\ge 1\ge f_k(x)$ whenever $d(0,h)\ge 1/n$. Substituting $h'=h+g$ and using the invariance of $d$ gives
\begin{equation}
\label{eq:F-lipschitz}
\abs{F_{k,n}(g\cdot x)-F_{k,n}(x)}\le n\,d(0,g)\qquad (g\in G,\ x\in X).
\end{equation}
Define $\Psi(x)_{k,n}(a)=n^{-1}F_{k,n}((-a)\cdot x)$ for $a\in G$, and identify $\N\times\N$ with $\N$. By~\eqref{eq:F-lipschitz}, $\Psi(x)_{k,n}\in K_d$. The map $\Psi$ is Borel and equivariant, and it is injective because $\Psi(x)_{k,n}(0)=n^{-1}F_{k,n}(x)$ determines $f_k(x)$ for every $k$. An equivariant injection is a reduction of orbit equivalence relations.
\end{proof}

\subsection{Locally embedded orbit maps}
\label{sec:actions-local}

For a Polish $G$-space $X$ and $x\in X$, the \emph{orbit map} of $x$ is the continuous injection
\[
\varphi_x\colon G/G_x\to X,\qquad \varphi_x(g+G_x)=g\cdot x.
\]
Here $G/G_x$ is the quotient of $G$ by the closed subgroup $G_x$, a Polish group. We say that $\varphi_x$ is \emph{locally embedded} if there is an open neighbourhood $U$ of $G_x$ in $G/G_x$ such that $\varphi_x$ restricted to $U$ is a homeomorphism onto $\varphi_x(U)$, the latter with the topology induced from $X$. Stormy actions are the opposite extreme: in a stormy Polish $G$-space no orbit map is locally embedded. The following converse of this observation, at the level of essential countability, is the bridge from Hjorth's theorem to properties of the group.

\begin{proposition}[label=prop:local-ec]
Let $X$ be a Polish $G$-space in which the orbit map of every point is locally embedded. Then $E_G^X$ is Borel and essentially countable.
\end{proposition}

\begin{proof}
Fix $x\in X$ and an open neighbourhood $U$ of $G_x$ in $G/G_x$ on which $\varphi_x$ is a homeomorphism onto its image. Being open in a Polish space, $U$ is Polish, so $\varphi_x(U)$ is a Polish subspace of $X$ and hence a $G_\delta$ subset of $X$~\cite[Theorem~3.11]{Kechris1995}. Countably many translates $g_n+U$ cover the second countable space $G/G_x$, so $G\cdot x=\bigcup_n g_n\cdot\varphi_x(U)$ is a countable union of $G_\delta$ sets, and therefore $G\cdot x\in\mathbf{\Pi}^0_4(X)$. By the theorem of Sami, $E_G^X$ is Borel.

Suppose that $E_G^X$ is not essentially countable, and let $X_0$ and the finer Polish topology $\tau$ on $X_0$ be as in \cref{thm:hjorth}\,(ii). Pick $x\in X_0$, let $U$ be as above, and let $V\subseteq G$ be its preimage under the open quotient map $p\colon G\to G/G_x$. For open $W\subseteq V$, the set $W\cdot x=\varphi_x(p(W))$ is open in $V\cdot x=\varphi_x(U)$ for the topology induced from $X$, hence also for the finer topology induced from $\tau$. So $g\mapsto g\cdot x$ is open from $V$ onto $V\cdot x$ for $\tau$, contradicting storminess.
\end{proof}

\subsection{Stormy pseudo-lengths}
\label{sec:actions-pseudo}

An \emph{invariant pseudo-length} on $G$ is a function $\ell\colon G\to[0,\infty)$ with $\ell(0)=0$, $\ell(-g)=\ell(g)$ and $\ell(g+h)\le\ell(g)+\ell(h)$ for all $g,h\in G$. Equivalently, $(g,h)\mapsto\ell(g-h)$ is a translation-invariant pseudo-metric. Its \emph{kernel}
\[
\ker\ell=\{g\in G : \ell(g)=0\}
\]
is a subgroup of $G$, closed if $\ell$ is continuous, and $\ell$ is constant on the cosets of $\ker\ell$.

\begin{definition}[label=def:stormy-length]
A continuous invariant pseudo-length $\ell$ on $G$ is \emph{stormy} if for every open neighbourhood $V$ of $0$ there are an open neighbourhood $W$ of $0$ and a sequence $(g_n)$ in $V\setminus(W+\ker\ell)$ such that
\begin{equation}
\label{eq:stormy-length}
\liminf_{n\to\infty}\ell(a+g_n)\ge\ell(a)\qquad\text{for every } a\in G.
\end{equation}
\end{definition}

In words, arbitrarily small elements of $G$ that stay away from $\ker\ell$ can translate every point without decreasing its $\ell$-length by more than an arbitrarily small amount. Since $\ell$ is symmetric, \eqref{eq:stormy-length} applied to $-a$ also gives $\liminf_n\ell(a-g_n)\ge\ell(a)$. If $\ell$ is stormy, then $\ker\ell\ne G$. \Cref{def:stormy-length} is an approximate, sequential form of the property of compatible invariant metrics in~\cite[Question~3.4]{KMPZ2022}, which is the property of the norm metric of a Banach space used in~\cite[Section~3]{KMPZ2022}, extended to pseudo-lengths. If $d$ is a compatible invariant metric as in~\cite[Question~3.4]{KMPZ2022}, then $\ell(g)=d(0,g)$ is a stormy pseudo-length with $\ker\ell=\{0\}$ (\cref{cor:kmpz}). The definition is designed so that the following lemma holds. It turns a point of $K_d^\N$ whose orbit map is not locally embedded into a stormy pseudo-length.

\begin{lemma}[label=lem:orbit-displacement]
Let $z\in K_d^\N$, let $\rho$ be the metric~\eqref{eq:rho}, and define
\[
\ell_z(c)=\sup_{b\in G}\rho\bigl((b+c)\cdot z,\ b\cdot z\bigr)\qquad(c\in G).
\]
Then $\ell_z$ is an invariant pseudo-length on $G$ with $\ell_z(c)\le d(0,c)$ for all $c\in G$ and $\ker\ell_z=G_z$. If the orbit map of $z$ is not locally embedded, then $\ell_z$ is stormy.
\end{lemma}

The quantity $\ell_z(c)$ measures how far the translation by $c$ moves the points of the orbit of $z$, uniformly along the orbit.

\begin{proof}
Symmetry and subadditivity of $\ell_z$ follow from the substitution $b'=b-c$ and the triangle inequality for $\rho$. Since the coordinates of $z$ are $1$-Lipschitz and $\sum_{i,j}w_{ij}=1$, we get $\ell_z\le d(0,\cdot)$, hence $\abs{\ell_z(c)-\ell_z(c')}\le d(c,c')$, and $\ell_z(c)=0$ if and only if $c\cdot z=z$ (take $b=0$ for one direction), that is, $\ker\ell_z=G_z$.

Now assume that the orbit map of $z$ is not locally embedded, write $P=G_z$ and let $p\colon G\to G/P$ be the quotient map. Fix an open neighbourhood $V$ of $0$.

\begin{claim}
There are an open neighbourhood $W$ of $0$ and a sequence $(g_n)$ in $V\setminus(W+P)$ with $g_n\cdot z\to z$.
\end{claim}

\begin{claimproof}
Suppose not. Then for every open neighbourhood $W$ of $0$ there is an open neighbourhood $O$ of $z$ such that every $g\in V$ with $g\cdot z\in O$ lies in $W+P$. Choose an open neighbourhood $V'$ of $0$ with $V'-V'\subseteq V$ and put $U=p(V')$, an open neighbourhood of $P$ in $G/P$. We show that $\varphi_z$ restricted to $U$ is a homeomorphism onto its image, which contradicts the assumption. It is a continuous injection. Let $g_n,g\in V'$ with $g_n\cdot z\to g\cdot z$. Applying the homeomorphism $y\mapsto(-g)\cdot y$ gives $(g_n-g)\cdot z\to z$, and $g_n-g\in V$. Hence for every open neighbourhood $W$ of $0$ we have $g_n-g\in W+P$ for all large $n$, that is, $p(g_n)\to p(g)$. Since $\varphi_z(U)$ is a subspace of the metrizable space $K_d^\N$, sequential continuity suffices, so the inverse of $\varphi_z$ restricted to $U$ is continuous.
\end{claimproof}

Fix $W$ and $(g_n)$ as in the claim. They satisfy the first requirement of \cref{def:stormy-length}, because $\ker\ell_z=P$. For $a,b\in G$, continuity of the map $y\mapsto(b+a)\cdot y$ gives
\[
\ell_z(a+g_n)\ge\rho\bigl((b+a)\cdot(g_n\cdot z),\,b\cdot z\bigr)\longrightarrow\rho\bigl((b+a)\cdot z,\,b\cdot z\bigr)\qquad(n\to\infty).
\]
Hence $\liminf_n\ell_z(a+g_n)\ge\rho((b+a)\cdot z,b\cdot z)$ for every $b\in G$, and taking the supremum over $b$ gives~\eqref{eq:stormy-length}.
\end{proof}

\subsection{The criterion}
\label{sec:actions-criterion}

The criterion combines \cref{prop:universal,prop:local-ec,lem:orbit-displacement} with a Baire category construction.

\begin{theorem}[store=thm-criterion,label=thm:criterion]
For an abelian Polish group $G$ the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item there is a Borel $G$-space $X$ such that $E_G^X$ is not essentially countable;
\item there is a nonempty Polish $G$-space $Z$ such that the action of $G$ on $Z$ is stormy and $E_G^Z$ is Borel;
\item $G$ carries a stormy pseudo-length.
\end{enumerate}
\end{theorem}

In particular, $\EC(G)$ fails if and only if $G$ carries a stormy pseudo-length. By (ii), it then fails already for a continuous action with a Borel orbit equivalence relation.

\begin{proof}
\emph{(ii) implies (i).} This is Hjorth's theorem, as explained after \cref{thm:hjorth}.

\emph{(i) implies (iii).} Let $X$ be as in (i). By \cref{prop:universal}, $E_G^X\leB E_G^{K_d^\N}$, so $E_G^{K_d^\N}$ is not essentially countable. Since $K_d^\N$ is a Polish $G$-space, \cref{prop:local-ec} gives some $z\in K_d^\N$ whose orbit map is not locally embedded. By \cref{lem:orbit-displacement}, $\ell_z$ is a stormy pseudo-length.

\emph{(iii) implies (ii).} We run the argument of~\cite[Section~3]{KMPZ2022} with the norm metric replaced by $\ell$: the set $\mathcal{D}$ below corresponds to~\cite[Lemma~3.2]{KMPZ2022}, the sets $S_{n,m,B,\varepsilon}$ and their density to~\cite[Lemma~3.3]{KMPZ2022}, and the proof of storminess to~\cite[Lemma~3.1]{KMPZ2022}. Because $\ell$ may vanish on the nontrivial subgroup $\ker\ell$ and need not induce the topology of $G$, the neighbourhoods $V_n$ and $W_n$ are taken in $G$, the sets $W_n$ are enlarged by $\ker\ell$, the stabilizers are $\ker\ell$, and the McShane extensions only approximate the prescribed values.

Let $\ell$ be a stormy pseudo-length and put $P=\ker\ell$, a proper closed subgroup. Let $K_\ell=K_\delta$ for the pseudo-metric $\delta(a,b)=\ell(a-b)$, built with a fixed countable dense set $Q_0\subseteq G$, and let $G$ act coordinatewise on $K_\ell^\N$. By \cref{sec:actions-lipschitz}, $K_\ell^\N$ is a compact metrizable $G$-space, and a basic neighbourhood of a point of $K_\ell^\N$ is determined by finitely many coordinates evaluated at finitely many points of $Q_0$.

Let $\mathcal{D}=\bigcap_m\bigcup_j\{(f_i)\in K_\ell^\N : f_j\in O_m\}$ for a countable base $(O_m)$ of $K_\ell$, the set of sequences whose terms are dense in $K_\ell$. It is a $G$-invariant dense $G_\delta$ set, and $G_x=P$ for $x\in\mathcal{D}$: elements of $P$ fix every $f\in K_\ell$, and an element $g$ fixing $x$ fixes all of $K_\ell$, in particular $\bar\ell=\min(1,\ell)$, so $\bar\ell(g)=(g\cdot\bar\ell)(g)=\bar\ell(0)=0$.

Fix a decreasing sequence $(V_n)$ of symmetric open neighbourhoods of $0$ forming a neighbourhood base. For each $n$ choose $W$ and $(g_{n,k})_k$ as in \cref{def:stormy-length} for $V=V_n$, and let $W_n=W\cap V_n\cap(-W)$. Then $g_{n,k}\in A_n=V_n\setminus(W_n+P)$ for all $k$, and $A_n=-A_n$. For $n,m\in\N$, finite $B\subseteq Q_0$ and rational $\varepsilon>0$ let
\[
S_{n,m,B,\varepsilon}=\bigl\{(f_j)\in K_\ell^\N : \text{there is } g\in A_n \text{ with } \abs{f_j(b+g)-f_j(b)}<\varepsilon \text{ for all } j\le m,\ b\in B\bigr\}.
\]

\begin{claim}
Each $S_{n,m,B,\varepsilon}$ is open and dense in $K_\ell^\N$.
\end{claim}

\begin{claimproof}
Openness is clear. Let $x=(f_j)\in K_\ell^\N$ and let $\mathcal{U}$ be a basic neighbourhood of $x$, determined by the coordinates $j\le m'$, a finite set $B'\subseteq Q_0$ and a tolerance $\varepsilon'>0$. Enlarging, we may assume $m'\ge m$ and $B'\supseteq B$, and that $B'$ is nonempty. Fix $\eta>0$ with $\eta<\min(\varepsilon,\varepsilon')$. By~\eqref{eq:stormy-length} applied to the finitely many elements of $B'-B'$, there is $k$ such that $g=g_{n,k}$ satisfies $\ell(g+c)\ge\ell(c)-\eta$ for all $c\in B'-B'$. For $j\le m'$ let $\mathcal{A}_j$ be the set of \emph{attached pairs} $(a,f_j(a))$ and $(g+a,f_j(a))$, $a\in B'$. Any two attached pairs $(p,v),(p',v')\in\mathcal{A}_j$ satisfy $\abs{v-v'}\le\ell(p-p')+\eta$. For $p,p'\in B'$, and for $p=g+a$, $p'=g+a'$, this is the Lipschitz condition. For $p=g+a$ and $p'=a'$ it follows from $\abs{f_j(a)-f_j(a')}\le\ell(a-a')\le\ell(g+a-a')+\eta$. Define
\[
f'_j(y)=\max\Bigl(0,\ \min\bigl(1,\ \min_{(p,v)\in\mathcal{A}_j}\bigl(v+\ell(y-p)\bigr)\bigr)\Bigr)\quad (j\le m'),\qquad f'_j=f_j\quad (j>m').
\]
These are truncations of McShane extensions~\cite{McShane1934}, so $f'_j\in K_\ell$, and the pairwise inequality gives $v-\eta\le f'_j(p)\le v$ for every $(p,v)\in\mathcal{A}_j$. Hence $\abs{f'_j(c)-f_j(c)}\le\eta<\varepsilon'$ for $j\le m'$ and $c\in B'$, so $(f'_j)\in\mathcal{U}$. For $j\le m$ and $b\in B$, both $f'_j(b+g)$ and $f'_j(b)$ lie in $[f_j(b)-\eta,f_j(b)]$, so $\abs{f'_j(b+g)-f'_j(b)}\le\eta<\varepsilon$. Since $g\in A_n$, we get $(f'_j)\in S_{n,m,B,\varepsilon}$.
\end{claimproof}

Let $X_1$ be the intersection of all sets $S_{n,m,B,\varepsilon}$, a dense $G_\delta$ subset of $K_\ell^\N$. Since $((-g)\cdot x)_j(b)=f_j(b+g)$ for $x=(f_j)$, basic neighbourhoods of $x$ are determined by finitely many coordinates at finitely many points of $Q_0$, and $A_n=-A_n$, a point $x$ lies in $X_1$ if and only if $x\in\overline{A_n\cdot x}$ for every $n$. As $G$ is abelian, $a\cdot\overline{A_n\cdot x}=\overline{A_n\cdot(a\cdot x)}$, so $X_1$ is $G$-invariant. Let $Z=X_1\cap\mathcal{D}$. It is a nonempty invariant $G_\delta$ subset of the compact metrizable space $K_\ell^\N$, hence a nonempty Polish $G$-space, and every $x\in Z$ has stabilizer $P$ and lies in $\overline{A_n\cdot x}$ for every $n$.

\begin{claim}
The action of $G$ on $Z$ is stormy.
\end{claim}

\begin{claimproof}
Let $U\subseteq G$ be nonempty open, $x\in Z$ and $u\in U$. Choose $n$ with $u+V_n\subseteq U$ and put $O=u+W_n$, an open subset of $U$ containing $u$, and $y=u\cdot x\in O\cdot x$. Since $y\in Z$, there are $h_k\in A_n$ with $h_k\cdot y\to y$. The points $h_k\cdot y=(u+h_k)\cdot x$ lie in $U\cdot x$, since $u+h_k\in u+V_n$. None of them lies in $O\cdot x$: otherwise $u+h_k\in u+W_n+P$, because the stabilizer of $x$ is $P$, which contradicts $h_k\notin W_n+P$. Therefore $O\cdot x$ is not a neighbourhood of $y$ in $U\cdot x$, and the map $g\mapsto g\cdot x$ from $U$ onto $U\cdot x$ is not open.
\end{claimproof}

Finally, the action on $Z$ factors through a continuous free action of the Polish group $G/P$, so $(g+P,x)\mapsto(x,g\cdot x)$ is a continuous injection of $(G/P)\times Z$ onto $E_G^Z$, which is therefore Borel by the Lusin--Souslin theorem~\cite[Theorem~15.1]{Kechris1995}.
\end{proof}

\begin{remark}[label=rem:sin]
The implication from (i) to (iii) holds for every Polish group $G$ admitting a compatible two-sided invariant metric $d$. The proof is the same, with the following changes. Here $G$ acts on $K_d$ by $(g\cdot f)(a)=f(g^{-1}a)$. In the proof of \cref{prop:universal} one puts $F_{k,n}(x)=\inf_{h\in G}\bigl(f_k(h\cdot x)+n\,d(1,h)\bigr)$ and $\Psi(x)_{k,n}(a)=n^{-1}F_{k,n}(a^{-1}\cdot x)$. The substitution $h'=hg$ and the inequality $\abs{d(1,h'g^{-1})-d(1,h')}\le d(h'g^{-1},h')=d(1,g)$, which uses both invariances, give $\abs{F_{k,n}(g\cdot x)-F_{k,n}(x)}\le n\,d(1,g)$, so $\Psi(x)_{k,n}\in K_d$ because $d(1,a^{-1}b)=d(a,b)$, and $\Psi(g\cdot x)_{k,n}(a)=n^{-1}F_{k,n}(a^{-1}g\cdot x)=(g\cdot\Psi(x)_{k,n})(a)$. Further, the function $\ell_z(c)=\sup_b\rho(bc\cdot z,b\cdot z)$ satisfies $\ell_z(c^{-1})=\ell_z(c)$, $\ell_z(cc')\le\ell_z(c)+\ell_z(c')$ and $\ell_z(c)\le d(1,c)$, and \eqref{eq:stormy-length} and the condition on $(g_n)$ are replaced by $\liminf_n\ell(ag_n)\ge\ell(a)$ and $g_n\in V\setminus W\ker\ell$. Apart from this, right invariance of $d$ is used only to bound $\ell_z$ by $d(1,\cdot)$. A stabilizer $G_x$ need not be normal, so $G/G_x$ now denotes the space of left cosets $gG_x$. It is a Polish space and the quotient map $G\to G/G_x$ is open, which is all that the definition of a locally embedded orbit map and the proof of \cref{prop:local-ec} use. In the proof of the claim in \cref{lem:orbit-displacement} we choose $V'$ with $(V')^{-1}V'\subseteq V$ and replace $g_n-g$ by $g^{-1}g_n$. Then $g^{-1}g_n\in WP$ for all large $n$, for every open neighbourhood $W$ of $1$, which again means that $p(g_n)\to p(g)$.
\end{remark}

\section{Kalton's space}
\label{sec:kalton}

This section introduces the quasi-Banach space $Y$ of Kalton~\cite{Kalton1995} and the tools from the theory of lattice norms on $\coo$ that we use to study it. The space $Y$ is a twisted sum of the real line and $\ell^1$: as a vector space it contains $\R \oplus \coo$, and its quasi-norm $N(\alpha, u) = \abs{\alpha - \Phi(u)} + \norm{u}_1$ is built from a nonlinear functional $\Phi$ on $\coo$. The functional $\Phi$ is defined by an optimization problem (the Lozanovskii factorization) in a lattice norm $\norm{\cdot}_Z$ on $\coo$ constructed by Kalton after Gowers and Maurey. In \cref{subsec:indicator} we treat the optimization problem for an arbitrary lattice norm, in \cref{subsec:kalton-lattice} we recall Kalton's lattice and the estimates from~\cite{Kalton1995} that we quote, and in \cref{subsec:Y} we define $Y$ and record its basic properties.

\subsection{Notation}
\label{subsec:kalton-notation}
Throughout, $\N = \{1, 2, \dots\}$, $\coo$ is the space of finitely supported real sequences indexed by $\N$, and $\coop$ is the set of its vectors with nonnegative coordinates. We write $e_n$ for the $n$-th unit vector, $\ip{u}{x} = \sum_n u(n) x(n)$, and $u^+, u^- \in \coop$ for the positive and negative parts of $u \in \coo$, so that $u = u^+ - u^-$ and $\abs{u} = u^+ + u^-$. For $S \subseteq \N$ we write $\mathbf{1}_S$ for the indicator vector of $S$, so that $u\mathbf{1}_S$ is the restriction of $u$ to $S$, and $u(S) = \sum_{n \in S} u(n)$. A \emph{probability vector} is a vector $v \in \coop$ with $\norm{v}_1 = 1$. Operations and inequalities between vectors are coordinatewise. We call $\norm{u}_1$ the \emph{mass} of $u$. For nonzero $u \in \coo$ let $a(u) = \min \supp u$ and $b(u) = \max \supp u$. For nonzero $u, v \in \coo$ we write $u < v$ if $b(u) < a(v)$, and for finite nonempty sets $E, F \subseteq \N$ we write $E < F$ if $\max E < \min F$. Thus a block sequence is a sequence $(u_i)$ of nonzero vectors with $u_1 < u_2 < \cdots$. We write $\log$ for the natural logarithm and put $f(t) = \log_2(t + 1)$ for $t \ge 0$.

\subsection{Lozanovskii factorization and the indicator}
\label{subsec:indicator}

A norm $\norm{\cdot}_Z$ on $\coo$ is a \emph{lattice norm} if $\norm{z}_Z \le \norm{w}_Z$ whenever $\abs{z} \le \abs{w}$ coordinatewise. In particular $\norm{z}_Z = \norm{\abs{z}}_Z$. Throughout this subsection, $\norm{\cdot}_Z$ is a lattice norm on $\coo$ with
\begin{equation}
\label{eq:lattice-bounds}
\norm{z}_\infty \le \norm{z}_Z \le \norm{z}_1 \qquad (z \in \coo).
\end{equation}
Its \emph{dual norm} on $\coo$ is
\[
\norm{x}_X = \sup\bigl\{\ip{\abs{x}}{\abs{z}} : z \in \coo,\ \norm{z}_Z \le 1\bigr\}.
\]
It is again a lattice norm, and \eqref{eq:lattice-bounds} gives $\norm{x}_\infty \le \norm{x}_X \le \norm{x}_1$: the first inequality follows by testing with $z = e_n$, and the second from $\ip{\abs{x}}{\abs{z}} \le \norm{x}_1 \norm{z}_\infty$. By definition, $\ip{\abs{x}}{\abs{z}} \le \norm{x}_X \norm{z}_Z$ for all $x, z \in \coo$. Write $B_X^+ = \{x \in \coop : \norm{x}_X \le 1\}$, and for a finite set $S \subseteq \N$ write $B_X^+(S) = \{x \in B_X^+ : \supp x \subseteq S\}$. We apply these norms only to finitely supported vectors, so we never need to complete $\coo$ with respect to $\norm{\cdot}_Z$ or $\norm{\cdot}_X$.

On a finite support the two norms determine each other: for every finite $S \subseteq \N$ and every $z \in \coo$ with $\supp z \subseteq S$,
\begin{equation}
\label{eq:duality}
\norm{z}_Z = \max\bigl\{\ip{\abs{z}}{x} : x \in B_X^+(S)\bigr\}.
\end{equation}
This is duality in the finite-dimensional space $\R^S$, since restricting a vector to $S$ does not increase the lattice norm $\norm{\cdot}_Z$, so that the dual norm of $\norm{\cdot}_Z$ on $\R^S$ is the restriction of $\norm{\cdot}_X$.

For $u \in \coop$ and $x \in \coop$ we write $\ip{u}{\log x} = \sum_{n \in \supp u} u(n) \log x(n)$, with the value $-\infty$ if $x(n) = 0$ for some $n \in \supp u$. The following factorization goes back to Lozanovskii~\cite{Lozanovskii1969}. Its description as the solution of an optimization problem goes back to Gillespie's proof of Lozanovskii's theorem~\cite{Gillespie1981} and was used systematically by Kalton~\cite[Section~4]{Kalton1992}, \cite[Section~3]{Kalton1995}.

\begin{lemma}[label=lem:lozanovskii, name={Lozanovskii factorization}]
Let $u \in \coop$ be nonzero and $S = \supp u$. There is a unique $x_u \in B_X^+(S)$ such that
\[
\ip{u}{\log x_u} = \max\bigl\{\ip{u}{\log x} : x \in B_X^+\bigr\}.
\]
It satisfies $\supp x_u = S$, $\norm{x_u}_X = 1$, and $x_{tu} = x_u$ for $t > 0$. The vector $z_u = (u / \norm{u}_1)/x_u$, defined by $z_u(n) = u(n)/(\norm{u}_1 x_u(n))$ on $S$ and $z_u(n) = 0$ off $S$, satisfies $\norm{z_u}_Z = 1$. Thus $u = \norm{u}_1\, x_u z_u$ coordinatewise.
\end{lemma}

We call $x_u$ the \emph{Lozanovskii factor} and $z_u$ the \emph{dual factor} of $u$.

\begin{proof}
Truncating $x$ to $S$ does not change $\ip{u}{\log x}$, the compact convex set $B_X^+(S)$ contains $\abs{S}^{-1}\mathbf{1}_S$, and $x \mapsto \ip{u}{\log x}$ is strictly concave on vectors positive on $S$, so a unique maximizer $x_u \in B_X^+(S)$ exists, it is positive on $S$, has norm $1$, and does not change when $u$ is rescaled. Maximality along the segments from $x_u$ to $x \in B_X^+(S)$ gives the first-order condition $\ip{u/x_u}{x} \le \norm{u}_1 = \ip{u/x_u}{x_u}$, so $\norm{z_u}_Z = 1$ by~\eqref{eq:duality}.
\end{proof}

\begin{definition}[label=def:indicator, name={Indicator, Kalton's functional, defects}]
The \emph{indicator} of $\norm{\cdot}_X$ is the function $I \colon \coop \to (-\infty, 0]$ given by
\[
I(u) = \ip{u}{\log x_u} = \max_{x \in B_X^+} \ip{u}{\log x} \quad (u \ne 0), \qquad I(0) = 0 .
\]
\emph{Kalton's functional} is $\Phi \colon \coo \to \R$, $\Phi(u) = \ip{u}{\log x_{\abs{u}}}$ for $u \ne 0$ and $\Phi(0) = 0$. For a function $F$ defined on a set of vectors containing $u_1, \dots, u_n$ and their sum, the \emph{defect} of $F$ at $(u_1, \dots, u_n)$ is
\[
\dfc_F(u_1, \dots, u_n) = \sum_{t=1}^n F(u_t) - F\Bigl(\sum_{t=1}^n u_t\Bigr).
\]
For a finite family $(u_i)_{i \in R}$ we write $\dfc_F(u_i : i \in R)$ for the defect at its members listed in increasing order of $i$, and set it to $0$ if $R = \emptyset$. For $v_1, \dots, v_n \in \coop$ we call $\dfc_I(v_1, \dots, v_n)$ the \emph{mixing deficit}, and for $u_1, \dots, u_n \in \coo$ we call $\dfc_\Phi(u_1, \dots, u_n)$ the \emph{additivity defect}.
\end{definition}

The indicator is nonpositive because $x(n) \le \norm{x}_X \le 1$ for $x \in B_X^+$. The functional $\Phi$ is the functional $\Phi_X$ of~\cite[Section~3]{Kalton1995}, which Kalton calls the indicator of $X$ and defines on all of $\coo$ (see also~\cite[Lemma~5.6]{Kalton1992}), and $I$ is its restriction to $\coop$. The notation $\dfc_F$ is Kalton's~\cite[Section~2]{Kalton1995}. The defects of $I$ and $\Phi$ are manipulated through the following elementary rules.

\begin{lemma}[label=lem:indicator-basic, name={Elementary properties}]
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:ib-homog} For $u, v \in \coop$ and $t \ge 0$ we have $I(tu) = tI(u)$ and $I(u + v) \le I(u) + I(v)$. Further, $\Phi(tu) = t\Phi(u)$ for $u \in \coo$ and $t \in \R$; in particular $\Phi$ is odd.
\item\label{it:ib-chain} (Chain rule.) Let $u_1, \dots, u_n$ be vectors, let $\{1, \dots, n\} = G_1 \sqcup \dots \sqcup G_m$ be a partition into nonempty sets, put $U_j = \sum_{t \in G_j} u_t$, and let $F$ be a function defined at the vectors $u_t$, $U_j$ and $\sum_t u_t$. Then
\[
\dfc_F(u_1, \dots, u_n) = \dfc_F(U_1, \dots, U_m) + \sum_{j=1}^m \dfc_F(u_t : t \in G_j).
\]
\item\label{it:ib-mono} The mixing deficit is nonnegative, and if $v_1, \dots, v_n \in \coop$ and $J \subseteq \{1, \dots, n\}$ is nonempty, then $\dfc_I(v_t : t \in J) \le \dfc_I(v_1, \dots, v_n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Homogeneity follows from $x_{tu} = x_u$ and $x_{\abs{tu}} = x_{\abs{u}}$, subadditivity from $I(u + v) = \ip{u}{\log x_{u+v}} + \ip{v}{\log x_{u+v}}$ (see also~\cite[Section~3]{Kalton1995} and~\cite[Lemma~5.5]{Kalton1992}), and \ref{it:ib-chain} from the definition. Subadditivity gives $\dfc_I \ge 0$, and \ref{it:ib-chain} with the partition into $J$ and its complement $J^c$ gives $\dfc_I(v_1, \dots, v_n) = \dfc_I(\sum_{t \in J} v_t, \sum_{t \in J^c} v_t) + \dfc_I(v_t : t \in J) + \dfc_I(v_t : t \in J^c)$, which proves \ref{it:ib-mono}.
\end{proof}

The next inequality is our main tool for bounding the indicator from above. It says that any factorization of $v$ into a function $\phi$ and a vector $w$ gives an upper bound for $I(v)$, with a loss measured by the $Z$-norm of $w$. It is a slight extension of~\cite[Lemma~3.4]{Kalton1995}.

\begin{lemma}[label=lem:factor-ineq, name={Factor inequality}]
Let $v \in \coop$ be nonzero, let $\phi \colon \supp v \to (0, \infty)$, and let $w \in \coop$ satisfy $v(n) \le \phi(n) w(n)$ for all $n \in \supp v$. Then
\[
I(v) \le \ip{v}{\log \phi} + \norm{v}_1 \log \frac{\norm{w}_Z}{\norm{v}_1}.
\]
\end{lemma}

\begin{proof}
Weighted Jensen's inequality for $\log$, with the weights $v(n)/\norm{v}_1$, and $v/\phi \le w$ on $\supp v$ give $I(v) - \ip{v}{\log \phi} = \ip{v}{\log(x_v/\phi)} \le \norm{v}_1 \log(\ip{w}{x_v}/\norm{v}_1)$, and $\ip{w}{x_v} \le \norm{w}_Z$.
\end{proof}

We record the consequences of \cref{lem:factor-ineq} that are used later. Item~\ref{it:monotone} is~\cite[Lemma~3.4]{Kalton1995} after rescaling, and it also appears in the proof of~\cite[Lemma~5.6]{Kalton1992}.

\begin{corollary}[label=cor:factor-consequences, name={Consequences of the factor inequality}]
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:monotone} (Monotone bound.) If $v, h \in \coop$, $v \ne 0$ and $v \le h$, then
\[
0 \le I(v) - \ip{v}{\log x_h} \le \norm{v}_1 \log \frac{\norm{h}_1}{\norm{v}_1} \le \frac{\norm{h}_1}{e}.
\]
\item\label{it:linearization} (Linearization.) For every $u \in \coo$,
\[
\bigl\lvert \Phi(u) - I(u^+) + I(u^-) \bigr\rvert \le \frac{\norm{u}_1}{e}.
\]
\item\label{it:local-factor} (Local factors.) Let $v = \sum_{j=1}^m v_j$, where $v_1, \dots, v_m \in \coop$ are nonzero with pairwise disjoint supports, and let $\mu_1, \dots, \mu_m > 0$. Then
\[
I(v) \le \sum_{j=1}^m I(v_j) + \sum_{j=1}^m \norm{v_j}_1 \log \frac{\norm{v_j}_1}{\mu_j} + \norm{v}_1 \log \frac{\bigl\lVert \sum_{j=1}^m \mu_j z_{v_j}\bigr\rVert_Z}{\norm{v}_1} .
\]
\item\label{it:mixture} (Mixtures.) In the situation of \ref{it:local-factor}, the vector $z = \sum_{j=1}^m (\norm{v_j}_1/\norm{v}_1)\, z_{v_j}$ satisfies
\[
\exp\Bigl(-\frac{\dfc_I(v_1, \dots, v_m)}{\norm{v}_1}\Bigr) \le \norm{z}_Z \le 1 .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:monotone} The lower bound holds because $x_h \in B_X^+$ is positive on $\supp v$, and the upper bound is \cref{lem:factor-ineq} with $\phi = x_h$ and $w = \norm{h}_1 z_h$, together with $t \log(H/t) \le H/e$ for $0 < t \le H$.

\ref{it:linearization} We may assume $u \ne 0$. Since $\Phi(u) = \ip{u^+}{\log x_{\abs{u}}} - \ip{u^-}{\log x_{\abs{u}}}$,
\[
\Phi(u) - I(u^+) + I(u^-) = \bigl(I(u^-) - \ip{u^-}{\log x_{\abs{u}}}\bigr) - \bigl(I(u^+) - \ip{u^+}{\log x_{\abs{u}}}\bigr),
\]
and by \ref{it:monotone} with $h = \abs{u}$ both brackets lie in $[0, \norm{u}_1/e]$.

\ref{it:local-factor} Apply \cref{lem:factor-ineq} with $\phi = (\norm{v_j}_1/\mu_j)\, x_{v_j}$ on $\supp v_j$ and $w = \sum_j \mu_j z_{v_j}$, so that $\phi w = v_j$ on $\supp v_j$ by \cref{lem:lozanovskii}.

\ref{it:mixture} With $\mu_j = \norm{v_j}_1/\norm{v}_1$, item \ref{it:local-factor} reads $I(v) \le \sum_j I(v_j) + \norm{v}_1 \log \norm{z}_Z$, which is the lower bound. The upper bound follows from the triangle inequality and $\norm{z_{v_j}}_Z = 1$.
\end{proof}

The next lemma compares the Lozanovskii factor of a vector of small mass with that of a larger vector, coordinate by coordinate. It is used in \cref{lem:normalization}. We also record Kalton's quasi-linearity estimate~\cite[Lemma~5.6]{Kalton1992} (see also~\cite[Section~3, (1)]{Kalton1995}): for all $u, v \in \coo$,
\begin{equation}
\label{eq:quasilinear}
\abs{\dfc_\Phi(u, v)} = \abs{\Phi(u) + \Phi(v) - \Phi(u + v)} \le \frac{4}{e}\bigl(\norm{u}_1 + \norm{v}_1\bigr).
\end{equation}

\begin{lemma}[label=lem:factor-comparison, name={Comparison of factors}]
Let $w \in \coo$ and $h \in \coop$ with $w \ne 0$, $\abs{w} \le h$ and $\norm{w}_1 \le \norm{h}_1/e$. Then
\[
\sum_{n \in \supp w} \abs{w(n)}\, \bigl\lvert \log x_{\abs{w}}(n) - \log x_h(n) \bigr\rvert \le \norm{w}_1 \log \frac{\norm{h}_1}{\norm{w}_1} + \frac{\norm{w}_1}{e}.
\]
\end{lemma}

\begin{proof}
Put $g = \abs{w}$ and split $\supp g$ into $S^+ = \{n : x_g(n) \ge x_h(n)\}$ and $S^- = \{n : x_g(n) < x_h(n)\}$. Let $g_{\ge} = g\mathbf{1}_{S^+}$ and $g_{<} = g\mathbf{1}_{S^-}$. The sum in question is $\Sigma^+ + \Sigma^-$, where $\Sigma^+ = \ip{g_{\ge}}{\log x_g - \log x_h}$ and $\Sigma^- = \ip{g_{<}}{\log x_h - \log x_g}$. If $g_{\ge} \ne 0$, then $x_g$ is admissible in the definition of $I(g_{\ge})$ and $g_{\ge} \le h$, so \cref{cor:factor-consequences}\ref{it:monotone} gives
\[
\Sigma^+ \le I(g_{\ge}) - \ip{g_{\ge}}{\log x_h} \le \norm{g_{\ge}}_1 \log \frac{\norm{h}_1}{\norm{g_{\ge}}_1} \le \norm{w}_1 \log \frac{\norm{h}_1}{\norm{w}_1},
\]
because $t \mapsto t \log(\norm{h}_1/t)$ is increasing on $(0, \norm{h}_1/e]$. Similarly, if $g_{<} \ne 0$, then $x_h$ is admissible for $I(g_{<})$ and $g_{<} \le g$, so $\Sigma^- \le I(g_{<}) - \ip{g_{<}}{\log x_g} \le \norm{g}_1/e = \norm{w}_1/e$.
\end{proof}

\subsection{Kalton's lattice}
\label{subsec:kalton-lattice}

Kalton's lattice is an unconditional variant of the Gowers--Maurey space~\cite{GowersMaurey1993}, built on Schlumprecht's space~\cite{Schlumprecht1991}. Essentially the same space is considered by Gowers~\cite{Gowers1994}. Its norm is the limit of an increasing sequence of norms, each obtained from the previous one by testing against two families of functionals: \emph{ordinary forms}, sums of $M$ successive dual vectors divided by $f(M)$, and \emph{special forms}, sums of $k$ ordinary forms whose arities are determined by a coding of the preceding forms. Here $f(t) = \log_2(t + 1)$, so $f(1) = 1$ and $f$ grows slowly. We follow~\cite[Section~4]{Kalton1995} verbatim, up to notation.

\begin{definition}[label=def:kalton-lattice, name={Kalton's lattice}]
Fix a strictly increasing sequence $\cP = \{p_1 < p_2 < \dots\}$ of perfect squares in $\N$ such that, for all $k \ge 1$,
\begin{equation}
\label{eq:kalton-params}
f(p_1) > 256, \qquad \log\log\log p_{k+1} > 4 p_k^2, \qquad p_k > k^6\, 2^{100 k^2}, \qquad \frac{f(p_{2k})}{p_{2k}} \le \frac{1}{2k^3},
\end{equation}
where $\log$ is the natural logarithm. Let $\cP_1 = \{p_1, p_3, p_5, \dots\}$ and $\cP_2 = \{p_2, p_4, p_6, \dots\}$. Let $\mathcal{Q}_+$ be the set of vectors in $\coop$ with rational coordinates, and fix an injective map $\sigma$ from the set of finite tuples $(g_1, \dots, g_j)$ of nonzero vectors of $\mathcal{Q}_+$ with $g_1 < \dots < g_j$ into $\cP_2$ such that
\begin{equation}
\label{eq:kalton-sigma}
\sigma(g_1, \dots, g_j) \ge 2^{10\, b(g_j)^2}.
\end{equation}
The \emph{stage norms} $\norm{\cdot}_{Z_q}$ on $\coo$ ($q \ge 0$) are defined recursively. Let $\norm{z}_{Z_0} = \norm{z}_\infty$. Given $\norm{\cdot}_{Z_q}$, let $\norm{h}^*_{Z_q} = \sup\{\ip{\abs{z}}{\abs{h}} : \norm{z}_{Z_q} \le 1\}$ be its dual norm on $\coo$, and define the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item An \emph{ordinary $M$-form of stage $q$} ($M \ge 2$) is a vector $h = f(M)^{-1} \sum_{s=1}^M h_s$, where $h_1 < \dots < h_M$ are nonzero vectors of $\coop$ with $\norm{h_s}^*_{Z_q} \le 1$.
\item A \emph{special sequence of stage $q$} of length $k \in \cP_1$ is a tuple $(g_1, \dots, g_k)$ of vectors in $\mathcal{Q}_+$ with $g_1 < \dots < g_k$ such that each $g_j$ is an ordinary $M_j$-form of stage $q$, where $M_1 = p_{2k}$ and $M_{j+1} = \sigma(g_1, \dots, g_j)$ for $1 \le j < k$. The vector $f(k)^{-1/2} \sum_{j=1}^k g_j$ is the corresponding \emph{special form of stage $q$}.
\end{enumerate}
Then $\norm{z}_{Z_{q+1}}$ is the maximum of $\norm{z}_{Z_q}$, of $\sup \ip{\abs{z}}{h}$ over all ordinary forms $h$ of stage $q$, and of $\sup \ip{\abs{z}}{h}$ over all special forms $h$ of stage $q$. The norms $\norm{\cdot}_{Z_q}$ increase with $q$ and are bounded by $\norm{\cdot}_1$. \emph{Kalton's lattice norm} is $\norm{z}_Z = \lim_{q \to \infty} \norm{z}_{Z_q}$, and $\norm{\cdot}_X$ is its dual norm on $\coo$.
\end{definition}

Such a sequence $\cP$ and such a coding $\sigma$ exist, since the domain of $\sigma$ is countable and $\cP_2$ is infinite.

The roles of the parameters are as follows. The lengths of special sequences lie in $\cP_1$, and their arities lie in $\cP_2$. The coding $\sigma$ is injective, so the arity of $g_{j+1}$ determines $(g_1, \dots, g_j)$. If two special sequences of the same length have arities that first differ at an index $j_0$, then $j_0 \ge 2$, the sequences agree before the index $j_0 - 1$ and differ at $j_0 - 1$, and from $j_0$ on all their arities differ. This tree structure is what makes special forms behave differently from ordinary forms.

With respect to the final norm, an \emph{ordinary $M$-form} ($M \ge 2$) is a vector $f(M)^{-1} \sum_{s=1}^M h_s$ with $h_1 < \dots < h_M$ nonzero in $B_X^+$. A \emph{special sequence} of length $k \in \cP_1$ is a tuple $(h_1, \dots, h_k)$ of vectors in $\mathcal{Q}_+$ with $h_1 < \dots < h_k$, where $h_1$ is an ordinary $p_{2k}$-form and $h_{j+1}$ is an ordinary $\sigma(h_1, \dots, h_j)$-form for $1 \le j < k$. The numbers $M_1 = p_{2k}$, $M_{j+1} = \sigma(h_1, \dots, h_j)$ are its \emph{arities}. The following classes of vectors are dual to these forms.

\begin{definition}[label=def:kalton-classes, name={Averages and rapidly increasing sequences~\cite[Section~4]{Kalton1995}, after Gowers--Maurey~\cite{GowersMaurey1993}}]
Let $n \ge 1$ and $\kappa \ge 2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The class $\lambda(n, \kappa)$ is the set of $z \in \coop$ with $\norm{z}_Z = 1$ that can be written as $z = n^{-1}(z_1 + \dots + z_n)$ with $z_1 < \dots < z_n$ nonzero vectors in $\coop$ and $\norm{z_i}_Z \le \kappa$ for all $i$.
\item The class $\RIS(n; \kappa)$ is the set of tuples $(z_1, \dots, z_n)$ with $z_1 < \dots < z_n$ and $z_j \in \lambda(n_j, \kappa)$ for integers $n_j$ with $n_1 \ge 4\kappa\, 2^{36 n^2}$ and $n_{j+1} \ge 2^{4 b(z_j)^2}$ for $1 \le j < n$.
\item The class $\Lambda(n, \kappa)$ is the set of vectors $\bigl(\sum_j z_j\bigr)/\bigl\lVert \sum_j z_j \bigr\rVert_Z$ with $(z_1, \dots, z_n) \in \RIS(n; \kappa)$.
\end{enumerate}
\end{definition}

In~\cite{Kalton1995} these classes are written $\lambda_Z(n, \kappa)$, $RIS_Z(n; \kappa)$, $\Lambda_Z(n, \kappa)$, and they are defined for $\kappa > 1$ with thresholds that depend on $\min(\kappa - 1, 1)$. For $\kappa \ge 2$ that minimum is $1$, and the thresholds are the ones above.

\begin{theorem}[label=thm:kalton, name={Kalton~\cite{Kalton1995}}]
Let $\norm{\cdot}_Z$ be Kalton's lattice norm and $\norm{\cdot}_X$ its dual norm.
\begin{enumerate}[label=\textup{(K\arabic*)}]
\item\label{it:K1} The norm $\norm{\cdot}_Z$ is a lattice norm with $\norm{\cdot}_\infty \le \norm{\cdot}_Z \le \norm{\cdot}_1$ and $\norm{e_n}_Z = 1$ for all $n$~\cite[Section~4]{Kalton1995}. Consequently $\norm{\cdot}_\infty \le \norm{\cdot}_X \le \norm{\cdot}_1$ and $\norm{e_n}_X = 1$.
\item\label{it:K2} If $x_1 < \dots < x_n$ in $\coo$, then $\norm{x_1 + \dots + x_n}_X \le f(n) \max_i \norm{x_i}_X$~\cite[Section~5]{Kalton1995}. In particular every ordinary form lies in $B_X^+$.
\item\label{it:K3} If $(h_1, \dots, h_k)$ is a special sequence, then $\norm{h_1 + \dots + h_k}_X \le f(k)^{1/2}$~\cite[Section~5]{Kalton1995}. In particular $f(k)^{-1/2} \sum_j h_j \in B_X^+$.
\item\label{it:K4} \cite[Lemma~4.5]{Kalton1995} If $\kappa \ge 2$, $N \in \cP_2$ and $(z_1, \dots, z_N) \in \RIS(N; \kappa)$, then
\[
\Bigl\lVert \sum_{i=1}^N z_i \Bigr\rVert_Z \le \frac{(\kappa + 1) N}{f(N)} .
\]
\item\label{it:K5} \cite[Lemma~4.7]{Kalton1995} Let $\kappa \ge 2$ and let $k \in \cP_1$ with $f(k) > 100\kappa^2$. Let $E_1 < \dots < E_k$ be intervals of $\N$, and let $(h_1, \dots, h_k)$ be a special sequence with arities $M_1, \dots, M_k$ and $\supp h_j \subseteq E_j$. Let $A \subseteq \{1, \dots, k\}$, and for $j \in A$ let $z_j \in \Lambda(M_j, \kappa)$ with $\supp z_j \subseteq E_j$ and $\supp z_j \cap \supp h_j = \emptyset$. Then
\[
\Bigl\lVert \sum_{j \in A} z_j \Bigr\rVert_Z \le \frac{16 \kappa k}{f(k)} .
\]
\end{enumerate}
\end{theorem}

In~\ref{it:K4}, Kalton allows sequences of any length $n$ with $\log N \le n \le \exp N$, and we only use $n = N$. Items \ref{it:K2} and \ref{it:K3} are stated at the beginning of~\cite[Section~5]{Kalton1995} as consequences of the definition of $\norm{\cdot}_Z$. We use \ref{it:K3} only for special sequences whose ordinary forms have pieces of $X$-norm at most $3/4$; on a fixed finite support the dual stage norms $\norm{\cdot}^*_{Z_q}$ decrease to $\norm{\cdot}_X$, so all these pieces have $\norm{\cdot}^*_{Z_q} \le 1$ for one $q$, the sequence is a special sequence of stage $q$ with its codes intact, and \ref{it:K3} follows from \cref{def:kalton-lattice}.

\Cref{sec:defect} adapts the proof of~\cite[Theorem~5.1]{Kalton1995} to sums of subfamilies of a single block sequence.

\subsection{The twisted sum}
\label{subsec:Y}

From now on $\norm{\cdot}_Z$ is Kalton's lattice norm, $\norm{\cdot}_X$ its dual norm, and $I$ and $\Phi$ are the indicator and Kalton's functional of $\norm{\cdot}_X$ (\cref{def:indicator}).

\begin{definition}[label=def:Y, name={Kalton's space}]
Let $Y_0 = \R \oplus \coo$ and, for $(\alpha, u) \in Y_0$,
\[
N(\alpha, u) = \abs{\alpha - \Phi(u)} + \norm{u}_1, \qquad \res(\alpha, u) = \alpha - \Phi(u).
\]
\emph{Kalton's space} $Y$ is the completion of $Y_0$ described in \cref{prop:Y-basics}. We write $e = (1, 0)$ and $L = \R e$.
\end{definition}

This is the twisted sum $\R \oplus_\Phi \ell^1$ of~\cite[Section~2]{Kalton1995}, a construction going back to~\cite{Kalton1978,Ribe1979}, with Kalton's choice $\Phi = \Phi_X$ for the dual norm $\norm{\cdot}_X$ of $\norm{\cdot}_Z$~\cite[Section~5]{Kalton1995}. The quotient $Y/L$ is $\ell^1$, but $Y$ is not isomorphic to $\R \oplus \ell^1$ (see~\cite[Theorem~1.1]{Kalton1995}). The facts we need are elementary consequences of quasi-linearity.

\begin{proposition}[label=prop:Y-basics, name={Basic properties of $Y$}]
\leavevmode
\begin{enumerate}[label=\textup{(Y\arabic*)}]
\item\label{it:Y1} The function $N$ is a quasi-norm on $Y_0$: $N(y) = 0$ only for $y = 0$, $N(ty) = \abs{t} N(y)$ for $t \in \R$, and $N(x + y) \le 4\bigl(N(x) + N(y)\bigr)$. There are a function $\norm{\cdot} \colon Y_0 \to [0, \infty)$ and constants $0 < c_1 \le c_2$ such that $\norm{ty} = \abs{t}\norm{y}$, $\norm{x + y}^{1/3} \le \norm{x}^{1/3} + \norm{y}^{1/3}$, and $c_1 N \le \norm{\cdot} \le c_2 N$ on $Y_0$. Let $Y$ be the completion of $Y_0$ for the metric $\norm{x - y}^{1/3}$, with $\norm{\cdot}$ extended by continuity. Then $Y$ is a topological vector space whose additive group is an abelian Polish group, and $Y$ is not locally compact.
\item\label{it:Y2} The map $(\alpha, u) \mapsto u$ extends to a continuous linear surjection $\pi \colon Y \to \ell^1$. It is open, and its kernel is $L$.
\item\label{it:Y3} On $Y_0$ we have $N(y) = \abs{\res(y)} + \norm{\pi y}_1$, $\res(-y) = -\res(y)$, and $\res(y - te) = \res(y) - t$ for $t \in \R$.
\item\label{it:Y4} For $x, y \in Y_0$ we have $\abs{\res(x + y) - \res(x) - \res(y)} \le 3\bigl(\norm{\pi x}_1 + \norm{\pi y}_1\bigr)$.
\item\label{it:Y5} For nonzero $h \in \coo$ we have $\abs{\Phi(h)} \le \norm{h}_1 \log \abs{\supp h} \le \norm{h}_1 \log b(h)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:Y5} Put $g = \abs{h}$ and $\hat g = g/\norm{g}_1$. Since $x(n) \le 1$ for $x \in B_X^+$, we have $\log x_g \le 0$, so $\abs{\Phi(h)} \le \ip{g}{-\log x_g} = -I(g)$. By \ref{it:K1}, $\norm{\hat g}_X \le \norm{\hat g}_1 = 1$, so $I(g) \ge \ip{g}{\log \hat g}$. Hence $\abs{\Phi(h)} \le \norm{h}_1 \sum_n \hat g(n) \log(1/\hat g(n)) \le \norm{h}_1 \log \abs{\supp h}$, by the bound $\log \abs{\supp h}$ for the entropy of a probability vector. Finally $\abs{\supp h} \le b(h)$.

\ref{it:Y3} and \ref{it:Y4} On $Y_0$, $\pi(\alpha, u) = u$, so the first identity is the definition, and the other two follow from oddness of $\Phi$ (\cref{lem:indicator-basic}\ref{it:ib-homog}). For $x = (\alpha, u)$ and $y = (\beta, v)$ we have $\res(x + y) - \res(x) - \res(y) = \dfc_\Phi(u, v)$, so \ref{it:Y4} follows from~\eqref{eq:quasilinear} and $4/e < 3$.

\ref{it:Y1} and \ref{it:Y2} These are the standard properties of the twisted sum~\cite[Section~2]{Kalton1995}; we indicate the constants. Definiteness and homogeneity of $N$ follow from $\Phi(tu) = t\Phi(u)$, and \ref{it:Y4} gives $N(x + y) \le 4(N(x) + N(y))$. By the Aoki--Rolewicz theorem in the form of~\cite[p.~1102, (2.1)]{Kalton2003}, a quasi-norm with $N(x + y) \le C(N(x) + N(y))$ and $C = 2^{1/p - 1}$ is equivalent to a $p$-subadditive quasi-norm. With $C = 4$ we get $p = 1/3$, which gives $\norm{\cdot}$ and $c_1, c_2$, and the completion $Y$ is a complete metrizable topological vector space. It is separable, since by \ref{it:Y5} the rational vectors of $Y_0$ are dense in $Y_0$. On $Y_0$, $\norm{\pi y}_1 \le N(y)$, so $\pi$ extends continuously to $Y$. The section $s(u) = (\Phi(u), u)$ satisfies $N(s(u)) = \norm{u}_1$, so summing $s$ over a rapidly convergent decomposition of $u \in \ell^1$ into finitely supported vectors shows that $\pi$ is open and surjective. If $\pi y = 0$ and $Y_0 \ni y_n \to y$, then $s(\pi y_n) \to 0$ and $y_n - s(\pi y_n) = \res(y_n)\, e$ by \ref{it:Y3}, so $y \in L$. Finally, $Y$ is not locally compact, because its open continuous image $\ell^1$ is not.
\end{proof}

\section{Quotients of Kalton's space}
\label{sec:quotients}

This section proves \cref{thm:main}. By \cref{thm:criterion}, it suffices to show that the groups $Y/D$ carry no stormy pseudo-length (\cref{def:stormy-length}). We pull such a pseudo-length back to Kalton's space $Y$, where it does not vanish on the line $L$, and extract from it a block sequence in $\coo$ on which Kalton's functional $\Phi$ is almost additive. \Cref{thm:defect} says that no such block sequence exists. Its proof occupies \cref{sec:defect,sec:bmd}, and here we use it as a black box. Throughout, the notation $Y_0$, $N$, $Y$, $e$, $L$, $\pi$, $\res$ is that of \cref{def:Y} and \cref{prop:Y-basics}, and we use the properties of $Y$ collected in \cref{prop:Y-basics}. In particular, $\norm{\cdot}$ is the continuous function of \cref{prop:Y-basics}\ref{it:Y1}, with $c_1N\le\norm{\cdot}\le c_2N$ on $Y_0$ and $\norm{x+y}^{1/3}\le\norm{x}^{1/3}+\norm{y}^{1/3}$.

\subsection{Digit systems}
\label{sec:quotients-digits}

A stormy pseudo-length on $Y$ that is nonzero on $L$ produces sequences of small elements of $Y$ whose signed finite sums stay bounded as long as their projections to $\ell^1$ have small mass. The following definition records what we extract.

\begin{definition}[label=def:digit-system]
A \emph{digit system} in $Y$ is a sequence $(y_l)_{l\in\N}$ in $Y_0$ with the following properties. The vectors $u_l=\pi(y_l)$ form a block sequence in $\coo$ with $\norm{u_l}_1\to 0$ and $\sum_l\norm{u_l}_1=\infty$, and $N(y_l)\to 0$. Moreover, there are $r_0>0$ and $K<\infty$ such that
\begin{equation}
\label{eq:digit-bound}
N\Bigl(\sum_{l\in F}\epsilon_l y_l\Bigr)\le K
\end{equation}
for every finite set $F\subseteq\N$ and all signs $\epsilon_l\in\{-1,1\}$ with $\sum_{l\in F}\norm{u_l}_1\le r_0$.
\end{definition}

We call the sums $\sum_{l\in F}\epsilon_l y_l$ with $\epsilon_l\in\{-1,0,1\}$ \emph{words}, and $\sum_{l\in F,\,\epsilon_l\ne 0}\norm{u_l}_1$ the \emph{mass} of a word. Since the $u_l$ have disjoint supports, the mass of a word $w$ equals $\norm{\pi(w)}_1$.

\begin{lemma}[label=lem:digits]
If $Y$ carries a stormy pseudo-length $\ell$ with $\ell(te)>0$ for some $t\in\R$, then $Y$ contains a digit system.
\end{lemma}

The proof has three steps. First, the stormy property gives, for each scale $2^{-k}$, a sequence of elements of norm less than $2^{-k}$ whose projections to $\ell^1$ are uniformly separated. Second, the digits are differences of two such elements, approximated in $Y_0$ and restricted to coordinates beyond the supports of the earlier digits. They are chosen inductively so that every word $w$ satisfies $\ell(w - te) > \ell(te)/2$. Third, if some word of small mass had a large value of $\res$, then a partial sum of it would come close to $te$, which is impossible.

\begin{proof}
Since $\ell$ is symmetric, we may assume $t>0$. Put $\gamma=\ell(te)/2>0$. Since $\pi$ is continuous and linear, and $\norm{\cdot}$ is homogeneous, there is $C_\pi<\infty$ with $\norm{\pi(y)}_1\le C_\pi\norm{y}$ for $y\in Y$.

\emph{Step 1: separated sequences.} Fix $k\in\N$ and let $V_k=\{y\in Y : \norm{y}<2^{-k}\}$. By \cref{def:stormy-length} there are an open neighbourhood $W_k$ of $0$ and a sequence $(g_{k,n})_n$ in $V_k\setminus(W_k+\ker\ell)$ such that
\begin{equation}
\label{eq:row-liminf}
\liminf_{n\to\infty}\ell(a\pm g_{k,n})\ge\ell(a)\qquad\text{for all } a\in Y.
\end{equation}
(The sign $-$ follows from the sign $+$ applied to $-a$.)

\begin{claim}
The sequence $(\pi(g_{k,n}))_n$ has no convergent subsequence in $\ell^1$.
\end{claim}

\begin{claimproof}
First, $(g_{k,n})_n$ has no convergent subsequence in $Y$. If $g_{k,n_i}\to g$, then~\eqref{eq:row-liminf} at $a=-g$ and the continuity of $\ell$ give $0=\lim_i\ell(g_{k,n_i}-g)\ge\ell(g)$, so $g\in\ker\ell$. Then $g_{k,n_i}-g\in W_k$ for large $i$, contradicting $g_{k,n_i}\notin W_k+\ker\ell$.

Now suppose $\pi(g_{k,n_i})\to u$ in $\ell^1$, and pick $y\in Y$ with $\pi(y)=u$. Since $\pi$ is open, the images of a decreasing neighbourhood base at $y$ are neighbourhoods of $u$, so there are $y_i\in Y$ with $\pi(y_i)=\pi(g_{k,n_i})$ and $y_i\to y$. Then $g_{k,n_i}-y_i\in\ker\pi=L$, say $g_{k,n_i}-y_i=s_ie$, and
\[
\abs{s_i}\,\norm{e}=\norm{g_{k,n_i}-y_i}\le\bigl(\norm{g_{k,n_i}}^{1/3}+\norm{y_i}^{1/3}\bigr)^{3}
\]
is bounded. Passing to a subsequence, $s_i\to s$, and then $g_{k,n_i}\to y+se$, which we have excluded.
\end{claimproof}

The sequence $(\pi(g_{k,n}))_n$ is bounded by $C_\pi2^{-k}$ in $\ell^1$. By the claim, it has no Cauchy subsequence. Hence its range is not totally bounded, and there are $s_k>0$ and a subsequence whose terms are pairwise at distance at least $s_k$. Passing to a further subsequence, we may also assume that $(\pi(g_{k,n}))_n$ converges coordinatewise. These passages preserve~\eqref{eq:row-liminf} and the condition $g_{k,n}\notin W_k+\ker\ell$. So we assume from now on that
\begin{equation}
\label{eq:row-separated}
\norm{\pi(g_{k,m})-\pi(g_{k,n})}_1\ge s_k\quad(m\ne n),\qquad (\pi(g_{k,n})(j))_n\text{ converges for every } j\in\N.
\end{equation}

\emph{Step 2: digits.} Fix numbers $\beta_l>0$ with $\sum_l\beta_l<\gamma$. Partition $\N$ into consecutive finite intervals $I_1<I_2<\cdots$ with $\abs{I_k}=\lceil 2/s_k\rceil$. We choose $y_l\in Y_0$ by induction on $l$. Write $u_l=\pi(y_l)$, $J_l=b(u_l)$ and $J_0=0$, and let
\[
F_l=\Bigl\{-te+\sum_{i<l}\epsilon_iy_i : \epsilon_i\in\{-1,0,1\}\Bigr\},
\]
a finite set determined by $y_1,\dots,y_{l-1}$. For $l\in I_k$ we require that $u_l\ne 0$, $a(u_l)>J_{l-1}$, $\norm{u_l}_1>s_k/2$, $\norm{y_l}^{1/3}<4\cdot2^{-k/3}$ and
\begin{equation}
\label{eq:digit-step}
\ell(c\pm y_l)\ge\ell(c)-\beta_l\qquad\text{for all } c\in F_l.
\end{equation}

Let $l\in I_k$ and suppose $y_1,\dots,y_{l-1}$ have been chosen. By continuity of $\ell$ at $0$, choose $\delta_l\in(0,2^{-k}/c_2]$ such that $\ell(x)\le\beta_l/4$ whenever $\norm{x}\le c_2\delta_l$. Choose $\eta_l\in(0,s_k/8)$ with $(\log\max(1,J_{l-1})+1)\eta_l\le\delta_l$. By~\eqref{eq:row-separated} there is $n_0$ such that
\[
\sum_{j\le J_{l-1}}\abs{\pi(g_{k,m})(j)-\pi(g_{k,n})(j)}<\eta_l/2\qquad(m,n\ge n_0).
\]
Since $F_l$ is finite, \eqref{eq:row-liminf} gives $n\ge n_0$ with $\ell(c\pm g_{k,n})\ge\ell(c)-\beta_l/4$ for all $c\in F_l$. It then gives $m>n$ with $\ell(c'\pm g_{k,m})\ge\ell(c')-\beta_l/4$ for all $c'$ in the finite set $(F_l+g_{k,n})\cup(F_l-g_{k,n})$. Put $\tilde g=g_{k,m}-g_{k,n}$. For $c\in F_l$,
\[
\ell(c+\tilde g)=\ell\bigl((c-g_{k,n})+g_{k,m}\bigr)\ge\ell(c-g_{k,n})-\tfrac{\beta_l}{4}\ge\ell(c)-\tfrac{\beta_l}{2},
\]
and in the same way $\ell(c-\tilde g)=\ell((c+g_{k,n})-g_{k,m})\ge\ell(c)-\beta_l/2$.

Since $Y_0$ is dense in $Y$ and $\pi$ and $\ell$ are continuous, there is $z=(\alpha,v)\in Y_0$ with
\[
\ell(z-\tilde g)\le\beta_l/4,\qquad\norm{\pi(z-\tilde g)}_1<\eta_l/2,\qquad\norm{z-\tilde g}<2^{-k}.
\]
Let $h$ be the restriction of $v$ to $\{1,\dots,J_{l-1}\}$ and $u_l=v-h$ the restriction to $(J_{l-1},\infty)$, and put $y_l=z-(0,h)=(\alpha,u_l)$. Then
\[
\norm{h}_1\le\sum_{j\le J_{l-1}}\abs{\pi(\tilde g)(j)}+\norm{\pi(z-\tilde g)}_1<\eta_l,
\]
so by \cref{prop:Y-basics}\ref{it:Y3} and~\ref{it:Y5},
\[
N((0,h))=\abs{\Phi(h)}+\norm{h}_1\le\bigl(\log\max(1,J_{l-1})+1\bigr)\norm{h}_1<\delta_l.
\]
Hence $\norm{(0,h)}\le c_2\delta_l$ and $\ell((0,h))\le\beta_l/4$. Consequently $\ell(y_l-\tilde g)\le\ell(z-\tilde g)+\ell((0,h))\le\beta_l/2$, and~\eqref{eq:digit-step} follows from the estimates for $\ell(c\pm\tilde g)$. Moreover $a(u_l)>J_{l-1}$, and by~\eqref{eq:row-separated},
\[
\norm{u_l}_1\ge\norm{\pi(\tilde g)}_1-\norm{\pi(z-\tilde g)}_1-\norm{h}_1>s_k-\tfrac{3}{2}\eta_l>\tfrac{s_k}{2}.
\]
Finally, $\norm{y_l}^{1/3}\le\norm{g_{k,m}}^{1/3}+\norm{g_{k,n}}^{1/3}+\norm{z-\tilde g}^{1/3}+\norm{(0,h)}^{1/3}<4\cdot2^{-k/3}$. This completes the induction.

The $u_l$ form a block sequence. From $\norm{y_l}^{1/3}<4\cdot2^{-k/3}$ for $l\in I_k$ we get $N(y_l)\le\norm{y_l}/c_1\to 0$, and hence $\norm{u_l}_1\le N(y_l)\to 0$. Also $\sum_{l\in I_k}\norm{u_l}_1\ge\abs{I_k}s_k/2\ge 1$ for every $k$, so $\sum_l\norm{u_l}_1=\infty$. Applying~\eqref{eq:digit-step} along the elements of a finite set $F$ in increasing order, we obtain for every word $w=\sum_{l\in F}\epsilon_ly_l$
\begin{equation}
\label{eq:avoid-te}
\ell(w-te)\ge\ell(te)-\sum_{l\in F}\beta_l>\gamma.
\end{equation}

\emph{Step 3: bounded words.} By continuity of $\ell$ at $0$ and $\norm{\cdot}\le c_2N$ on $Y_0$, there is $\delta>0$ such that $\ell(x)<\gamma$ for every $x\in Y_0$ with $N(x)<\delta$. Choose $M_0$ with $N(y_l)<\delta/2$ for $l>M_0$, and put $r_0=\delta/8$.

\begin{claim}
Every word $w=\sum_{l\in F}\epsilon_ly_l$ with $F\subseteq(M_0,\infty)$ and mass at most $r_0$ satisfies $\abs{\res(w)}<t$.
\end{claim}

\begin{claimproof}
Suppose not. Since $\res$ is odd and $-w$ is a word with the same mass, we may assume $\res(w)\ge t$. List $\{l\in F:\epsilon_l\ne 0\}=\{l_1<\dots<l_q\}$ and let $w_j=\sum_{i\le j}\epsilon_{l_i}y_{l_i}$, so $w_0=0$ and $w_q=w$. Let $j\ge 1$ be the least index with $\res(w_j)\ge t$. By \cref{prop:Y-basics}\ref{it:Y4}, and since $\norm{\pi(w_{j-1})}_1+\norm{u_{l_j}}_1\le r_0$,
\[
\res(w_j)-\res(w_{j-1})\le\abs{\res(y_{l_j})}+3r_0\le N(y_{l_j})+3r_0<\tfrac{\delta}{2}+3r_0.
\]
Hence $t\le\res(w_j)<t+\delta/2+3r_0$. Since $\res(w_j-te)=\res(w_j)-t$ and $\pi(w_j-te)=\pi(w_j)$,
\[
N(w_j-te)=\abs{\res(w_j)-t}+\norm{\pi(w_j)}_1<\tfrac{\delta}{2}+3r_0+r_0=\delta.
\]
Therefore $\ell(w_j-te)<\gamma$, contradicting~\eqref{eq:avoid-te}.
\end{claimproof}

By the claim, every word of the digits $y_l$, $l>M_0$, with mass at most $r_0$ satisfies $N(w)=\abs{\res(w)}+\norm{\pi(w)}_1<t+r_0$. So $(y_l)_{l>M_0}$ is a digit system with these $r_0$ and $K=t+r_0$.
\end{proof}

\subsection{Normalization}
\label{sec:quotients-normalization}

A digit system almost contradicts \cref{thm:defect}, except that the individual digits are not calibrated: the first coordinate of $y_l$ need not be close to $\Phi(u_l)$ in a summable way. We fix this by grouping the digits into consecutive finite sets $P_i$ and choosing signs inside each set.

\begin{lemma}[label=lem:normalization]
If $Y$ contains a digit system, then there are a block sequence $(u'_i)$ in $\coo$ with $\norm{u'_i}_1\to 0$ and $\sum_i\norm{u'_i}_1=\infty$, and $r_0>0$, such that
\[
\sup\Bigl\{\bigl\lvert\dfc_\Phi(u'_i : i\in R)\bigr\rvert : R\subseteq\N\text{ finite},\ \sum_{i\in R}\norm{u'_i}_1\le r_0\Bigr\}<\infty.
\]
\end{lemma}

\begin{proof}
Let $(y_l)$ be a digit system with constants $r_0$ and $K$. Write $y_l=(\alpha_l,u_l)$ and $\lambda_l=\norm{u_l}_1$. For $i\in\N$ choose $\theta_i\in(0,1/(ei)]$ such that $\theta\log(2/\theta)+\theta/e\le2^{-i-1}$ for $0<\theta\le\theta_i$. This is possible because the left-hand side tends to $0$ as $\theta\to 0$ and is increasing for $\theta\le 1/e$. We choose successive finite intervals $P_1<P_2<\cdots$ of indices, and signs $\epsilon_l\in\{-1,1\}$ for $l\in P_i$, by induction on $i$.

Given $P_{i-1}$ (with $\max P_0=0$), choose $n_i\ge\max P_{i-1}$ with $N(y_l)\le2^{-i-1}$ and $\lambda_l\le\theta_i$ for all $l>n_i$. Let $P_i=\{n_i+1,\dots,n'_i\}$ be the shortest interval starting at $n_i+1$ with $\nu_i=\sum_{l\in P_i}\lambda_l\ge 1/i$. It exists because $\sum_l\lambda_l=\infty$, and $\nu_i<1/i+\theta_i<2/i\le 2$. Put $v=\sum_{l\in P_i}\abs{u_l}\in\coop$ and, for $l\in P_i$,
\[
\xi_l=\alpha_l-\ip{u_l}{\log x_v}.
\]
Since $\abs{u_l}\le v$ and $\lambda_l\le\theta_i\le 1/(ei)\le\nu_i/e=\norm{v}_1/e$, \cref{lem:factor-comparison} applies to $w=u_l$ and $h=v$. Together with $\Phi(u_l)=\ip{u_l}{\log x_{\abs{u_l}}}$ and $\abs{\alpha_l-\Phi(u_l)}=\abs{\res(y_l)}\le N(y_l)$, it gives
\[
\abs{\xi_l}\le N(y_l)+\sum_{j\in\supp u_l}\abs{u_l(j)}\,\bigl\lvert\log x_{\abs{u_l}}(j)-\log x_v(j)\bigr\rvert\le2^{-i-1}+\lambda_l\log\frac{\nu_i}{\lambda_l}+\frac{\lambda_l}{e}\le 2^{-i}.
\]
Choosing the signs $\epsilon_l\in\{-1,1\}$ along $P_i$ in increasing order so that each term $\epsilon_l\xi_l$ has sign opposite to the current partial sum keeps every partial sum bounded in absolute value by $\max_{l\in P_i}\abs{\xi_l}$, so
\begin{equation}
\label{eq:greedy}
\Bigl\lvert\sum_{l\in P_i}\epsilon_l\xi_l\Bigr\rvert\le 2^{-i}.
\end{equation}
Put $u'_i=\sum_{l\in P_i}\epsilon_lu_l$ and $y'_i=\sum_{l\in P_i}\epsilon_ly_l\in Y_0$, so $\pi(y'_i)=u'_i$. The $u_l$ have disjoint supports, so $\abs{u'_i}=v$, and therefore
\[
\Phi(u'_i)=\ip{u'_i}{\log x_v}=\sum_{l\in P_i}\epsilon_l\ip{u_l}{\log x_v},\qquad \res(y'_i)=\sum_{l\in P_i}\epsilon_l\alpha_l-\Phi(u'_i)=\sum_{l\in P_i}\epsilon_l\xi_l.
\]
By~\eqref{eq:greedy}, $\abs{\res(y'_i)}\le2^{-i}$.

The $u'_i$ form a block sequence with $\norm{u'_i}_1=\nu_i\in[1/i,2/i)$, so $\norm{u'_i}_1\to 0$ and $\sum_i\norm{u'_i}_1=\infty$. Let $R$ be finite with $\sum_{i\in R}\norm{u'_i}_1\le r_0$. Then $w=\sum_{i\in R}y'_i$ is a signed sum of digits as in~\eqref{eq:digit-bound} with mass at most $r_0$, so $N(w)\le K$. The first coordinate of $y'_i$ is $\Phi(u'_i)+\res(y'_i)$, so
\[
\res(w)=\sum_{i\in R}\bigl(\Phi(u'_i)+\res(y'_i)\bigr)-\Phi\Bigl(\sum_{i\in R}u'_i\Bigr)=\dfc_\Phi(u'_i : i\in R)+\sum_{i\in R}\res(y'_i).
\]
Hence $\abs{\dfc_\Phi(u'_i : i\in R)}\le\abs{\res(w)}+\sum_i2^{-i}\le K+1$.
\end{proof}

Combining \cref{lem:digits,lem:normalization} with \cref{thm:defect} gives the analytic half of the proof of \cref{thm:main}.

\begin{theorem}[label=thm:no-stormy]
Kalton's space $Y$ carries no stormy pseudo-length $\ell$ with $\ell(te)\ne 0$ for some $t\in\R$.
\end{theorem}

\begin{proof}
Such a pseudo-length would give a digit system by \cref{lem:digits}, and then a block sequence contradicting \cref{thm:defect} by \cref{lem:normalization}.
\end{proof}

\subsection{The groups \texorpdfstring{$Y/D$}{Y/D}}
\label{sec:quotients-groups}

The next proposition provides the subgroups $D$ of \cref{thm:main}.

\begin{proposition}[label=prop:D]
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a discrete subgroup $D\le Y$, contained in $Y_0$, such that $\pi(D)$ is dense in $\ell^1$.
\item If $D\le Y$ is a discrete subgroup, then $Y/D$ is not locally compact.
\end{enumerate}
\end{proposition}

Discrete subgroups of Hausdorff topological groups are closed, so $Y/D$ is a Polish group in both parts.

\begin{proof}
(i) Enumerate the rational vectors of $\coo$ as $(t_n)_{n\in\N}$ so that each one appears infinitely often. Choose integers $k_n$ recursively with $k_n>b(t_n)$ (for $t_n\ne 0$) and $k_n>k_{n-1}$ ($k_0=1$), and put $s_n=t_n+2^{-n}e_{k_n}$. Then $b(s_n)=k_n$, and the coordinate $k_n$ is not in the support of $s_i$ for $i<n$, so the vectors $s_n$ are linearly independent. The set $\{s_n\}$ is dense in $\ell^1$, since $\norm{s_n-t_n}_1=2^{-n}$ and each $t_n$ repeats. Let $V_n$ be the linear span of $s_1,\dots,s_n$, a subspace of the vectors supported in $\{1,\dots,k_n\}$.

Choose integers $\alpha_n$ recursively as follows. Let $C_{n-1}$ be the norm, with respect to $\norm{\cdot}_1$, of the linear functional $\psi_{n-1}$ on $V_{n-1}$ with $\psi_{n-1}(s_i)=\alpha_i$ for $i<n$ ($C_0=0$), and choose an integer
\[
\alpha_n>C_{n-1}\bigl(1+\norm{s_n}_1\bigr)+\log k_n+1.
\]
Put $z_n=(\alpha_n,s_n)\in Y_0$ and let $D$ be the subgroup generated by $\{z_n : n\in\N\}$.

Let $z=\sum_{i\le n}m_iz_i$ with integers $m_i$ and $m_n\ne 0$, and put $u=\pi(z)=\sum_{i\le n}m_is_i$. We show $N(z)>1$. If $\norm{u}_1>1$ this is clear. Otherwise $\abs{\sum_{i<n}m_i\alpha_i}=\abs{\psi_{n-1}(u-m_ns_n)}\le C_{n-1}(1+\abs{m_n}\norm{s_n}_1)$, and $\abs{\Phi(u)}\le\norm{u}_1\log k_n\le\log k_n$ by \cref{prop:Y-basics}\ref{it:Y5}. Therefore
\[
N(z)\ge\Bigl\lvert m_n\alpha_n+\sum_{i<n}m_i\alpha_i-\Phi(u)\Bigr\rvert\ge\abs{m_n}\bigl(\alpha_n-C_{n-1}\norm{s_n}_1\bigr)-C_{n-1}-\log k_n>1,
\]
using $\abs{m_n}\ge 1$ and $\alpha_n-C_{n-1}\norm{s_n}_1>0$. Hence the open set $\{y\in Y : \norm{y}<c_1\}$ meets $D$ only in $0$, and $D$ is discrete. Its projection contains $\{s_n\}$ and is dense.

(ii) The quotient map $Y\to Y/D$ by a discrete subgroup is a local homeomorphism, so local compactness of $Y/D$ would imply that of $Y$, contradicting \cref{prop:Y-basics}\ref{it:Y1}.
\end{proof}

\begin{proposition}[label=prop:no-stormy-quotient]
Let $D\le Y$ be a closed subgroup such that $\pi(D)$ is dense in $\ell^1$. Then the abelian Polish group $Y/D$ carries no stormy pseudo-length.
\end{proposition}

\begin{proof}
Let $q\colon Y\to Y/D$ be the quotient map, and suppose that $\ell$ is a stormy pseudo-length on $Y/D$. Then $\mu=\ell\circ q$ is a continuous invariant pseudo-length on $Y$ with $\ker\mu=q^{-1}(\ker\ell)$, a closed subgroup containing $D$.

The pseudo-length $\mu$ is stormy. Let $V$ be an open neighbourhood of $0$ in $Y$. Since $q$ is open, $q(V)$ is an open neighbourhood of $0$ in $Y/D$, and there are an open neighbourhood $\bar W$ of $0$ and elements $\bar g_n\in q(V)\setminus(\bar W+\ker\ell)$ satisfying~\eqref{eq:stormy-length}. Choose $g_n\in V$ with $q(g_n)=\bar g_n$. Then $g_n\notin q^{-1}(\bar W)+\ker\mu$, because $q(g_n)\notin\bar W+\ker\ell$. Also $\liminf_n\mu(a+g_n)=\liminf_n\ell(q(a)+\bar g_n)\ge\mu(a)$ for every $a\in Y$.

The pseudo-length $\mu$ does not vanish on $L$. Since $\pi$ is open and $\pi(D)$ is dense, the set $D+L=\pi^{-1}(\pi(D))$ is dense in $Y$. If $L\subseteq\ker\mu$, then the closed subgroup $\ker\mu$ contains $D+L$, so $\ker\mu=Y$ and $\ker\ell=Y/D$. But $\ker\ell\ne Y/D$ for a stormy pseudo-length. So $\mu(te)\ne 0$ for some $t\in\R$, and \cref{thm:no-stormy} gives a contradiction.
\end{proof}

\begin{theorem}[store=thm-main,label=thm:main]
Let $Y$ be Kalton's space (\cref{def:Y}), $\pi\colon Y\to\ell^1$ its canonical quotient map, and $D\le Y$ a closed subgroup such that $\pi(D)$ is dense in $\ell^1$. Then every Borel action of the Polish group $Y/D$ on a standard Borel space has an essentially countable orbit equivalence relation. Discrete subgroups $D$ with these properties exist, and for every such $D$ the group $Y/D$ is not locally compact.
\end{theorem}

\begin{proof}
The group $Y/D$ is an abelian Polish group, since $D$ is closed. By \cref{prop:no-stormy-quotient} it carries no stormy pseudo-length, so by the implication from (i) to (iii) of \cref{thm:criterion} every orbit equivalence relation $E$ of a Borel action of $Y/D$ is essentially countable. The remaining assertions are \cref{prop:D}.
\end{proof}

\subsection{Noncontracting metrics}
\label{sec:quotients-kmpz}

Kechris, Malicki, Panagiotopoulos and Zielinski asked whether every non-locally compact abelian Polish group $G$ admits a compatible invariant metric $d$ with the following property: for every open neighbourhood $V$ of $0$ there is an open neighbourhood $W\subseteq V$ of $0$ such that for every finite set $A\subseteq G$ there is $g\in V\setminus W$ with $d(g,a)\ge d(0,a)$ for all $a\in A$~\cite[Question~3.4]{KMPZ2022}. A positive answer would have given, for every such group, a Borel action whose orbit equivalence relation is not essentially countable, as in their proof for Banach spaces. We show that the answer is negative, even for the following weaker property.

\begin{definition}[label=def:approx-noncontracting]
A compatible invariant metric $d$ on an abelian Polish group $G$ is \emph{approximately noncontracting} if for every open neighbourhood $V$ of $0$ there is an open neighbourhood $W\subseteq V$ of $0$ such that for every finite set $A\subseteq G$ and every $\eta>0$ there is $g\in V\setminus W$ with $d(g,a)\ge d(0,a)-\eta$ for all $a\in A$.
\end{definition}

\begin{corollary}[label=cor:kmpz]
Let $D\le Y$ be a closed subgroup such that $\pi(D)$ is dense in $\ell^1$. Neither $Y$ nor $Y/D$ admits an approximately noncontracting compatible invariant metric. In particular, if $D$ is discrete, $Y/D$ is a non-locally compact abelian Polish group for which~\cite[Question~3.4]{KMPZ2022} has a negative answer, and the same holds for $Y$.
\end{corollary}

\begin{proof}
Let $d$ be an approximately noncontracting compatible invariant metric on $G\in\{Y,Y/D\}$ and put $\ell(g)=d(0,g)$, a continuous invariant pseudo-length with $\ker\ell=\{0\}$. We show that $\ell$ is stormy. Given $V$, take $W$ as in \cref{def:approx-noncontracting}, finite sets $A_1\subseteq A_2\subseteq\cdots$ with dense union, and $g_n\in V\setminus W$ with $d(g_n,a)\ge d(0,a)-1/n$ for $a\in A_n$. Then $g_n\notin W+\ker\ell$, and since the functions $b\mapsto d(g_n,b)$ are uniformly $1$-Lipschitz, $\liminf_n\ell(b-g_n)=\liminf_nd(g_n,b)\ge\ell(b)$ extends by density from $\bigcup_mA_m$ to all $b\in G$. Taking $b=-a$ and using symmetry gives~\eqref{eq:stormy-length}. For $G=Y/D$ this contradicts \cref{prop:no-stormy-quotient}. For $G=Y$ we have $\ell(e)>0$, which contradicts \cref{thm:no-stormy}. A metric with the property in~\cite[Question~3.4]{KMPZ2022} is approximately noncontracting, and $Y/D$ is not locally compact for discrete $D$ by \cref{prop:D}.
\end{proof}

\section{The additivity defect of \texorpdfstring{$\Phi$}{Phi} along block sequences}
\label{sec:defect}

This section proves \cref{thm:defect}, the main analytic result of the paper. It says that Kalton's functional $\Phi$ is far from additive on the sums of subfamilies of any block sequence with vanishing masses and divergent total mass. The proof combines the bounded mixing deficit of \cref{thm:bmd}, proved in \cref{sec:bmd}, with Kalton's estimates \ref{it:K3}--\ref{it:K5}. The construction follows Kalton's proof of~\cite[Theorem~5.1]{Kalton1995}.

\begin{theorem}[store=thm-defect, label=thm:defect, name={Additivity defect}]
Let $\Phi$ be Kalton's functional for Kalton's lattice norm (\cref{def:indicator,def:kalton-lattice}), and let $(u_i)_{i \ge 1}$ be a block sequence in $\coo$ with $\norm{u_i}_1 \to 0$ and $\sum_i \norm{u_i}_1 = \infty$. Then for every $r > 0$,
\[
\sup\Bigl\{ \bigl\lvert \dfc_\Phi(u_i : i \in R) \bigr\rvert : R \subseteq \N \text{ finite},\ \sum_{i \in R} \norm{u_i}_1 \le r \Bigr\} = \infty .
\]
\end{theorem}

In terms of Kalton's space, the theorem says that for the vectors $s_i = (\Phi(u_i), u_i) \in Y_0$ and every $r > 0$, the sums $\sum_{i \in R} s_i$ over finite sets $R$ with $\sum_{i \in R} \norm{u_i}_1 \le r$ are unbounded in $Y_0$: by \cref{prop:Y-basics}\ref{it:Y3}, $N(\sum_{i \in R} s_i) = \abs{\dfc_\Phi(u_i : i \in R)} + \sum_{i \in R} \norm{u_i}_1$.

\subsection{Notation and strategy}

Throughout this section $(u_i)$ is a block sequence in $\coo$. For a finite set $S \subseteq \N$ of indices we write
\[
u_S = \sum_{i \in S} u_i, \qquad U^\pm_S = \sum_{i \in S} u_i^\pm, \qquad m(S) = \sum_{i \in S} \norm{u_i}_1, \qquad \mu(S) = \norm{U^+_S}_1,
\]
so that $u_S^\pm = U^\pm_S$ and $m(S) = \norm{u_S}_1$. We abbreviate the defects of the singleton decomposition of $S$ as
\[
\dfc_\Phi(S) = \dfc_\Phi(u_i : i \in S), \qquad \dfc^\pm(S) = \dfc_I(u_i^\pm : i \in S).
\]
Since $u_i < u_{i+1}$ for all $i$, the support of $u_i$ lies in $[i, \infty)$. Hence if $S \subseteq (N, \infty)$, then $\supp u_S \subseteq (N, \infty)$.

Let $S = Q_1 \sqcup \dots \sqcup Q_n$ be a partition of a finite nonempty set $S$ into nonempty sets. Since $u_{Q_j}^\pm = U^\pm_{Q_j}$, \cref{cor:factor-consequences}\ref{it:linearization}, applied to the vectors $u_{Q_1}, \dots, u_{Q_n}, u_S$ of total mass $2m(S)$, expresses the additivity defect through the mixing deficits of the positive and negative parts:
\begin{equation}
\label{eq:defect-coarse}
\bigl\lvert \dfc_\Phi(u_{Q_1}, \dots, u_{Q_n}) - \dfc_I(U^+_{Q_1}, \dots, U^+_{Q_n}) + \dfc_I(U^-_{Q_1}, \dots, U^-_{Q_n}) \bigr\rvert \le \frac{2}{e}\, m(S),
\end{equation}
and in particular, for the partition into singletons,
\begin{equation}
\label{eq:defect-singleton}
\bigl\lvert \dfc_\Phi(S) - \dfc^+(S) + \dfc^-(S) \bigr\rvert \le \frac{2}{e}\, m(S).
\end{equation}

We first prove the theorem under the extra assumption $\norm{u_i^-}_1 \le \norm{u_i^+}_1$ (\cref{prop:defect-signed}), and the general case follows by oddness of $\Phi$. Suppose that $\abs{\dfc_\Phi(R)}$ is bounded on sets of small mass. By~\eqref{eq:defect-singleton}, the additivity defect is, up to a linear error, the difference $\dfc^+ - \dfc^-$. We build a set $R$ of indices in three levels: $k$ \emph{rows}, each row made of $M_j$ \emph{packets}, each packet split into many \emph{blocks} (\cref{fig:rows}). On the negative parts we place a special sequence of length $k$, whose $j$-th member is an ordinary $M_j$-form made of the Lozanovskii factors of the packets of row $j$. By \ref{it:K3} this gives a lower bound for $I(U^-_R)$. On the positive parts, the blocks of a packet mix with bounded deficit by \cref{thm:bmd}, so the normalized mass-weighted sum of the dual factors of the blocks of a packet is an average in the sense of \cref{def:kalton-classes}. Kalton's lemmas \ref{it:K4} and \ref{it:K5} then bound $I(U^+_R)$ from above. Comparing the two bounds shows that merging the packets of $R$ has an additivity defect of order $\mu(R) \log f(k)$, while the defects inside the packets are bounded below by $-O(\mu(R))$. Hence $\dfc_\Phi(R)$ is large.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \draw[->] (0,-0.75) -- (13.2,-0.75) node[right] {indices};
  \foreach \a/\b/\lab in {0.3/4.1/{R_1}, 4.5/8.3/{R_2}, 9.6/12.9/{R_k}} {
    \draw[decorate,decoration={brace,amplitude=5pt}] (\a,1.35) -- (\b,1.35) node[midway,above=5pt] {$\lab$};
  }
  \node at (8.95,0.6) {$\cdots$};
  \foreach \a/\b in {0.3/1.4, 1.6/2.6, 3.1/4.1} { \draw[thick] (\a,0.6) rectangle (\b,1.05); }
  \node at (2.85,0.83) {\tiny$\cdots$};
  \foreach \a/\b in {4.5/5.6, 5.8/6.9, 7.2/8.3} { \draw[thick] (\a,0.6) rectangle (\b,1.05); }
  \foreach \a/\b in {9.6/10.7, 10.9/11.7, 11.9/12.9} { \draw[thick] (\a,0.6) rectangle (\b,1.05); }
  \foreach \x in {0.45,0.6,...,1.3} { \draw (\x,0.6) -- (\x,1.05); }
  \draw[->] (0.85,0.55) -- (0.85,0.15) node[below] {blocks $S^{1,1}_\nu$};
  \draw[->] (6.35,0.55) -- (6.35,0.15) node[below] {packet $Q^{2,2}$};
\end{tikzpicture}
\caption{The set $R$ in the proof of \cref{prop:defect-signed}: $k$ rows $R_1 < \dots < R_k$, row $R_j$ made of $M_j$ packets $Q^{j,q}$ of comparable mass, each packet split into many blocks $S^{j,q}_\nu$ that mix with bounded deficit.}
\label{fig:rows}
\end{figure}

\subsection{Packets}

The following lemma produces the packets. It is the only place where \cref{thm:bmd} and the assumed bound on the additivity defect enter. A packet is a finite set of indices whose positive parts become one term $z_{j,q}$ of a rapidly increasing sequence in \cref{prop:defect-signed}, and whose negative parts carry one piece of an ordinary form. Packets have prescribed mass. Their blocks mix with bounded deficit (property \ref{it:P3}), and merging inside a packet does not create a large negative additivity defect (property \ref{it:P4}). We use the \emph{greedy chunking} of a finite sequence of positive numbers $w_1, \dots, w_n$, each at most $\tau$: cut the sequence from the left into consecutive groups, closing a group as soon as its sum is at least $\tau$. The closed groups have sums in $[\tau, 2\tau)$, and the remaining group has sum less than $\tau$.

\begin{lemma}[label=lem:packets, name={Packets}]
Let $(u_i)$ be a block sequence in $\coo$ with $\norm{u_i}_1 \to 0$, $\sum_i \norm{u_i}_1 = \infty$ and $\norm{u_i^-}_1 \le \norm{u_i^+}_1$ for all $i$, so that $\mu(S) \le m(S) \le 2\mu(S)$ for every finite $S$. Let $r > 0$ and $\gamma \ge 0$ be such that $\abs{\dfc_\Phi(R)} \le \gamma$ for every finite $R$ with $m(R) \le r$. Put
\[
\theta = \frac{r}{4}, \qquad \gamma_1 = 6C_0, \qquad \gamma_2 = \frac{3\gamma}{2\theta} + \frac{4}{e} + 3C_0,
\]
where $C_0$ is the constant of \cref{thm:bmd}. Then for every $\beta_0 \in (0, \theta/2]$, every integer $J \ge 1$ and every $N_0 \in \N$ there are a finite set $Q \subseteq (N_0, \infty)$ and a partition $Q = S_1 \sqcup \dots \sqcup S_{J'}$ into nonempty sets $S_1 < \dots < S_{J'}$ with $J \le J' \le 3J$ such that:
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item\label{it:P1} $\beta_0 \le \mu(Q) < 2\beta_0$;
\item\label{it:P2} $\mu(S_\nu) \le \mu(Q)/J$ for $1 \le \nu \le J'$;
\item\label{it:P3} $\dfc_I(U^+_{S_1}, \dots, U^+_{S_{J'}}) \le \gamma_1\, \mu(Q)$;
\item\label{it:P4} $\dfc^-(Q) - \dfc^+(Q) \le \gamma_2\, \mu(Q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We take a piece $P$ with bounded mixing deficit from \cref{thm:bmd}, cut it greedily into candidate packets and superblocks, and use the assumed bound on $\dfc_\Phi$ to find one packet satisfying \ref{it:P4}.

Put $\rho = \beta_0/(3J)$ and $s = 8\theta$, and choose an integer $M \ge 2$ with $s/M \le \rho$. The vectors $u_i^+$ form a block sequence in $\coop$ (they are nonzero since $\norm{u_i^+}_1 \ge \norm{u_i}_1/2$) with $\norm{u_i^+}_1 \to 0$ and $\sum_i \norm{u_i^+}_1 = \infty$. By \cref{thm:bmd} there are finite sets $T_1 < \dots < T_M$ in $(N_0, \infty)$ with $\mu(T_t) \in [s/(2M), s/M] \subseteq (0, \rho]$, such that $P = T_1 \cup \dots \cup T_M$ satisfies $\mu(P) \in [s/2, s] = [4\theta, 8\theta]$ and
\[
\dfc_I(U^+_{T_1}, \dots, U^+_{T_M}) \le C_0\, \mu(P).
\]
Apply greedy chunking with $\tau = \beta_0$ to the masses $\mu(T_1), \dots, \mu(T_M)$, which are at most $\rho \le \beta_0$. Each closed group gives a \emph{candidate packet}, the union of its sets $T_t$, of mass in $[\beta_0, 2\beta_0)$, and the remaining group is discarded. Apply greedy chunking with $\tau = \theta$ to the masses of the candidate packets, which are less than $2\beta_0 \le \theta$. Each closed group gives a \emph{superblock} of mass in $[\theta, 2\theta)$, and again the remaining group is discarded. The union $P^\circ$ of the superblocks has mass $\mu(P^\circ) \ge \mu(P) - \beta_0 - \theta \ge \mu(P) - 2\theta \ge \mu(P)/2 > 0$, so there is at least one superblock.

In the rest of the proof, $\dfc_I(\text{$T$'s in $A$})$ denotes the mixing deficit of the vectors $U^+_{T_t}$ with $T_t \subseteq A$, and similarly for candidate packets. By the chain rule and monotonicity (\cref{lem:indicator-basic}\ref{it:ib-chain}, \ref{it:ib-mono}),
\[
\sum_{b} \Bigl( \dfc_I(\text{packets in } b) + \sum_{Q' \subseteq b} \dfc_I(\text{$T$'s in } Q') \Bigr) \le \dfc_I(\text{$T$'s in } P^\circ) \le C_0\, \mu(P) \le 2C_0 \sum_b \mu(b),
\]
where $b$ runs over the superblocks and $Q'$ over the candidate packets. Hence there is a superblock $P'$ with
\begin{equation}
\label{eq:good-superblock}
\dfc_I(\text{packets in } P') + \sum_{Q' \subseteq P'} \dfc_I(\text{$T$'s in } Q') \le 2C_0\, \mu(P').
\end{equation}
Let $Q_1, \dots, Q_n$ be the candidate packets in $P'$, and call $Q_j$ \emph{good} if $\dfc_I(\text{$T$'s in } Q_j) \le 6C_0\, \mu(Q_j)$. By \eqref{eq:good-superblock}, the packets that are not good have total mass at most $\mu(P')/3$. Let $G$ be the set of $j$ with $Q_j$ good, and let $P'' = \bigcup_{j \in G} Q_j$. Then $\mu(P'') \ge \tfrac23 \mu(P') \ge \tfrac23\theta$, and $m(P'') \le 2\mu(P') < 4\theta = r$. Hence $\abs{\dfc_\Phi(P'')} \le \gamma$.

The next estimate concerns the average of $\dfc^-(Q_j) - \dfc^+(Q_j)$ over $j \in G$. By the chain rule applied to the singleton decomposition of $P''$ grouped along the $Q_j$, $j \in G$,
\[
\sum_{j \in G} \bigl(\dfc^-(Q_j) - \dfc^+(Q_j)\bigr) = \bigl(\dfc^-(P'') - \dfc^+(P'')\bigr) - \dfc_I(U^-_{Q_j} : j \in G) + \dfc_I(U^+_{Q_j} : j \in G).
\]
By \eqref{eq:defect-singleton}, the first term is at most $-\dfc_\Phi(P'') + \tfrac{2}{e} m(P'') \le \gamma + \tfrac{4}{e}\mu(P'')$. The second term is nonpositive. By monotonicity and \eqref{eq:good-superblock}, the third term is at most $\dfc_I(U^+_{Q_1}, \dots, U^+_{Q_n}) \le 2C_0\,\mu(P') \le 3C_0\,\mu(P'')$. Since $\gamma \le \tfrac{3\gamma}{2\theta}\, \mu(P'')$, we get
\[
\sum_{j \in G} \bigl(\dfc^-(Q_j) - \dfc^+(Q_j)\bigr) \le \gamma_2\, \mu(P'') = \gamma_2 \sum_{j \in G} \mu(Q_j).
\]
Choose $j \in G$ with $\dfc^-(Q_j) - \dfc^+(Q_j) \le \gamma_2\, \mu(Q_j)$ and let $Q = Q_j$. Then $Q \subseteq (N_0, \infty)$, and \ref{it:P1} and \ref{it:P4} hold.

Finally, put $\tau = \mu(Q)/(3J)$. The sets $T_t \subseteq Q$ have masses at most $\rho = \beta_0/(3J) \le \tau$. Apply greedy chunking with this $\tau$ and merge the remaining group into the last closed group (there is a closed group, since $\mu(Q) \ge \tau$). This gives consecutive sets $S_1 < \dots < S_{J'}$, unions of sets $T_t$, with $\mu(S_\nu) \in [\tau, 3\tau)$. Hence $\mu(S_\nu) \le \mu(Q)/J$, which is \ref{it:P2}, and $\mu(Q)/(3\tau) \le J' \le \mu(Q)/\tau$, that is, $J \le J' \le 3J$. By the chain rule, $\dfc_I(U^+_{S_1}, \dots, U^+_{S_{J'}}) \le \dfc_I(\text{$T$'s in } Q) \le 6C_0\, \mu(Q)$ because $Q$ is good. This is \ref{it:P3}.
\end{proof}

The bounded mixing deficit \ref{it:P3} turns the dual factors of the blocks into an average in the sense of \cref{def:kalton-classes}. \Cref{lem:packet-vector} plays the role of~\cite[Lemma~5.3]{Kalton1995}, which rests on~\cite[Lemma~3.5]{Kalton1995} and~\cite[Proposition~2.3]{OdellSchlumprecht1994}. Our proof is different.

\begin{lemma}[label=lem:packet-vector, name={Packet vectors}]
In the situation of \cref{lem:packets}, put $p_\nu = \mu(S_\nu)/\mu(Q)$, $z = \sum_{\nu=1}^{J'} p_\nu\, z_{U^+_{S_\nu}}$ and $z_Q = z/\norm{z}_Z$, and let $\kappa = 3e^{\gamma_1}$. Then $\supp z_Q = \supp U^+_Q$, $z_Q \in \lambda(J', \kappa)$, and $p_\nu\, z_{U^+_{S_\nu}} \le z_Q$ coordinatewise for every $\nu$.
\end{lemma}

\begin{proof}
By \cref{cor:factor-consequences}\ref{it:mixture} and \ref{it:P3}, $e^{-\gamma_1} \le \norm{z}_Z \le 1$. The vectors $U^+_{S_1} < \dots < U^+_{S_{J'}}$ are nonzero and successive, and $z_Q$ restricted to $\supp U^+_{S_\nu}$ equals $p_\nu z_{U^+_{S_\nu}}/\norm{z}_Z$. This restriction has $Z$-norm $p_\nu/\norm{z}_Z \le e^{\gamma_1}/J \le 3e^{\gamma_1}/J'$, by \ref{it:P2} and $J' \le 3J$. Writing $z_Q = (J')^{-1} \sum_\nu J' z_Q \mathbf{1}_{\supp U^+_{S_\nu}}$ shows $z_Q \in \lambda(J', \kappa)$. The last claim follows from $\norm{z}_Z \le 1$.
\end{proof}

\subsection{The case of dominant positive parts}

The following proposition is \cref{thm:defect} under the additional assumption that the positive part of each $u_i$ carries at least half of its mass.

\begin{proposition}[label=prop:defect-signed, name={Dominant positive parts}]
Let $(u_i)$ be a block sequence in $\coo$ with $\norm{u_i}_1 \to 0$, $\sum_i \norm{u_i}_1 = \infty$ and $\norm{u_i^-}_1 \le \norm{u_i^+}_1$ for all $i$ (so that $m(S) \le 2\mu(S)$ for every finite $S$). Then for every $r > 0$ the additivity defect $\abs{\dfc_\Phi(R)}$ is unbounded on the finite sets $R$ with $m(R) \le r$.
\end{proposition}

\begin{proof}
Suppose, towards a contradiction, that $r > 0$ and $\gamma \ge 0$ satisfy $\abs{\dfc_\Phi(R)} \le \gamma$ whenever $m(R) \le r$. Let $\theta, \gamma_1, \gamma_2$ be as in \cref{lem:packets} and $\kappa = 3e^{\gamma_1}$ as in \cref{lem:packet-vector}, and put
\[
\gamma_3 = \gamma_1 + \log\bigl(32\kappa(\kappa + 1)\bigr), \qquad \gamma_4 = \gamma_3 + \log 2 + \gamma_2 + \frac{8}{e}.
\]
Since $\cP_1$ is infinite, we can fix $k \in \cP_1$ with $f(k) > 100\kappa^2$ and
\begin{equation}
\label{eq:choice-k}
\frac{\theta}{4} \log f(k) > \gamma + \gamma_4\, \theta .
\end{equation}

\emph{Construction.} We construct finite sets of indices $R_1 < \dots < R_k$ (the rows) and vectors $h_1 < \dots < h_k$ in $\mathcal{Q}_+$ by recursion on $j \in \{1, \dots, k\}$. Let $M_1 = p_{2k}$, and for $j \ge 2$ let $M_j = \sigma(h_1, \dots, h_{j-1})$. Then $M_j \in \cP_2$. Put $\beta_j = \theta/(2kM_j) \le \theta/2$. Row $j$ consists of $M_j$ packets $Q^{j,1} < \dots < Q^{j,M_j}$, obtained one after another from \cref{lem:packets} with the parameters $\beta_0 = \beta_j$, $J = J_{j,q}$ and $N_0 = N_{j,q}$, where
\[
J_{j,1} = \bigl\lceil 4\kappa\, 2^{36 M_j^2} \bigr\rceil, \qquad J_{j,q} = \bigl\lceil 2^{4\, b(z_{j,q-1})^2} \bigr\rceil \quad (2 \le q \le M_j),
\]
and $N_{j,q} = b(u_{Q'}) + 1$ for the packet $Q'$ constructed just before $Q^{j,q}$ (for the first packet, $N_{1,1} = 1$). Here $z_{j,q} = z_{Q^{j,q}}$ is the packet vector of \cref{lem:packet-vector}, and we write $S^{j,q}_1 < \dots < S^{j,q}_{J'_{j,q}}$ for the blocks of $Q^{j,q}$. Every index of a packet exceeds $b(u_{Q'}) + 1$ for the previous packet $Q'$, so all coordinates in the support of $u_{Q^{j,q}}$ exceed $b(u_{Q'}) + 1$. In particular $z_{j,1} < \dots < z_{j,M_j}$, and since $z_{j,q} \in \lambda(J'_{j,q}, \kappa)$ with $J'_{j,q} \ge J_{j,q}$,
\[
(z_{j,1}, \dots, z_{j,M_j}) \in \RIS(M_j; \kappa).
\]
Let $R_j = Q^{j,1} \cup \dots \cup Q^{j,M_j}$ and let $E_j$ be the interval $[a(u_{R_j}),\, b(u_{R_j}) + 1]$ of $\N$. Then $E_1 < \dots < E_k$.

The vector $h_j$ is an ordinary $M_j$-form with one piece for each packet of row $j$. For $q \le M_j$ choose a vector $h_j^{(q)} \in \mathcal{Q}_+$ as follows. If $U^-_{Q^{j,q}} \ne 0$, let $x^-_{j,q} = x_{U^-_{Q^{j,q}}}$, and choose $h_j^{(q)}$ supported on $\supp U^-_{Q^{j,q}}$ with rational coordinates
\[
\frac{x^-_{j,q}(n)}{2 f(M_j)} \le h_j^{(q)}(n) \le \frac{3\,x^-_{j,q}(n)}{4 f(M_j)} \qquad (n \in \supp U^-_{Q^{j,q}}).
\]
If $U^-_{Q^{j,q}} = 0$, let $h_j^{(q)} = t\, e_d$ with $d = b(u_{Q^{j,q}}) + 1$ and a rational $t \in (0, 1/(8 f(M_j))]$. Put $h_j = \sum_{q=1}^{M_j} h_j^{(q)} \in \mathcal{Q}_+$. The vectors $f(M_j)\, h_j^{(q)}$ are nonzero and successive, and they have $X$-norm at most $3/4$, because $\norm{\cdot}_X$ is a lattice norm, $\norm{x^-_{j,q}}_X = 1$ and $\norm{e_d}_X = 1$ by \ref{it:K1}. So $h_j$ is an ordinary $M_j$-form, and $(h_1, \dots, h_k)$ is a special sequence of length $k$ with arities $M_1, \dots, M_k$. Moreover $\supp h_j \subseteq E_j$, and $\supp h_j$ is disjoint from $\supp U^+_{R_j}$, which contains the supports of the $z_{j,q}$.

Let $R = R_1 \cup \dots \cup R_k$. By \ref{it:P1}, $\mu(R_j) \in [M_j \beta_j, 2M_j\beta_j) = [\theta/(2k), \theta/k)$, so $\mu(R) \in [\theta/2, \theta)$ and $m(R) \le 2\mu(R) < 2\theta < r$.

\emph{Upper bound for $I(U^+_R)$.} Apply \cref{cor:factor-consequences}\ref{it:local-factor} to the decomposition of $U^+_R$ into the vectors $U^+_{S^{j,q}_\nu}$, with the weights $\omega_{j,q,\nu} = 2\beta_j f(M_j)\, p^{j,q}_\nu$, where $p^{j,q}_\nu = \mu(S^{j,q}_\nu)/\mu(Q^{j,q})$. Since $\mu(Q^{j,q}) < 2\beta_j$ by \ref{it:P1},
\[
\norm{U^+_{S^{j,q}_\nu}}_1 \log \frac{\norm{U^+_{S^{j,q}_\nu}}_1}{\omega_{j,q,\nu}} = \mu(S^{j,q}_\nu) \log \frac{\mu(Q^{j,q})}{2\beta_j f(M_j)} \le -\mu(S^{j,q}_\nu) \log f(M_j).
\]
Next, by \cref{lem:packet-vector}, the vector $\tilde z = \sum_{j,q,\nu} \omega_{j,q,\nu}\, z_{U^+_{S^{j,q}_\nu}}$ satisfies, coordinatewise,
\[
\tilde z \le \sum_{j=1}^k 2\beta_j f(M_j)\, w_j, \qquad w_j = \sum_{q=1}^{M_j} z_{j,q}.
\]
By \ref{it:K4}, $\norm{w_j}_Z \le (\kappa + 1)M_j/f(M_j)$, so $2\beta_j f(M_j)\, w_j \le (\theta/k)(\kappa + 1)\, \hat z_j$, where $\hat z_j = w_j/\norm{w_j}_Z \in \Lambda(M_j, \kappa)$. The vector $\hat z_j$ is supported in $E_j$ and disjoint from $\supp h_j$. By \ref{it:K5} with $A = \{1, \dots, k\}$, and since $\norm{\cdot}_Z$ is a lattice norm,
\[
\norm{\tilde z}_Z \le \frac{\theta(\kappa + 1)}{k} \cdot \frac{16\kappa k}{f(k)} = \frac{16\kappa(\kappa + 1)\theta}{f(k)} \le \frac{32\kappa(\kappa + 1)}{f(k)}\, \mu(R).
\]
Finally, $\sum_\nu I(U^+_{S^{j,q}_\nu}) = I(U^+_{Q^{j,q}}) + \dfc_I(U^+_{S^{j,q}_1}, \dots) \le I(U^+_{Q^{j,q}}) + \gamma_1\, \mu(Q^{j,q})$ by \ref{it:P3}. Inserting these three estimates into \cref{cor:factor-consequences}\ref{it:local-factor} gives
\begin{equation}
\label{eq:upper-plus}
\dfc_I\bigl(U^+_{Q^{j,q}} : j, q\bigr) \ge \sum_{j=1}^k \mu(R_j) \log f(M_j) + \mu(R) \log f(k) - \gamma_3\, \mu(R).
\end{equation}

\emph{Lower bound for $I(U^-_R)$.} By \ref{it:K3}, $h^* = f(k)^{-1/2} \sum_{j} h_j \in B_X^+$. On $\supp U^-_{Q^{j,q}}$ we have $h^* \ge x^-_{j,q}/(2 f(M_j) f(k)^{1/2})$. Hence, for every packet with $U^-_{Q^{j,q}} \ne 0$,
\[
\ip{U^-_{Q^{j,q}}}{\log h^*} \ge I(U^-_{Q^{j,q}}) - \norm{U^-_{Q^{j,q}}}_1 \Bigl(\log f(M_j) + \tfrac12 \log f(k) + \log 2\Bigr),
\]
and summing over all packets gives, since $I(U^-_R) \ge \ip{U^-_R}{\log h^*}$ (trivially if $U^-_R = 0$),
\begin{equation}
\label{eq:lower-minus}
\dfc_I\bigl(U^-_{Q^{j,q}} : j, q\bigr) \le \sum_{j=1}^k \norm{U^-_{R_j}}_1 \log f(M_j) + \frac12 \norm{U^-_R}_1 \log f(k) + \norm{U^-_R}_1 \log 2 .
\end{equation}

\emph{Conclusion.} The hypothesis $\norm{u_i^-}_1 \le \norm{u_i^+}_1$ gives $\norm{U^-_{R_j}}_1 \le \mu(R_j)$ and $\norm{U^-_R}_1 \le \mu(R)$. Also $\log f(M_j) > 0$. Subtracting \eqref{eq:lower-minus} from \eqref{eq:upper-plus}, the row terms have a nonnegative sum, and
\[
\dfc_I\bigl(U^+_{Q^{j,q}} : j, q\bigr) - \dfc_I\bigl(U^-_{Q^{j,q}} : j, q\bigr) \ge \frac12 \mu(R) \log f(k) - (\gamma_3 + \log 2)\, \mu(R).
\]
By \eqref{eq:defect-coarse} and $m(R) \le 2\mu(R)$, the same lower bound holds for $\dfc_\Phi(u_{Q^{j,q}} : j, q)$ after subtracting $\tfrac{4}{e}\mu(R)$. By \eqref{eq:defect-singleton} and \ref{it:P4}, every packet satisfies $\dfc_\Phi(Q^{j,q}) \ge \dfc^+(Q^{j,q}) - \dfc^-(Q^{j,q}) - \tfrac{4}{e}\mu(Q^{j,q}) \ge -(\gamma_2 + \tfrac{4}{e})\,\mu(Q^{j,q})$. By the chain rule,
\[
\dfc_\Phi(R) = \dfc_\Phi\bigl(u_{Q^{j,q}} : j, q\bigr) + \sum_{j, q} \dfc_\Phi(Q^{j,q}) \ge \mu(R)\Bigl(\frac12 \log f(k) - \gamma_4\Bigr).
\]
By \eqref{eq:choice-k}, $\tfrac12 \log f(k) - \gamma_4 > 2\gamma/\theta \ge 0$, so with $\mu(R) \ge \theta/2$,
\[
\dfc_\Phi(R) \ge \frac{\theta}{4} \log f(k) - \frac{\gamma_4\, \theta}{2} > \gamma .
\]
Since $m(R) < r$, this contradicts the choice of $\gamma$.
\end{proof}

\begin{proof}[Proof of \cref{thm:defect}]
One of the sets $J_\pm = \{i : \pm(\norm{u_i^+}_1 - \norm{u_i^-}_1) \ge 0\}$ satisfies $\sum_{i \in J_\pm} \norm{u_i}_1 = \infty$. Reversing the signs of the $u_i$ if necessary (using $(-u)^\pm = u^\mp$), we may assume that this holds for $J_+$. Since $\Phi$ is odd, this does not change $\abs{\dfc_\Phi}$ on any subfamily, so \cref{prop:defect-signed} applied to $(u_i)_{i \in J_+}$ proves the theorem.
\end{proof}

\begin{remark}[label=rem:defect-lattice]
\Cref{thm:defect} depends on the choice of the lattice norm. If $\norm{\cdot}_Z = \norm{\cdot}_\infty$, then $\norm{\cdot}_X = \norm{\cdot}_1$, Gibbs' inequality gives $x_u = u/\norm{u}_1$ for nonzero $u \in \coop$, and the functional of \cref{def:indicator} becomes $\Phi(u) = \sum_{n \in \supp u} u(n) \log(\abs{u(n)}/\norm{u}_1)$ for $u \ne 0$. For the block sequence $u_i = i^{-1}(e_{2i} - e_{2i+1})$ and every finite $R$, the coordinates $2i$ and $2i+1$ of $u_R$ contribute opposite terms, so $\Phi(u_R) = 0$. Hence $\dfc_\Phi(u_i : i \in R) = 0$ for all $R$, although $\norm{u_i}_1 \to 0$ and $\sum_i \norm{u_i}_1 = \infty$. Accordingly, \cref{thm:bmd} fails for this norm: for nonzero vectors $V_1, \dots, V_M \in \coop$ with pairwise disjoint supports the mixing deficit is $\dfc_I(V_1, \dots, V_M) = \sum_t \norm{V_t}_1 \log(\norm{V}_1/\norm{V_t}_1)$ with $V = \sum_t V_t$, which is at least $\norm{V}_1 \log(M/2)$ under the mass conditions of \cref{thm:bmd}.
\end{remark}

\section{Bounded mixing deficit in Kalton's lattice}
\label{sec:bmd}

This section proves that block sequences of nonnegative vectors in Kalton's lattice can be merged at bounded cost. Throughout, $\norm{\cdot}_Z$ is the norm of Kalton's lattice (\cref{def:kalton-lattice}), $\norm{\cdot}_X$ is its dual norm on $\coo$, $B_X^+ = \{x \in \coop : \norm{x}_X \le 1\}$, and $I$ is the indicator of $\norm{\cdot}_X$ (\cref{def:indicator}). For a finite set $F \subseteq \N$ we write $\coop(F) = \{v \in \coop : \supp v \subseteq F\}$.

\begin{theorem}[store=thm-bmd, label=thm:bmd, name={Bounded mixing deficit}]
Let $I$ be the indicator of the dual norm $\norm{\cdot}_X$ of Kalton's lattice norm (\cref{def:indicator,def:kalton-lattice}), and let $(v_i)_{i \ge 1}$ be a block sequence in $\coop$ with $\norm{v_i}_1 \to 0$ and $\sum_{i} \norm{v_i}_1 = \infty$. Then for every $s > 0$, every integer $M \ge 2$ and every $N_0 \in \N$ there are finite sets $T_1 < T_2 < \dots < T_M$ of indices, all contained in $(N_0, \infty)$, such that the vectors $V_t = \sum_{i \in T_t} v_i$ satisfy
\[
\frac{s}{2M} \le \norm{V_t}_1 \le \frac{s}{M} \quad (1 \le t \le M)
\qquad\text{and}\qquad
\dfc_I(V_1, \dots, V_M) \le C_0\, \norm{V_1 + \dots + V_M}_1 ,
\]
where $C_0 = 6$.
\end{theorem}

The point of \cref{thm:bmd} is that the bound does not depend on $M$. Merging $M$ successive vectors always costs at most $\log f(M)$ per unit of mass: by~\ref{it:K2} and~\cite[Lemma~3.1]{Kalton1995}, $\dfc_I(V_1, \dots, V_M) \le \log f(M) \sum_t \norm{V_t}_1$ for nonzero $V_1 < \dots < V_M$ in $\coop$. This bound tends to infinity with $M$. Kalton combined it with superadditivity of the optimal cost to find, in the linear span of the absolute values of any block sequence, block averages with small normalized mixing deficit (see~\cite[Lemma~5.2]{Kalton1995}). That argument rescales the vectors, which is not possible here: \cref{thm:bmd} concerns sums of subfamilies of the given vectors at a prescribed scale. \Cref{thm:bmd} says that for the sums of a block sequence with vanishing masses one can always choose the pieces so that the cost stays bounded. The constant $C_0 = 6$ is not optimized.

\subsection{Strategy}
\label{subsec:bmd-strategy}

Fix $M$ and choose a parameter $Q \in \cP_2$ with $Q \ge M$. We build $MQ$ successive \emph{blocks}, that is, sums of the $v_i$ over finite sets of indices, each of mass about $s/(MQ)$, and group them into $M$ consecutive groups of $Q$ blocks. The sums $V_t$ of the groups are the vectors of the theorem. By the chain rule for mixing deficits (\cref{lem:indicator-basic}\ref{it:ib-chain}),
\[
\dfc_I(V_1, \dots, V_M) = \dfc_I(\text{all $MQ$ blocks}) - \sum_{t=1}^M \dfc_I(\text{the $Q$ blocks of group $t$}).
\]
So it suffices to show that gluing all blocks is not much more expensive than gluing the blocks inside the groups. Gluing all blocks costs at most $\log f(MQ) \approx \log \log_2 Q$ per unit of mass, by the trivial bound above. If the dual factors of the blocks of a group behaved like Kalton's rapidly increasing sequences (\cref{def:kalton-classes}), their sum would have $Z$-norm about $Q/f(Q)$, as in \ref{it:K4}, and the factor inequality (\cref{lem:factor-ineq}) would show that gluing the $Q$ blocks of a group costs at least $\log \log_2 Q - C$ per unit of mass. The difference would then be bounded.

The difficulty is that the dual factor of a block is only known to have norm $1$. Controlling it amounts to knowing that the pieces of the block themselves glue cheaply, which is the theorem we are proving, at a finer scale. We break this circularity with \emph{boosted potentials}. Here the \emph{octave} of an arity $m$ is $\lfloor\log_2 f(m)\rfloor$ (\cref{subsec:bmd-kalton}), so the forms of one octave have comparable normalizing factors $f(m)$. For a block $u$ and an integer $W$, the potential $\omega_W(u)$ measures how much the maximum of $\ip{u}{\log x}$ increases when, besides $B_X^+$, one allows ordinary forms whose arity lies in the dyadic octaves $0, \dots, W$, multiplied by a boost factor (\cref{def:bmd-potential}). The potentials take values in a bounded interval, so after passing to a subsequence there is a common reference value $\omega_*$: at a suitable level $W_*$ the potentials are almost $\omega_*$, and at every level they eventually exceed $\omega_*$ by at most a little (\cref{lem:bmd-stab}). Measured against the potentials, the two costs become
\begin{align*}
\dfc_I(\text{all blocks}) &\le \bigl(\log f(MQ) + C - \omega_*\bigr)\cdot\text{mass},\\
\dfc_I(\text{blocks of group $t$}) &\ge \bigl(\log \log_2 Q - C - \omega_*\bigr)\cdot\text{mass},
\end{align*}
up to small error terms,
and the unknown quantity $\omega_*$ cancels. The upper bound comes from gluing the optimal boosted vectors of all blocks (\cref{lem:bmd-glue}). The lower bound comes from the dual vectors of the boosted optimization problems. Their pairing with ordinary forms is controlled by first-order optimality (octave suppression, \cref{lem:bmd-potential}), with a geometric series for the octaves that are new for a block (\cref{lem:bmd-pairing}). Special forms of small length are unwrapped. A special form of large length meets at most one block substantially, provided every block is subdivided into many pieces whose potentials are also stabilized (\cref{lem:bmd-subdivided}). These ingredients give the estimate for the norm of the sum of the dual vectors (\cref{prop:bmd-ris}).

Two levels of stabilization are used, for different purposes. The outer level stabilizes the potentials of the blocks themselves, with boost parameter $K = MQ$. It produces the reference value $\omega_*$ and the gluing vector of the upper bound, and its first-order conditions give octave suppression, which controls the ordinary forms. Octave suppression need not control the pieces of a special form after the first piece that meets a block, because their arities can lie outside the octaves that have been stabilized. The inner level takes care of these. Each block is itself a sum of $n_k$ pieces whose potentials are stabilized with boost parameter $n_k$ (\cref{lem:bmd-subdivided}). The coordinates of a special $l$-form are smaller than $l^{-2}$ (\cref{lem:bmd-Z}\ref{it:bz-special}), so the blocks contained in $[1, l)$ contribute little in total. The first block whose largest element is at least $l - 1$ contributes at most $1$, by the norm bound. Every later block, the $k$-th say, satisfies $l \le \max\Gamma_{k-1} + 1$, where $\Gamma_{k-1}$ is the support of the previous block. Since $n_k \ge (\max\Gamma_{k-1}+1)^4$ is chosen after the previous blocks, such lengths satisfy $l \le n_k^{1/4}$, and \cref{lem:bmd-subdivided} shows that the pairing of a special $l$-form with the dual vector of the $k$-th block is at most a constant multiple of $f(l)^{-1/2}$.

The inner estimate holds only on a set that carries all but a fraction $12/n_k$ of the mass of the block. We call the restriction of the block to this set its \emph{head}, and the rest its \emph{tail}. The argument above is applied to the heads. The tails are glued using only the trivial bound, at a cost of $\log f(M)$ per unit of mass. This is harmless, because $n_k \ge 1200\log f(M)$ makes the total mass of the tails at most a fraction $\eta/\log f(M)$ of the total mass. Finally, the lower bound for a group needs, for each block, a factorization of its head as $\bar x_r \bar y_r$ satisfying three estimates at once: octave suppression and control of special forms for the dual vector $\bar y_r$, and a logarithmic comparison of $\bar x_r$ with the maximizer used in the gluing vector of the upper bound. We take for $\bar x_r$ the average of three vectors. The maximizer of the potential at the level reached by the previous blocks gives octave suppression. The inner gluing vector of \cref{lem:bmd-subdivided} gives control of special forms. The maximizer at the stabilized level gives the logarithmic comparison. Averaging three vectors loses only a constant factor.

The parameters of the construction are listed in \cref{tab:bmd-parameters}, in the order in which they are chosen.

\begin{table}[ht]
\centering
\small
\caption{Parameters in the proof of \cref{thm:bmd}.}
\label{tab:bmd-parameters}
\begin{tabular}{@{}lll@{}}
\toprule
symbol & role & value / choice \\
\midrule
$s, M, N_0$ & target mass, number of pieces, cutoff & given \\
$Q$ & blocks per group; $Q \in \cP_2$ & any $Q = p_{2j} \ge M$ \\
$K_0 < Q < K_1$ & neighbours of $Q$ in $\cP$; no special lengths in $(K_0, K_1)$ & $K_0 = p_{2j-1}$, $K_1 = p_{2j+1}$ \\
$K = MQ$ & number of blocks; boost parameter of outer potentials & \\
$\varepsilon, \eta$ & stabilization slack; bound for tail mass & $\varepsilon = \eta = 1/100$ \\
$n_{\mathrm{tail}}$ & lower bound for subdivision counts & $\lceil 1200 \max(1, \log f(M)) \rceil$ \\
$n_k$ & number of pieces of the $k$-th block & $\max(2^{16}, n_{\mathrm{tail}}, (b(u_{k-1})+1)^4)$ \\
$\tau_k$ & mass scale of a piece of the $k$-th block & $s/(MQ n_k)$ \\
$W_*, \omega_*, \bar\theta$ & stabilized octave level, limit potential, weights & \cref{lem:bmd-stab} \\
$W_r$ & octave level after the $r$-th selected block & \cref{cor:bmd-select}, $W_0 = W_*$ \\
$c_{\mathrm{dom}}, \kappa$ & domination constant, special-form bound & $c_{\mathrm{dom}} = 12$, $\kappa = 193/\sqrt{f(K_1)}$ \\
$m_*, k_*$ & arity threshold and depth cut in \cref{prop:bmd-ris} & $\lfloor Q^{1/2} \rfloor$, $Q^{3/4}$ (a real number) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Kalton's lattice: what we use}
\label{subsec:bmd-kalton}

We use the stage norms $\norm{\cdot}_{Z_q}$, their dual norms $\norm{\cdot}^*_{Z_q}$, and the ordinary and special forms of stage $q$ of \cref{def:kalton-lattice}. A special form of stage $q$ and length $l \in \cP_1$ is written $h = f(l)^{-1/2}\sum_{j=1}^l g_j$, where $g_j$ is an ordinary $M_j$-form of stage $q$ (with nonzero pieces), $M_1 = p_{2l}$ and $M_{j+1} = \sigma(g_1, \dots, g_j)$. We also call it a special $l$-form of stage $q$.

Below, a finite family of vectors $x_1, \dots, x_n$, some of which may be zero, is called \emph{successive} if $x_r < x_{r'}$ whenever $r < r'$ and both vectors are nonzero. The \emph{octave} of an integer $m \ge 1$ is $\lfloor \log_2 f(m) \rfloor$, so that $2^w \le f(m) < 2^{w+1}$ for $m$ of octave $w$.

We use the following consequences of \ref{it:K1}, \ref{it:K2} and \cref{def:kalton-lattice} throughout the section. Part~\ref{it:bz-split} is the lower $f$-estimate noted in~\cite[Section~4]{Kalton1995}.

\begin{lemma}[label=lem:bmd-Z, name={Basic estimates in Kalton's lattice}]
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:bz-succ} If $x_1, \dots, x_n \in B_X^+$ are successive, then $f(n)^{-1} \sum_{r=1}^n x_r \in B_X^+$.
\item\label{it:bz-split} If $E_1 < \dots < E_n$ are finite nonempty subsets of $\N$ and $z \in \coo$, then $\sum_{r=1}^n \norm{z \mathbf{1}_{E_r}}_Z \le f(n) \norm{z}_Z$.
\item\label{it:bz-special} Let $h = f(l)^{-1/2} \sum_{j=1}^l g_j$ be a special $l$-form of stage $q$, with $g_j = f(M_j)^{-1} \sum_c \zeta_{j,c}$. Then $\norm{h}_X \le 1$, $\norm{g_j}_X \le 1$, and $\norm{\zeta_{j,c}}_X \le 1$ for all $j, c$. Moreover, $M_{j+1} \ge 2^{10\, b(g_j)^2} > M_j$ for $j < l$, and $h(n) < (400\, l^2 \sqrt{f(l)})^{-1}$ for every $n \in \N$.
\end{enumerate}
The same bounds $\norm{h}_X \le 1$ and $\norm{\zeta_c}_X \le 1$ hold for every ordinary form $h = f(m)^{-1}\sum_c \zeta_c$ of stage $q$.
\end{lemma}

\begin{proof}
Part \ref{it:bz-succ} is \ref{it:K2} applied to the nonzero $x_r$, and \ref{it:bz-split} follows by choosing $x_r \in B_X^+(E_r)$ with $\ip{\abs{z}}{x_r} = \norm{z \mathbf{1}_{E_r}}_Z$ by~\eqref{eq:duality} and applying \ref{it:bz-succ} to $f(n)^{-1}\sum_r x_r$.

\ref{it:bz-special} If $\norm{z}_Z \le 1$, then $\norm{z}_{Z_{q+1}} \le 1$, so $\ip{\abs{z}}{\zeta_{j,c}} \le 1$, $\ip{\abs{z}}{h} \le 1$ and $\ip{\abs{z}}{g_j} \le 1$ by the definition of $\norm{\cdot}_{Z_{q+1}}$; the same applies to ordinary forms. Since $g_j$ has $M_j$ nonzero successive pieces, $b(g_j) \ge M_j$, and \eqref{eq:kalton-sigma} gives $M_{j+1} \ge 2^{10\, b(g_j)^2} > M_j$, so $M_j \ge M_1 = p_{2l}$. Every $n$ lies in the support of at most one piece $\zeta_{j,c}$, and $\zeta_{j,c}(n) \le \norm{\zeta_{j,c}}_X \le 1$ by \ref{it:K1}, so $h(n) \le f(l)^{-1/2} f(p_{2l})^{-1}$. By \eqref{eq:kalton-params}, $p_{2l} > 2^{400 l^2}$, so $f(p_{2l}) > 400\, l^2$.
\end{proof}

The parameter $Q$ of the construction sits between two consecutive elements of $\cP_1$. The next lemma records what the growth conditions on $\cP$ give for such a gap.

\begin{lemma}[label=lem:bmd-gap, name={Gaps in $\cP_1$}]
Let $j \ge 1$, $Q = p_{2j}$, $K_0 = p_{2j-1}$ and $K_1 = p_{2j+1}$. Then no element of $\cP_1$ lies in the open interval $(K_0, K_1)$, $\log_2 Q > 2^{1000}$, $K_0 < Q^{1/8}$, and $\sqrt{f(K_1)} > 10^{100} \log_2 Q$. Moreover $f(l) > 256$ for every $l \in \cP_1$.
\end{lemma}

\begin{proof}
The first assertion holds because $p_{2j} \in \cP_2$ is the only element of $\cP$ between $p_{2j-1}$ and $p_{2j+1}$. The rest follows from \eqref{eq:kalton-params} by taking logarithms: $f(p_1) > 256$ gives $p_1 \ge 2^{256}$; then $\log\log\log Q > 4K_0^2 \ge 4p_1^2$ gives $\log_2 Q > e^{1000} > 2^{1000}$ and $\log Q > 8\log K_0$; and $\log\log\log K_1 > 4Q^2$ gives $\sqrt{f(K_1)} > \exp(\tfrac12 e^{4Q^2}) > 10^{100} Q$.
\end{proof}

\subsection{Boosted potentials}
\label{subsec:bmd-potentials}

The boosted bodies enlarge $B_X^+(F)$ by ordinary forms, grouped by the octave of their arity. An ordinary form of octave $w$ is multiplied by a boost factor $\gamma_w(K)$. This factor is chosen so that gluing at most $K$ such forms, one on each of $K$ successive sets, gives back an element of $B_X^+$ after division by $f(K)$ (\cref{lem:bmd-glue}).

\begin{definition}[label=def:bmd-potential, name={Octave classes, boosted bodies, potentials}]
Let $F \subseteq \N$ be finite and nonempty, and let $K \ge 2$ and $w, W \ge 0$ be integers.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:dp-class} The \emph{octave class} $\mathcal{K}_w(F)$ is the set of vectors $f(m)^{-1} \sum_{c=1}^m h_c$, where $m \ge 2$ has octave $w$ and $h_1, \dots, h_m \in B_X^+(F)$ are successive (zero vectors are allowed). For $z \in \coop(F)$ put $d_w(z) = \sup\{\ip{z}{h} : h \in \mathcal{K}_w(F)\}$, with $\sup \emptyset = 0$.
\item\label{it:dp-boost} The \emph{boost factors} are $\gamma_w(K) = 2^w f(K) / (\log_2 K + 2^{w+1})$.
\item\label{it:dp-body} The \emph{boosted body} is the convex hull
\[
\mathcal{B}_W(F; K) = \conv\Bigl(B_X^+(F) \cup \bigcup_{w=0}^W \gamma_w(K) \conv \mathcal{K}_w(F)\Bigr).
\]
\item\label{it:dp-pot} For a probability vector $v$ with $\supp v = F$, the \emph{boosted potential} is
\[
\omega_W(v; K) = \max_{x \in \mathcal{B}_W(F;K)} \ip{v}{\log x} - I(v).
\]
\end{enumerate}
\end{definition}

Every element of $\mathcal{B}_W(F;K)$ is a convex combination $\theta_* x_* + \sum_{w=0}^W \theta_w \gamma_w(K) x_w$ with $x_* \in B_X^+(F)$ and $x_w \in \conv\mathcal{K}_w(F)$, because the convex hull of a finite union of convex sets consists of convex combinations of one point from each set. We call $(\theta_*, \theta_0, \dots, \theta_W)$ the \emph{weights} of such a representation. When $\theta_w = 0$ the vector $x_w$ plays no role, and we put $x_w = 0$. The number $d_w(z)$ does not depend on the choice of the finite set $F \supseteq \supp z$: if $F \subseteq F'$ and $h \in \mathcal{K}_w(F')$, then $h\mathbf{1}_F \in \mathcal{K}_w(F)$, because the restricted pieces stay in $B_X^+(F)$ by the lattice property and stay successive (zero pieces being allowed), and $\ip{z}{h} = \ip{z}{h\mathbf{1}_F}$. We therefore write $d_w(z)$ without reference to $F$.

\begin{lemma}[label=lem:bmd-potential, name={Potentials and their dual vectors}]
Let $F$, $K$, $W$ be as in \cref{def:bmd-potential}, and let $v$ be a probability vector with $\supp v = F$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:bp-body} The body $\mathcal{B}_W(F;K)$ is compact and convex, and $B_X^+(F) \subseteq \mathcal{B}_W(F;K) \subseteq f(K) B_X^+(F)$. Hence $0 \le \omega_W(v;K) \le \log f(K)$, and $\omega_W(v;K)$ is nondecreasing in $W$.
\item\label{it:bp-dual} The maximum in the definition of $\omega_W(v;K)$ is attained at a unique point $x^*$, and $x^*(n) > 0$ for $n \in F$. The vector $y^* = v / x^*$ (zero off $F$) satisfies $\ip{y^*}{x} \le 1$ for every $x \in \mathcal{B}_W(F;K)$. In particular $\norm{y^*}_Z \le 1$ and $d_w(y^*) \le \gamma_w(K)^{-1}$ for $0 \le w \le W$.
\item\label{it:bp-mass} If $x \in \mathcal{B}_W(F;K)$ is positive on $F$, then $v(\{n \in F : x(n) < x^*(n)/4\}) \le 4\bigl(\ip{v}{\log x^*} - \ip{v}{\log x}\bigr)$.
\end{enumerate}
\end{lemma}

Part \ref{it:bp-mass} is a version, for the body $\mathcal{B}_W(F;K)$, of the principle of Odell and Schlumprecht~\cite[Proposition~2.3]{OdellSchlumprecht1994} (see also~\cite[Lemma~3.5]{Kalton1995}) that a near-maximizer of $\ip{v}{\log x}$ is close to the maximizer on most of the mass of $v$; the explicit bound for this body is proved below. The inequality $d_w(y^*) \le \gamma_w(K)^{-1}$ is what we call \emph{octave suppression}: for an ordinary form $h$ of octave $w \le W$ and arity $m$, it gives $\ip{y^*}{h} \le (\log_2 K/2^w + 2)/f(K) < (2\log_2 K/f(m) + 2)/f(K)$, so $y^*$ is seen by $h$ roughly as a normalized $\ell^1$-average would be.

\begin{proof}
\ref{it:bp-body} The set $B_X^+(F)$ is compact by \ref{it:K1}, and $\mathcal{K}_w(F)$ is compact because its elements have fewer than $2^{2^{w+1}}$ pieces and successiveness of tuples with zero pieces allowed passes to limits; so $\mathcal{B}_W(F;K)$ is compact and convex. By \cref{lem:bmd-Z}\ref{it:bz-succ}, $\mathcal{K}_w(F) \subseteq B_X^+(F)$, and $\gamma_w(K) < f(K)/2$, so $\mathcal{B}_W(F;K) \subseteq f(K) B_X^+(F)$. Since the maximum of $\ip{v}{\log x}$ over $B_X^+(F)$ is $I(v)$, the bounds on $\omega_W$ follow, and monotonicity holds because the bodies increase with $W$.

\ref{it:bp-dual} With $\psi(x) = \ip{v}{\log x}$, the argument of the proof of \cref{lem:lozanovskii}, with $\mathcal{B}_W(F;K)$ in place of $B_X^+(S)$, gives a unique maximizer $x^*$, positive on $F$, and the first-order condition $\ip{y^*}{x} \le \ip{y^*}{x^*} = 1$ for $x \in \mathcal{B}_W(F;K)$. Applying this to $x \in B_X^+(F)$ and using~\eqref{eq:duality} gives $\norm{y^*}_Z \le 1$, and applying it to $x = \gamma_w(K) h$ with $h \in \mathcal{K}_w(F)$ gives $\ip{y^*}{h} \le \gamma_w(K)^{-1}$.

\ref{it:bp-mass} For $x$ positive on $F$, the inequality $-\log t \ge 2(1 - \sqrt{t})$ applied to $t = x(n)/x^*(n)$ gives
\[
\psi(x^*) - \psi(x) \ge 2 \sum_{n \in F} v(n)\Bigl(1 - \sqrt{x(n)/x^*(n)}\Bigr)
= \sum_{n \in F} y^*(n)\bigl(\sqrt{x^*(n)} - \sqrt{x(n)}\bigr)^2 + \bigl(1 - \ip{y^*}{x}\bigr),
\]
where we used $v = y^* x^*$ and $\sum_n v(n) = 1$. The last term is nonnegative by \ref{it:bp-dual}. On the set where $x < x^*/4$ we have $\sqrt{x^*} - \sqrt{x} > \sqrt{x^*}/2$, so $y^*(\sqrt{x^*} - \sqrt{x})^2 > v/4$ there. Summing gives \ref{it:bp-mass}.
\end{proof}

\subsection{Pairing and gluing}
\label{subsec:bmd-pairing}

The next lemma is the basic estimate for the dual vectors. It bounds the pairing of a sum of octave-suppressed vectors with an ordinary form of large arity. An ordinary form meets each block in some number of its pieces, and its pairing with the dual vector of that block is controlled by $d_w$ for the octave $w$ of that number. Octaves that are old for the block are suppressed, and the octaves that are new for some block contribute a geometric series.

For a vector $g$ supported in $F_1 \cup \dots \cup F_n$, where $F_1 < \dots < F_n$, let $A_g = \{r : \supp g \cap F_r \ne \emptyset\}$ and call $\spn(g) = \max A_g - \min A_g + 1$ the \emph{span} of $g$ (and $\spn(g) = 0$ if $g = 0$). If $g_1 < g_2 < \dots$ are nonzero, then $\max A_{g_i} \le \min A_{g_{i+1}}$, so
\begin{equation}
\label{eq:bmd-span}
\sum_i (\spn(g_i) - 1) \le n - 1 .
\end{equation}

\begin{lemma}[label=lem:bmd-pairing, name={Pairing with forms of large arity}]
Let $n \ge 2$ and $K$ be integers with $n \le K \le n^2$. Let $F_1 < \dots < F_n$ be finite nonempty subsets of $\N$, let $W_1 < \dots < W_n$ be integers with $\log_2 f(\abs{F_r}) \le W_r$, and let $z_r \in \coop(F_r)$ satisfy $\norm{z_r}_Z \le 1$ for all $r$ and $d_w(z_r) \le \gamma_w(K)^{-1}$ for $2 \le r \le n$ and $0 \le w \le W_{r-1}$. Let $g = f(m)^{-1} \sum_{c=1}^d \xi_c$, where $m \ge 2$, $1 \le d \le m$, $f(m) \ge \frac12 \log_2 n$, and $\xi_1 < \dots < \xi_d$ are nonzero vectors in $B_X^+(F_1 \cup \dots \cup F_n)$. Then
\[
\Bigl\langle \sum_{r=1}^n z_r, g \Bigr\rangle < 3 + \frac{14\, \spn(g)}{\log_2 n}.
\]
\end{lemma}

\begin{proof}
If $\spn(g) = 1$, then $g$ is supported in a single $F_{r_0}$, and $g \in B_X^+$ by \cref{lem:bmd-Z}\ref{it:bz-succ} (as $f(d) \le f(m)$), so the pairing is $\ip{z_{r_0}}{g} \le \norm{z_{r_0}}_Z \norm{g}_X \le 1$. Assume $\spn(g) \ge 2$ and put $\mu = f(m)$, so that $\mu \ge \frac12 \log_2 n \ge \frac14 \log_2 K$. Let $w_m$ be the octave of $m$. For each $c$ let $\mathcal{I}_c = \{r : \supp \xi_c \cap F_r \ne \emptyset\}$. Then
\[
\Bigl\langle \sum_{r} z_r, g \Bigr\rangle = \frac{1}{\mu} \sum_{c=1}^d \sum_{r \in \mathcal{I}_c} \ip{z_r}{\xi_c},
\]
and every term satisfies $\ip{z_r}{\xi_c} \le \norm{z_r}_Z \norm{\xi_c}_X \le 1$. We split the pieces $\xi_c$ into those meeting at least two sets $F_r$ and those meeting exactly one, and we group the latter by the set they meet.

\emph{Pieces meeting at least two sets.} For such $c$, write $\mathcal{I}_c \subseteq [\alpha_c, \beta_c]$ with $\alpha_c < \beta_c$. Then $\abs{\mathcal{I}_c} \le 2(\beta_c - \alpha_c)$. Since the $\xi_c$ and the $F_r$ are successive, $\beta_c \le \alpha_{c'}$ for $c < c'$, so $\sum_c (\beta_c - \alpha_c) \le \spn(g) - 1$. These pieces contribute at most $2(\spn(g) - 1)/\mu \le 4(\spn(g) - 1)/\log_2 n$.

For each $r$ let $C_r$ be the set of pieces $\xi_c$ that meet $F_r$ and no other set, and let $k_r = \abs{C_r}$. (Other pieces may also meet $F_r$. They were counted above.)

\emph{Sets $F_r$ with $k_r = 1$.} Each such $r$ contributes at most $1/\mu \le 2/\log_2 n$.

\emph{Sets $F_r$ with $k_r \ge 2$.} Let $w_r$ be the octave of $k_r$ and put $h^{(r)} = f(k_r)^{-1} \sum_{c \in C_r} \xi_c$. Then $h^{(r)} \in \mathcal{K}_{w_r}(F_r)$, and the contribution of $r$ is $(f(k_r)/\mu)\ip{z_r}{h^{(r)}} \le (f(k_r)/\mu)\, d_{w_r}(z_r)$. Since $2 \le k_r \le \min(m, \abs{F_r})$, we have $w_r \le w_m$ and $w_r \le W_r$. We call $r$ \emph{new} if $r = 1$ or $w_r > W_{r-1}$, and \emph{old} otherwise.

For new $r$, the octave $w_r$ lies in $(W_{r-1}, W_r]$ if $r \ge 2$ and in $[0, W_1]$ if $r = 1$. These intervals are pairwise disjoint, so the octaves $w_r$ of the new sets are distinct. Using $d_{w_r}(z_r) \le \norm{z_r}_Z \le 1$, $f(k_r) \le \mu$ and $f(k_r)/\mu < 2^{w_r + 1}/2^{w_m}$, the new sets contribute at most $\sum_r \min(1, 2^{1 - (w_m - w_r)})$, a sum over distinct values of $w_m - w_r \ge 0$, which is less than $\sum_{i \ge 0} \min(1, 2^{1-i}) = 3$.

For old $r$, octave suppression gives $d_{w_r}(z_r) \le (\log_2 K + 2^{w_r+1})/(2^{w_r} f(K))$, while $f(k_r)/\mu \le \min(1, 2^{w_r+1}/\mu)$. If $2^{w_r+1} \le \mu$, the contribution is at most
\[
\frac{2^{w_r+1}}{\mu}\cdot\frac{\log_2 K + 2^{w_r+1}}{2^{w_r} f(K)} = \frac{2\log_2 K/\mu + 2^{w_r+2}/\mu}{f(K)} \le \frac{8 + 2}{f(K)}.
\]
If $2^{w_r+1} > \mu$, it is at most $(\log_2 K/2^{w_r} + 2)/f(K) < (2 \log_2 K/\mu + 2)/f(K) \le 10/f(K)$. Since $f(K) > \log_2 K \ge \log_2 n$, every old set contributes less than $10/\log_2 n$.

The sets with $k_r = 1$ and the old sets are at most $\spn(g)$ in number. Adding the four contributions,
\[
\Bigl\langle \sum_{r} z_r, g \Bigr\rangle < \frac{4(\spn(g) - 1)}{\log_2 n} + \frac{10\, \spn(g)}{\log_2 n} + 3 \le 3 + \frac{14\, \spn(g)}{\log_2 n}. \qedhere
\]
\end{proof}

The second basic estimate is the gluing of optimal vectors. If the weights with which the octaves are used are aligned across the sets, gluing costs only the factor $2f(K)$.

\begin{lemma}[label=lem:bmd-glue, name={Gluing}]
Let $K \ge 2$ and $W_* \ge 0$ be integers, let $\bar\theta = (\bar\theta_*, \bar\theta_0, \dots, \bar\theta_{W_*})$ be a probability vector, let $1 \le n \le K$, and let $F_1 < \dots < F_n$ be finite nonempty sets. For $1 \le r \le n$ let
\[
x^{(r)} = \theta_{r,*} x_{r,*} + \sum_{w=0}^{W_*} \theta_{r,w}\, \gamma_w(K)\, x_{r,w} \in \mathcal{B}_{W_*}(F_r; K)
\]
be a representation with $x_{r,*} \in B_X^+(F_r)$, $x_{r,w} \in \conv\mathcal{K}_w(F_r)$, and weights satisfying $\theta_{r,*} \le 2\bar\theta_*$ and $\theta_{r,w} \le 2\bar\theta_w$. Then there is $x \in B_X^+(F_1 \cup \dots \cup F_n)$ with $x \ge x^{(r)}/(2f(K))$ on $F_r$ for every $r$.
\end{lemma}

\begin{proof}
Put $E = F_1 \cup \dots \cup F_n$ and $x_* = f(n)^{-1}\sum_r x_{r,*}$. By \cref{lem:bmd-Z}\ref{it:bz-succ}, $x_* \in B_X^+(E)$, and $x_* \ge x_{r,*}/f(K)$ on $F_r$ since $n \le K$.

Fix $w$ and let $S_w = \{r : \theta_{r,w} > 0\}$. If $S_w = \emptyset$, put $x_w = 0$. Otherwise write each $x_{r,w}$, $r \in S_w$, as a finite convex combination $\sum_{i \in J_r} \vartheta_{r,i} h_{r,i}$ with $h_{r,i} = f(m_{r,i})^{-1} \sum_{c=1}^{m_{r,i}} h_{r,i,c} \in \mathcal{K}_w(F_r)$. For a tuple $\mathbf{i} = (i_r)_{r \in S_w}$ with $i_r \in J_r$ let $N_{\mathbf{i}} = \sum_{r \in S_w} m_{r,i_r}$ and
\[
H_{\mathbf{i}} = \frac{1}{f(N_{\mathbf{i}})} \sum_{r \in S_w} \sum_{c=1}^{m_{r,i_r}} h_{r,i_r,c} .
\]
This is $f(N_{\mathbf{i}})^{-1}$ times a successive family of $N_{\mathbf{i}}$ vectors of $B_X^+$, so $H_{\mathbf{i}} \in B_X^+(E)$ by \cref{lem:bmd-Z}\ref{it:bz-succ}. Since every $m_{r,i}$ has octave $w$, $m_{r,i} + 1 = 2^{f(m_{r,i})} < 2^{2^{w+1}}$, hence $N_{\mathbf{i}} + 1 \le \sum_{r \in S_w} (m_{r,i_r} + 1) < n\, 2^{2^{w+1}}$ and $f(N_{\mathbf{i}}) < \log_2 K + 2^{w+1}$. Therefore, on $F_r$ with $r \in S_w$,
\[
H_{\mathbf{i}} = \frac{f(m_{r,i_r})}{f(N_{\mathbf{i}})}\, h_{r,i_r} \ge \frac{2^w}{\log_2 K + 2^{w+1}}\, h_{r,i_r} = \frac{\gamma_w(K)}{f(K)}\, h_{r,i_r}.
\]
Let $x_w = \sum_{\mathbf{i}} \bigl(\prod_r \vartheta_{r,i_r}\bigr) H_{\mathbf{i}} \in B_X^+(E)$. Summing the last inequality with the product weights gives $x_w \ge (\gamma_w(K)/f(K))\, x_{r,w}$ on $F_r$ for $r \in S_w$.

Finally let $x = \bar\theta_* x_* + \sum_w \bar\theta_w x_w \in B_X^+(E)$. On $F_r$, using $\bar\theta_* \ge \theta_{r,*}/2$ and $\bar\theta_w \ge \theta_{r,w}/2$,
and since terms with $\theta_{r,w} = 0$ vanish,
\[
x \ge \frac{1}{2 f(K)}\Bigl(\theta_{r,*} x_{r,*} + \sum_w \theta_{r,w}\gamma_w(K) x_{r,w}\Bigr) = \frac{x^{(r)}}{2 f(K)} . \qedhere
\]
\end{proof}

\subsection{Stabilization of potentials}
\label{subsec:bmd-stab}

The next lemma is the device that makes the upper and the lower estimate of the strategy refer to the same number $\omega_*$.

\begin{lemma}[label=lem:bmd-stab, name={Stabilization}]
Let $K \ge 2$, $\varepsilon > 0$, and let $(v_k)_{k \ge 1}$ be probability vectors in $\coop$ with $v_1 < v_2 < \cdots$, and put $F_k = \supp v_k$. There are an infinite set $\Omega \subseteq \N$, an integer $W_* \ge 0$, a real number $\omega_*$, and a probability vector $\bar\theta = (\bar\theta_*, \bar\theta_0, \dots, \bar\theta_{W_*})$ with the following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:bs-low} For every $k \in \Omega$, $\omega_{W_*}(v_k; K) \ge \omega_* - 2\varepsilon$, and the maximizer $\hat x_k$ of $\omega_{W_*}(v_k; K)$ has a representation as in \cref{lem:bmd-glue} with weights at most $2\bar\theta$.
\item\label{it:bs-high} For every integer $W \ge 0$, $\omega_W(v_k; K) \le \omega_* + \varepsilon$ for all but finitely many $k \in \Omega$.
\end{enumerate}
\end{lemma}

\begin{proof}
All potentials lie in $[0, \log f(K)]$ by \cref{lem:bmd-potential}\ref{it:bp-body}. By compactness and a diagonal argument over $W = 0, 1, 2, \dots$ there is an infinite set $\Omega_1$ such that $\omega_W(v_k;K) \to \lambda_W$ as $k \to \infty$ in $\Omega_1$, for every $W$. The limits $\lambda_W$ are nondecreasing in $W$ and bounded by $\log f(K)$. Let $\omega_*$ be their limit and fix $W_*$ with $\lambda_{W_*} \ge \omega_* - \varepsilon$. For $k \in \Omega_1$ choose a representation of $\hat x_k$ with weights $\theta_k$. By compactness of the simplex there is an infinite $\Omega_2 \subseteq \Omega_1$ along which $\theta_k$ converges to some $\theta_\infty$. Put $\bar\theta_w = \frac12(\theta_{\infty, w} + 1/(W_*+2))$ for $w \in \{*, 0, \dots, W_*\}$. This is a probability vector. Removing finitely many elements from $\Omega_2$ we obtain $\Omega$ such that for $k \in \Omega$ we have $\theta_{k,w} \le \theta_{\infty,w} + 1/(W_*+2) = 2\bar\theta_w$ and $\omega_{W_*}(v_k;K) \ge \lambda_{W_*} - \varepsilon \ge \omega_* - 2\varepsilon$. Property \ref{it:bs-high} holds because $\omega_W(v_k;K) \to \lambda_W \le \omega_*$ along $\Omega$.
\end{proof}

In the applications we select finitely many members of $\Omega$, one at a time, so that each selected vector is suppressed in all octaves up to the level reached by the previously selected ones.

\begin{corollary}[label=cor:bmd-select, name={Aligned selections}]
In the setting of \cref{lem:bmd-stab}, let $1 \le n \le K$ and let $k_1 < \dots < k_n$ be elements of $\Omega$ and $W_0, W_1, \dots, W_n$ integers such that $W_0 = W_*$,
\[
W_r = \max\bigl(W_{r-1} + 1,\ \lceil \log_2 f(\abs{F_{k_r}}) \rceil\bigr)
\quad\text{and}\quad
\omega_{W_{r-1}}(v_{k_r}; K) \le \omega_* + \varepsilon \qquad (1 \le r \le n).
\]
Such a selection exists, and the $k_r$ may in addition be required to avoid any given finite set at each step. Let $x_r^*$ be the maximizer of $\omega_{W_{r-1}}(v_{k_r}; K)$, put $y_r = v_{k_r}/x_r^*$ and $H_r = \{j \in F_{k_r} : \hat x_{k_r}(j) \ge x_r^*(j)/4\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:sel-glue} there is $x \in B_X^+(F_{k_1} \cup \dots \cup F_{k_n})$ with $x \ge \hat x_{k_r}/(2 f(K))$ on $F_{k_r}$ for every $r$;
\item\label{it:sel-dual} $\norm{y_r}_Z \le 1$ and $d_w(y_r) \le \gamma_w(K)^{-1}$ for $0 \le w \le W_{r-1}$;
\item\label{it:sel-head} $\ip{v_{k_r}}{\log x_r^*} - \ip{v_{k_r}}{\log \hat x_{k_r}} \le 3\varepsilon$ and $v_{k_r}(F_{k_r} \setminus H_r) \le 12\varepsilon$.
\end{enumerate}
\end{corollary}

\begin{proof}
The selection is made inductively: when $W_{r-1}$ is known, \cref{lem:bmd-stab}\ref{it:bs-high} shows that all but finitely many $k \in \Omega$ satisfy $\omega_{W_{r-1}}(v_k;K) \le \omega_* + \varepsilon$. Part \ref{it:sel-glue} is \cref{lem:bmd-glue} applied to the vectors $\hat x_{k_r}$ and the representations of \cref{lem:bmd-stab}\ref{it:bs-low}. Part \ref{it:sel-dual} is \cref{lem:bmd-potential}\ref{it:bp-dual}. For \ref{it:sel-head}, note $W_* \le W_{r-1}$, so $\hat x_{k_r} \in \mathcal{B}_{W_{r-1}}(F_{k_r};K)$, and
\[
\ip{v_{k_r}}{\log x_r^*} - \ip{v_{k_r}}{\log \hat x_{k_r}} = \omega_{W_{r-1}}(v_{k_r};K) - \omega_{W_*}(v_{k_r};K) \le (\omega_* + \varepsilon) - (\omega_* - 2\varepsilon).
\]
The bound on $v_{k_r}(F_{k_r}\setminus H_r)$ follows from \cref{lem:bmd-potential}\ref{it:bp-mass} applied with $x = \hat x_{k_r}$.
\end{proof}

For $r = 1$ we have $W_0 = W_*$, so $x_1^* = \hat x_{k_1}$ and $H_1 = F_{k_1}$.

\subsection{Subdivided blocks and long special forms}
\label{subsec:bmd-subdivided}

Octave suppression controls ordinary forms whose arity lies in an octave that is old for a vector. It need not control the pieces of a special form after the first piece meeting the vector, because their arities, which are enormous by the growth condition on $\sigma$, can lie outside the stabilized octaves. The next lemma provides this control for a vector that is the sum of $n$ pieces with stabilized potentials. Up to the factor $n/f(n)$ such a vector is dominated, on most of its mass, by a vector $y^{\mathrm{in}}$ whose pairings with ordinary forms of arity larger than $n$ are bounded by \cref{lem:bmd-pairing}. As a consequence, let $z$ be a vector of norm at most $1$, supported on that part of the mass and dominated by a constant multiple of $(f(n)/n)\,y^{\mathrm{in}}$, and let $h$ be a special $l$-form with $l \le n^{1/4}$. In the pairing $\ip{z}{h}$, the first piece of $h$ meeting the support of $z$ contributes at most $f(l)^{-1/2}$, and all later pieces together contribute at most a constant multiple of $f(l)^{-1/2}$.

\begin{lemma}[label=lem:bmd-subdivided, name={Subdivided blocks}]
Let $n \ge 2^{16}$ be an integer and $\rho \ge 1$. Let $(w_i)_{i \ge 1}$ be probability vectors in $\coop$ with $w_1 < w_2 < \cdots$ and $a(w_1) \ge \log_2 n$, and let $\beta_i > 0$ be weights with $\beta_i \le \rho\, \beta_{i'}$ for all $i, i'$. There are indices $i_1 < \dots < i_n$ with the following properties, where $p = \sum_r \beta_{i_r}$, $u = p^{-1}\sum_r \beta_{i_r} w_{i_r}$ and $\Gamma = \supp u$. There are a set $H \subseteq \Gamma$, a vector $x^{\mathrm{gl}} \in B_X^+(\Gamma)$ positive on $\Gamma$, and a vector $y^{\mathrm{in}} \in \coop(\Gamma)$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:sub-mass} $u(\Gamma \setminus H) \le 12/n$;
\item\label{it:sub-dom} $u(j) \le 8\rho\, (f(n)/n)\, x^{\mathrm{gl}}(j)\, y^{\mathrm{in}}(j)$ for every $j \in H$;
\item\label{it:sub-special} for every $c_{\mathrm{dom}} > 0$ and every $z \in \coop(H)$ with $\norm{z}_Z \le 1$ and $z \le c_{\mathrm{dom}}\, (f(n)/n)\, y^{\mathrm{in}}$, every $q \ge 0$, every $l \in \cP_1$ with $l \le n^{1/4}$, and every special $l$-form $h$ of stage $q$,
\[
\ip{z}{h} \le \frac{1 + 16 c_{\mathrm{dom}}}{\sqrt{f(l)}} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{lem:bmd-stab} to $(w_i)$ with $K = n$ and $\varepsilon = 1/n$, and \cref{cor:bmd-select} with $n$ selected indices $i_1 < \dots < i_n$. Let $W_r$, $y_r$, $H_r$ be as there, write $F_r = \supp w_{i_r}$, let $x^{\mathrm{gl}}$ be the vector of \cref{cor:bmd-select}\ref{it:sel-glue}, and put $H = H_1 \cup \dots \cup H_n$ and $y^{\mathrm{in}} = y_1 + \dots + y_n$. The vector $x^{\mathrm{gl}}$ is positive on $\Gamma$, since $\hat x_{i_r} > 0$ on $F_r$.

\ref{it:sub-mass} Since $\sum_r \beta_{i_r}/p = 1$, \cref{cor:bmd-select}\ref{it:sel-head} gives $u(\Gamma \setminus H) = \sum_r (\beta_{i_r}/p)\, w_{i_r}(F_r \setminus H_r) \le 12\varepsilon = 12/n$.

\ref{it:sub-dom} Let $j \in H_r$. Then $x^{\mathrm{gl}}(j) \ge \hat x_{i_r}(j)/(2f(n)) \ge x_r^*(j)/(8 f(n))$. Since $\beta_{i_r} \le \rho\, p/n$, we have $u(j) = (\beta_{i_r}/p)\, w_{i_r}(j) \le (\rho/n)\, x_r^*(j)\, y_r(j) \le 8\rho\,(f(n)/n)\, x^{\mathrm{gl}}(j)\, y^{\mathrm{in}}(j)$.

\ref{it:sub-special} Write $h = f(l)^{-1/2}\sum_{j=1}^l g_j$ as in \cref{subsec:bmd-kalton}. If $h$ vanishes on $\Gamma$, then $\ip{z}{h} = 0$. Otherwise let $j_1$ be the first index with $g_{j_1} \mathbf{1}_\Gamma \ne 0$. By \cref{lem:bmd-Z}\ref{it:bz-special}, $\ip{z}{g_{j_1}} \le \norm{z}_Z \norm{g_{j_1}}_X \le 1$.

Let $j > j_1$ with $g_j \mathbf{1}_\Gamma \ne 0$. Since $g_{j_1}$ meets $\Gamma$, $b(g_{j-1}) \ge b(g_{j_1}) \ge a(w_{i_1}) \ge \log_2 n$, so by \cref{lem:bmd-Z}\ref{it:bz-special} the arity of $g_j$ is at least $2^{10 (\log_2 n)^2} > n$, and $f(M_j) > f(n) > \frac12 \log_2 n$. The restriction $g_j \mathbf{1}_\Gamma$ is $f(M_j)^{-1}$ times the sum of at most $M_j$ nonzero successive vectors of $B_X^+(\Gamma)$, by \cref{lem:bmd-Z}\ref{it:bz-special} and the lattice property. The vectors $y_r$ satisfy the hypotheses of \cref{lem:bmd-pairing} with $n$ sets, $K = n$, and the levels $W_r$, by \cref{cor:bmd-select}\ref{it:sel-dual} and the choice of $W_r$. Hence
\[
\ip{y^{\mathrm{in}}}{g_j \mathbf{1}_\Gamma} < 3 + \frac{14\, \spn(g_j\mathbf{1}_\Gamma)}{\log_2 n},
\]
where the span $\spn(g_j\mathbf{1}_\Gamma)$ is taken with respect to $F_1 < \dots < F_n$. There are fewer than $l \le n^{1/4}$ such indices $j$, and by \eqref{eq:bmd-span}, $\sum_j \spn(g_j\mathbf{1}_\Gamma) \le n - 1 + n^{1/4}$. Therefore
\[
\sum_{j > j_1} \ip{y^{\mathrm{in}}}{g_j \mathbf{1}_\Gamma} < 3 n^{1/4} + \frac{14(n + n^{1/4})}{\log_2 n} \le \frac{15\, n}{\log_2 n},
\]
where the last inequality is equivalent to $3 \log_2 n + 14 \le n^{3/4}$, which holds for $n \ge 2^{16}$. Since $z$ is supported in $H \subseteq \Gamma$, $z \le c_{\mathrm{dom}} (f(n)/n) y^{\mathrm{in}}$ and $g_j \ge 0$,
\[
\Bigl\langle z, f(l)^{-1/2}\sum_{j > j_1} g_j \Bigr\rangle \le \frac{c_{\mathrm{dom}}\, f(n)}{n \sqrt{f(l)}} \cdot \frac{15\, n}{\log_2 n} \le \frac{16 c_{\mathrm{dom}}}{\sqrt{f(l)}},
\]
because $f(n) = \log_2 n + \log_2(1 + 1/n) \le \log_2 n + 1 \le \frac{16}{15}\log_2 n$. Adding the contribution $f(l)^{-1/2}$ of the first piece proves \ref{it:sub-special}.
\end{proof}

\subsection{The norm of a suppressed sequence}
\label{subsec:bmd-ris}

This subsection contains the estimate behind the lower bound of the strategy: a sequence of $Q$ vectors, each suppressed in the octaves of the previous ones and invisible to long special forms, has a sum of norm at most $16\,Q/\log_2 Q + 2\kappa Q$, which is $O(Q/\log_2 Q)$ in the application. The proof expands the norm along a tree of approximately norming functionals and estimates each type of leaf separately. It is a variant of the tree analysis of Gowers and Maurey~\cite{GowersMaurey1993}, in the form used in~\cite[Lemmas~4.3 and~4.5]{Kalton1995}; the gaps in $\cP_1$ of \cref{lem:bmd-gap} play the role of the corresponding gaps in Kalton's proof of~\cite[Lemma~4.5]{Kalton1995}, where they enter through a lemma of Gowers and Maurey.

Here is the plan of the proof. The norm $\norm{\cdot}_Z$ is the limit of the stage norms, and, up to an arbitrarily small error, the stage-$q$ norm of a nonnegative vector is either its norm at the previous stage or its pairing with an ordinary or a special form of the previous stage. The tree records repeated use of this description, starting from $\zeta = z_1 + \dots + z_Q$. An ordinary form of small arity $m < m_*$ is unwrapped: the node branches into the parts of its set met by the pieces of the form, and the weight is divided by $f(m)$. An ordinary form of large arity $m \ge m_*$ is not unwrapped. Its pairing with $\zeta$ is bounded directly by \cref{lem:bmd-pairing}. A special form of length $l \le K_0$ is unwrapped only through its first piece that meets the set of the node. Its later pieces, the side pieces, have very large arity and are again bounded by \cref{lem:bmd-pairing}, and each such unwrapping multiplies the weight by $f(l)^{-1/2} < 1/16$. There are no special lengths in $(K_0, K_1)$. A special form of length $l \ge K_1$ is bounded by hypothesis \ref{it:ris-special} and by the smallness of its coordinates. The product $\chi(u)$ of the numbers of children along the branch to a node $u$ records how far the expansion has split. Once it reaches $k_*$, the weight is at most $f(m_*)^{-3/2}$ and the expansion stops. These deep leaves contribute a small multiple of $\norm{\zeta}_Z$, which is absorbed into the left-hand side. All other leaves are fewer than $k_* = Q^{3/4}$, which is much smaller than $Q/\log_2 Q$. So their bounded contributions are negligible. The spans in \cref{lem:bmd-pairing} contribute a term of order $Q/\log_2 Q$, and the long special leaves contribute at most $\kappa Q$ more; in the application, $\kappa Q$ is at most $Q/\log_2 Q$.

\begin{proposition}[label=prop:bmd-ris, name={Norm of a suppressed sequence}]
Let $Q = p_{2j} \in \cP_2$ with $j \ge 1$, $K_0 = p_{2j-1}$, $K_1 = p_{2j+1}$, let $K$ be an integer with $Q \le K \le Q^2$, and let $\kappa \ge 0$. Let $\Gamma_1 < \dots < \Gamma_Q$ be finite nonempty subsets of $\N$ with $\min \Gamma_1 \ge \log_2 Q$, and let $W_1 < \dots < W_Q$ be integers with $\log_2 f(\abs{\Gamma_r}) \le W_r$. Let $z_r \in \coop(\Gamma_r)$ satisfy $\norm{z_r}_Z \le 1$, and for $2 \le r \le Q$ assume:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:ris-octave} $d_w(z_r) \le \gamma_w(K)^{-1}$ for $0 \le w \le W_{r-1}$;
\item\label{it:ris-special} $\ip{z_r}{h} \le \kappa$ for every $q \ge 0$, every $l \in \cP_1$ with $K_1 \le l \le \max \Gamma_{r-1} + 1$, and every special $l$-form $h$ of stage $q$.
\end{enumerate}
Then $\norm{z_1 + \dots + z_Q}_Z \le 16\, Q/\log_2 Q + 2\kappa Q$.
\end{proposition}

\begin{proof}
Put $\zeta = z_1 + \dots + z_Q$, $E = \Gamma_1 \cup \dots \cup \Gamma_Q$, $m_* = \lfloor Q^{1/2} \rfloor$ and $k_* = Q^{3/4}$. The number $k_*$ need not be an integer; it serves only as a threshold for the branching products $\chi(u)$ below and as a bound for the number of nondeep leaves. By \cref{lem:bmd-gap}, $\log_2 Q > 2^{1000}$, $K_0 < Q^{1/8}$ and $\sqrt{f(K_1)} > 10^{100}\log_2 Q$. Note $f(m_*) = \log_2(m_* + 1) > \frac12 \log_2 Q$. For a nonempty $E' \subseteq E$ let $A(E') = \{r : E' \cap \Gamma_r \ne \emptyset\}$ and let $\spn(E') = \max A(E') - \min A(E') + 1$ be its span. We shall show that for every $q \ge 1$ and every $\varepsilon' > 0$,
\begin{equation}
\label{eq:bmd-ris-goal}
\norm{\zeta}_{Z_q} \le \varepsilon' + \alpha \norm{\zeta}_Z + \frac{15\, Q}{\log_2 Q} + \kappa Q,
\qquad\text{where }
\alpha = \frac{5}{4} f(Q) \Bigl(\frac{\log_2 Q}{2}\Bigr)^{-3/2}.
\end{equation}
Letting $\varepsilon' \to 0$ and $q \to \infty$, so that $\norm{\zeta}_{Z_q} \to \norm{\zeta}_Z$, this gives $(1 - \alpha)\norm{\zeta}_Z \le 15Q/\log_2 Q + \kappa Q$. As $f(Q) \le \log_2 Q + 1$, we have $\alpha \le 4 (\log_2 Q)^{-1/2} < 1/16$, and the proposition follows.

\emph{The expansion tree.} Fix $q \ge 1$ and $\varepsilon' > 0$, and put $\varepsilon'' = \varepsilon'/(q k_*)$. We build a finite rooted tree. Each node $u$ carries a nonempty set $E_u \subseteq E$, a stage $q_u \in \{0, \dots, q\}$, an integer $\chi(u) \ge 1$, a weight $\varpi(u) \in (0,1]$ and a count $\iota(u) \ge 0$. The root is $(E, q, 1, 1, 0)$. A leaf has a \emph{value}, defined below. A node $u$ that is not yet processed is treated by the first applicable rule.
\begin{enumerate}[label=\textup{(R\arabic*)}, start=0]
\item\label{it:R0} If $\chi(u) \ge k_*$, then $u$ is a \emph{deep} leaf with value $\norm{\zeta\mathbf{1}_{E_u}}_{Z_{q_u}}$.
\item\label{it:R1} If $E_u \subseteq \Gamma_r$ for some $r$, then $u$ is a \emph{single-block} leaf with value $\norm{\zeta\mathbf{1}_{E_u}}_{Z_{q_u}}$.
\item\label{it:R2} If $q_u = 0$, then $u$ is a \emph{stage-zero} leaf with value $\norm{\zeta\mathbf{1}_{E_u}}_\infty$.
\item\label{it:R3} Otherwise $q_u \ge 1$, and by the definition of $\norm{\cdot}_{Z_{q_u}}$ one of the following cases occurs. We choose one.
\begin{enumerate}[label=(\alph*)]
\item\label{it:R3a} $\norm{\zeta\mathbf{1}_{E_u}}_{Z_{q_u}} = \norm{\zeta\mathbf{1}_{E_u}}_{Z_{q_u - 1}}$. Then $u$ has the single child $(E_u, q_u - 1, \chi(u), \varpi(u), \iota(u))$.
\item\label{it:R3b} There is an ordinary $m$-form $h = f(m)^{-1}\sum_{c=1}^m \xi_c$ of stage $q_u - 1$ with $\ip{\zeta\mathbf{1}_{E_u}}{h} \ge \norm{\zeta\mathbf{1}_{E_u}}_{Z_{q_u}} - \varepsilon''$. If $m \ge m_*$, then $u$ has one child, an \emph{ordinary} leaf with the same data as $u$ and value $\ip{\zeta}{h\mathbf{1}_{E_u}}$. If $m < m_*$, let $\mathcal{I}_c = [a(\xi_c), b(\xi_c)]$ and let $C$ be the set of $c$ with $E_u \cap \mathcal{I}_c \ne \emptyset$, and $d = \abs{C} \le m$. If $d = 0$, then $u$ has no children. If $d = 1$, then $u$ has the child $(E_u \cap \mathcal{I}_c, q_u - 1, \chi(u), \varpi(u)/f(m), \iota(u))$ for the unique $c \in C$. If $d \ge 2$, then $u$ has the $d$ children $(E_u \cap \mathcal{I}_c, q_u - 1, d\,\chi(u), \varpi(u)/f(m), \iota(u))$, $c \in C$.
\item\label{it:R3c} There is a special $l$-form $h = f(l)^{-1/2}\sum_{i=1}^l g_i$ of stage $q_u - 1$ with $\ip{\zeta\mathbf{1}_{E_u}}{h} \ge \norm{\zeta\mathbf{1}_{E_u}}_{Z_{q_u}} - \varepsilon''$. If $h\mathbf{1}_{E_u} = 0$, then $u$ has no children. Otherwise $h\mathbf{1}_{E_u} \ne 0$, and if $l \ge K_1$, then $u$ has one child, a \emph{long special} leaf with the same data as $u$ and value $\ip{\zeta}{h\mathbf{1}_{E_u}}$. Otherwise $l \le K_0$ by \cref{lem:bmd-gap}. Let $i_1$ be the first $i$ with $g_i\mathbf{1}_{E_u} \ne 0$. The vectors $g_i \mathbf{1}_{E_u}$ with $i > i_1$ that are nonzero are called the \emph{side pieces} of $u$ and receive the weight $\varpi(u) f(l)^{-1/2}$. The first piece $g_{i_1}$ is an ordinary $M$-form of stage $q_u - 1$, and we treat it as in \ref{it:R3b} with $\varpi(u)$ replaced by $\varpi(u) f(l)^{-1/2}$ and $\iota(u)$ replaced by $\iota(u) + 1$: if $M \ge m_*$, an ordinary leaf with value $\ip{\zeta}{g_{i_1}\mathbf{1}_{E_u}}$, and if $M < m_*$, one child or $d \ge 2$ children ($d \ge 1$ here) as in \ref{it:R3b}.
\end{enumerate}
\end{enumerate}
Every edge to a node that is not a leaf lowers the stage by one, so the tree is finite. The children of a node have pairwise successive subsets of $E_u$. Hence, for any set $\mathcal{A}$ of pairwise incomparable nodes, the sets $E_u$, $u \in \mathcal{A}$, are pairwise successive, and by \eqref{eq:bmd-span}
\begin{equation}
\label{eq:bmd-ris-span}
\sum_{u \in \mathcal{A}} \bigl(\spn(E_u) - 1\bigr) \le Q - 1 .
\end{equation}

\begin{claim}
For every set $\mathcal{A}$ of pairwise incomparable nodes, $\sum_{u \in \mathcal{A}} \chi(u)^{-1} \le 1$. Consequently such a set with $\chi(u) < k_*$ for all $u \in \mathcal{A}$ has fewer than $k_*$ elements.
\end{claim}

\begin{claimproof}
A node with a single child passes its value of $\chi$ to the child, and a node with $d \ge 2$ children gives each of them the value $d\,\chi(u)$. So the numbers $\chi(u')^{-1}$ over the children $u'$ of $u$ add up to at most $\chi(u)^{-1}$. By induction on the height, the sum of $\chi(u)^{-1}$ over any set of pairwise incomparable nodes below a node $v$ is at most $\chi(v)^{-1}$.
\end{claimproof}

\begin{claim}
For every node $u$, $\varpi(u) \le 16^{-\iota(u)} \prod_{a} f(d_a)^{-1}$, where the product runs over the proper ancestors $a$ of $u$ at which a branching into $d_a \ge 2$ children occurred, and $\prod_a d_a = \chi(u)$, $d_a < m_*$.
\end{claim}

\begin{claimproof}
A branching into $d_a \ge 2$ children of an $m$-form multiplies $\varpi$ by $f(m)^{-1} \le f(d_a)^{-1}$ and $\chi$ by $d_a$, with $d_a \le m < m_*$. Single children multiply $\varpi$ by a factor at most $1$ and keep $\chi$. Each increase of $\iota$ multiplies $\varpi$ by $f(l)^{-1/2} < 1/16$ by \cref{lem:bmd-gap}.
\end{claimproof}

\emph{Telescoping.} For a node $u$ processed by \ref{it:R3}, the choice of $h$ and the inequality $\ip{\abs{w}}{\xi_c} \le \norm{w}_{Z_{q_u - 1}}$ for $w \in \coo$ (as $\norm{\xi_c}_{Z_{q_u-1}}^* \le 1$) give
\[
\varpi(u)\norm{\zeta\mathbf{1}_{E_u}}_{Z_{q_u}} \le \varpi(u)\varepsilon'' + \sum_{u'} \varpi(u')\, \mathrm{val}(u') + \sum_{\text{side pieces } g \text{ of } u} \varpi(u) f(l)^{-1/2} \ip{\zeta}{g},
\]
where $u'$ runs over the children of $u$ (if there are none, the middle sum is empty), and $\mathrm{val}(u')$ is $\norm{\zeta\mathbf{1}_{E_{u'}}}_{Z_{q_{u'}}}$ for a node processed by \ref{it:R3} or a deep or single-block leaf, and the value for the other leaves. Indeed, in case \ref{it:R3b} with $m < m_*$, $\ip{\zeta\mathbf{1}_{E_u}}{h} = f(m)^{-1}\sum_{c \in C} \ip{\zeta\mathbf{1}_{E_u \cap \mathcal{I}_c}}{\xi_c} \le f(m)^{-1}\sum_{c \in C}\norm{\zeta\mathbf{1}_{E_u\cap \mathcal{I}_c}}_{Z_{q_u-1}}$, and case \ref{it:R3c} is the same after splitting off the side pieces. A node without children arises only when $d = 0$ in \ref{it:R3b} or $h\mathbf{1}_{E_u} = 0$ in \ref{it:R3c}. Then $\ip{\zeta\mathbf{1}_{E_u}}{h} = 0$, and the displayed inequality for $u$ reads $\varpi(u)\norm{\zeta\mathbf{1}_{E_u}}_{Z_{q_u}} \le \varpi(u)\varepsilon''$. The nodes processed by \ref{it:R3} with a fixed stage are pairwise incomparable and have $\chi < k_*$, so by the first claim there are fewer than $q k_*$ of them in total, and their errors add up to less than $q k_* \varepsilon'' = \varepsilon'$. Summing the displayed inequality over all nodes processed by \ref{it:R3}, including those without children, and cancelling, we obtain
\begin{equation}
\label{eq:bmd-ris-sum}
\norm{\zeta}_{Z_q} \le \varepsilon' + \Sigma_{\mathrm{deep}} + \Sigma_{\mathrm{single}} + \Sigma_{\mathrm{ord}} + \Sigma_{\mathrm{side}} + \Sigma_{\mathrm{long}},
\end{equation}
where each $\Sigma$ is the sum of $\varpi(u)\,\mathrm{val}(u)$ over the leaves of the indicated type (single-block and stage-zero leaves together in $\Sigma_{\mathrm{single}}$), and $\Sigma_{\mathrm{side}}$ is the sum of the weighted side pieces. The bounds for the five sums are summarized in \cref{tab:bmd-leaves}. The leaves form a set of pairwise incomparable nodes, and all leaves except the deep ones have $\chi < k_*$, so there are fewer than $k_*$ of them by the first claim.

\begin{table}[ht]
\centering
\small
\caption{The leaves of the expansion tree in the proof of \cref{prop:bmd-ris}.}
\label{tab:bmd-leaves}
\begin{tabular}{@{}lll@{}}
\toprule
type & source of the bound & total contribution \\
\midrule
deep & weights $\le f(m_*)^{-3/2}$, \cref{lem:bmd-Z}\ref{it:bz-split} & $\le \alpha\norm{\zeta}_Z$ \\
single-block, stage-zero & $\norm{z_r}_Z \le 1$ & $< k_*$ \\
ordinary ($m \ge m_*$) & \cref{lem:bmd-pairing} & $< 3k_* + 14(Q + k_*)/\log_2 Q$ \\
side pieces & \cref{lem:bmd-pairing}, weights $\le 16^{-(\iota(u)+1)}$ & $< \frac{1}{15}\bigl(3K_0 k_* + 14(Q + K_0 k_*)/\log_2 Q\bigr)$ \\
long special ($l \ge K_1$) & transition block, hypothesis \ref{it:ris-special} & $< 2k_* + \kappa Q$ \\
\bottomrule
\end{tabular}
\end{table}

\emph{Deep leaves.} The parent of a deep leaf $u$ was processed by \ref{it:R3}, so $\chi(u) < m_* k_* \le Q^{5/4}$. By the first claim the number $n_{\mathrm{deep}}$ of deep leaves is less than $Q^{5/4}$, so $f(n_{\mathrm{deep}}) < \frac54 f(Q)$, because $(Q + 1)^{5/4} > Q^{5/4} + 1$. Their sets are successive, so \cref{lem:bmd-Z}\ref{it:bz-split} gives $\sum_{u}\norm{\zeta\mathbf{1}_{E_u}}_Z \le \frac54 f(Q) \norm{\zeta}_Z$. The function $y \mapsto \log f(2^y)$ is concave, because its derivative $2^y/((2^y + 1)\log_2(2^y + 1))$ is nonincreasing by $\log(1 + t) \le t$, and it vanishes at $0$, so $\log f(2^y)/y$ is nonincreasing. Hence $\log f(d) \ge (\log_2 d/\log_2 m_*)\log f(m_*)$ for $2 \le d \le m_*$, and the second claim gives $\varpi(u) \le f(m_*)^{-\log_2 \chi(u)/\log_2 m_*} \le f(m_*)^{-3/2}$ for each deep leaf, because $\chi(u) \ge k_* = Q^{3/4} \ge m_*^{3/2}$ and $f(m_*) > 1$. As $\norm{\cdot}_{Z_{q_u}} \le \norm{\cdot}_Z$ and $f(m_*) > \frac12\log_2 Q$, we get $\Sigma_{\mathrm{deep}} \le \alpha \norm{\zeta}_Z$.

\emph{Single-block and stage-zero leaves.} A single-block leaf with $E_u \subseteq \Gamma_r$ has value at most $\norm{z_r}_Z \le 1$. A stage-zero leaf has value at most $\max_r \norm{z_r}_\infty \le 1$, since $\norm{\cdot}_\infty = \norm{\cdot}_{Z_0} \le \norm{\cdot}_Z$. As $\varpi \le 1$ and there are fewer than $k_*$ such leaves, $\Sigma_{\mathrm{single}} < k_*$.

\emph{Ordinary leaves.} The value of an ordinary leaf is $\ip{\zeta}{g}$ with $g = h\mathbf{1}_{E_u}$ for an ordinary $m$-form $h$ of stage $q_u - 1$ with $m \ge m_*$, so $f(m) > \frac12\log_2 Q$. If $g = 0$, the value is $0$, so assume $g \ne 0$. The nonzero restrictions of its pieces lie in $B_X^+(E)$ by \cref{lem:bmd-Z}\ref{it:bz-special} and the lattice property, and the span of $g$ is at most $\spn(E_u)$. \Cref{lem:bmd-pairing} (with $n = Q$ sets) gives $\ip{\zeta}{g} < 3 + 14\, \spn(E_u)/\log_2 Q$. Summing over fewer than $k_*$ leaves with $\varpi \le 1$ and using \eqref{eq:bmd-ris-span},
\[
\Sigma_{\mathrm{ord}} < 3k_* + \frac{14(Q - 1 + k_*)}{\log_2 Q}.
\]

\emph{Side pieces.} Fix $t \ge 0$ and let $\mathcal{U}_t$ be the set of nodes $u$ with $\iota(u) = t$ that were processed by \ref{it:R3}\ref{it:R3c} with $l \le K_0$. All children of such a node have $\iota(\cdot) = t + 1$, and $\iota(\cdot)$ never decreases along the tree, so $\mathcal{U}_t$ consists of pairwise incomparable nodes with $\chi < k_*$, and $\abs{\mathcal{U}_t} < k_*$. Each $u \in \mathcal{U}_t$ has fewer than $K_0$ side pieces, they are successive and contained in $E_u$, so all side pieces from $\mathcal{U}_t$ together are successive, fewer than $K_0 k_*$ in number, and their spans satisfy \eqref{eq:bmd-span}. A side piece $g_i\mathbf{1}_{E_u}$ ($i > i_1$) is the restriction of an ordinary $M_i$-form of stage $q_u - 1$, and by \cref{lem:bmd-Z}\ref{it:bz-special}, $M_i \ge 2^{10\, b(g_{i-1})^2}$ with $b(g_{i-1}) \ge b(g_{i_1}) \ge \min E_u \ge \log_2 Q$, so $M_i > Q$ and $f(M_i) > \frac12\log_2 Q$. By \cref{lem:bmd-pairing} each side piece $g$ has $\ip{\zeta}{g} < 3 + 14\, \spn(g)/\log_2 Q$, and its weight is $\varpi(u) f(l)^{-1/2} \le 16^{-(t+1)}$ by the second claim. Summing over $t \ge 0$,
\[
\Sigma_{\mathrm{side}} < \sum_{t \ge 0} 16^{-(t+1)}\Bigl(3K_0 k_* + \frac{14(Q + K_0k_*)}{\log_2 Q}\Bigr) = \frac{1}{15}\Bigl(3K_0 k_* + \frac{14(Q + K_0k_*)}{\log_2 Q}\Bigr).
\]

\emph{Long special leaves.} Let $u$ be such a leaf, with value $\ip{\zeta}{h\mathbf{1}_{E_u}}$ for a special $l$-form $h$ of stage $q_u - 1$ with $l \ge K_1$. Let $r^*$ be the least $r \in A(E_u)$ with $\max\Gamma_r + 1 \ge l$ (the \emph{transition block}), or $r^* = Q + 1$ if there is none. We split the value according to the blocks. If $r < r^*$ and $r \in A(E_u)$, then every point of $\Gamma_r$ is at most $l - 2$, so these blocks together contain fewer than $l$ points of $E_u$, at each of which $\zeta \le 1$ and $h < (400\, l^2\sqrt{f(l)})^{-1}$ by \cref{lem:bmd-Z}\ref{it:bz-special}. Their contribution is less than $1$. If $r^* \le Q$, the block $r^*$ contributes at most $\ip{z_{r^*}}{h} \le \norm{z_{r^*}}_Z\norm{h}_X \le 1$. If $r > r^*$, then $r \ge 2$ and $\max\Gamma_{r-1} + 1 \ge \max\Gamma_{r^*} + 1 \ge l \ge K_1$, so hypothesis \ref{it:ris-special} gives $\ip{z_r}{h\mathbf{1}_{E_u}} \le \ip{z_r}{h} \le \kappa$. There are at most $\spn(E_u) - 1$ such blocks. Summing over fewer than $k_*$ leaves and using \eqref{eq:bmd-ris-span}, $\Sigma_{\mathrm{long}} < 2k_* + \kappa Q$.

\emph{Conclusion.} Inserting the five bounds in \eqref{eq:bmd-ris-sum},
\[
\norm{\zeta}_{Z_q} < \varepsilon' + \alpha\norm{\zeta}_Z + \frac{16}{15}\cdot\frac{14\,Q}{\log_2 Q} + \kappa Q + R,
\qquad
R = 6k_* + \frac{14 k_*}{\log_2 Q} + \frac{3 K_0 k_*}{15} + \frac{14 K_0 k_*}{15\log_2 Q}.
\]
Since $K_0 \ge 2$, $R \le 9 K_0 k_* < 9\, Q^{7/8}$, and $9\,Q^{7/8} \le \frac{1}{15}\, Q/\log_2 Q$ because $135\log_2 Q \le Q^{1/8}$ for $\log_2 Q > 2^{1000}$. As $\frac{16}{15}\cdot 14 + \frac{1}{15} = 15$, this proves \eqref{eq:bmd-ris-goal}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:bmd}}{the theorem}}
\label{subsec:bmd-proof}

\begin{proof}[Proof of \cref{thm:bmd}]
Fix $s$, $M$ and $N_0$. Choose $j \ge 1$ with $Q = p_{2j} \ge M$, put $K_0 = p_{2j-1}$, $K_1 = p_{2j+1}$ and $K = MQ$. Then $Q \le K \le Q^2$, and $f(MQ) \le \log_2(Q^2 + 1) \le 2.0001\log_2 Q$. Let $\varepsilon = \eta = 1/100$, $n_{\mathrm{tail}} = \lceil 1200\max(1, \log f(M))\rceil$, and let $\ent(\lambda) = -\lambda\log\lambda - (1-\lambda)\log(1-\lambda)$ denote the binary entropy, which is increasing on $[0, \frac12]$. We write $V(T) = \sum_{i \in T} v_i$ for a finite set $T$ of indices. Since $(v_i)$ is a block sequence, $a(v_i) \ge i$.

\emph{Step 1: a sequence of subdivided blocks.} We construct finite sets of indices $U_1 < U_2 < \cdots$ in $(N_0, \infty)$ and integers $n_k$. Put $U_0 = \emptyset$, $\max\emptyset = 0$ and $b(u_0) = 0$. Suppose $U_1, \dots, U_{k-1}$ are constructed, with normalized sums $u_{k'} = V(U_{k'})/\norm{V(U_{k'})}_1$. Let
\[
n_k = \max\bigl(2^{16},\ n_{\mathrm{tail}},\ (b(u_{k-1}) + 1)^4\bigr), \qquad \tau_k = \frac{s}{MQ\, n_k},
\]
and choose $N_k \ge \max(N_0, \max U_{k-1}, \log_2 n_k, \log_2 Q)$ such that $\norm{v_i}_1 \le \tau_k/4$ for $i > N_k$. Since $\sum_i \norm{v_i}_1 = \infty$, we can cut $\{i : i > N_k\}$ into consecutive finite intervals $J_1 < J_2 < \cdots$, each being the shortest interval starting at the next index with $\norm{V(J_i)}_1 \ge \tau_k/2$. Then $\tau_k/2 \le \norm{V(J_i)}_1 < 3\tau_k/4$. Apply \cref{lem:bmd-subdivided} with $n = n_k$, $w_i = V(J_i)/\norm{V(J_i)}_1$, $\beta_i = \norm{V(J_i)}_1$ and $\rho = 3/2$. This is allowed since $a(w_1) > N_k \ge \log_2 n_k$. Let $U_k$ be the union of the $n_k$ selected intervals, $u_k = V(U_k)/\norm{V(U_k)}_1$, $\Gamma_k = \supp u_k$, and let $H_k^{\mathrm{in}}$, $x_k^{\mathrm{gl}}$ and $y_k^{\mathrm{in}}$ be the set $H$ and the vectors $x^{\mathrm{gl}}$, $y^{\mathrm{in}}$ given by the lemma. Then
\[
\frac{s}{2MQ} \le \norm{V(U_k)}_1 < \frac{3s}{4MQ}, \qquad u_k(\Gamma_k \setminus H_k^{\mathrm{in}}) \le \frac{12}{n_k} \le \frac{\eta}{\max(1, \log f(M))}.
\]
Moreover $\min\Gamma_k > N_k \ge \log_2 Q$, and $U_{k-1} < U_k$ for $k \ge 2$.

\emph{Step 2: selection.} Apply \cref{lem:bmd-stab} to $(u_k)$ with $K = MQ$ and $\varepsilon$, and select $k_1 < \dots < k_{MQ}$ with levels $W_0 = W_*, W_1, \dots, W_{MQ}$ by \cref{cor:bmd-select}. From now on we index the selected blocks by $r \in \{1, \dots, MQ\}$: we write $\tilde u_{r} = u_{k_r}$, $\tilde\Gamma_{r} = \Gamma_{k_r}$, $\tilde n_{r} = n_{k_r}$, $\tilde H_{r}^{\mathrm{in}} = H_{k_r}^{\mathrm{in}}$, $\tilde x_r^{\mathrm{gl}} = x_{k_r}^{\mathrm{gl}}$, $\tilde y_r^{\mathrm{in}} = y_{k_r}^{\mathrm{in}}$ and $\mu_r = \norm{V(U_{k_r})}_1$.
Because the numbers $b(u_k)$ increase with $k$ and $k_{r} - 1 \ge k_{r-1}$, we have
\begin{equation}
\label{eq:bmd-subdivision}
\tilde n_{r} \ge \bigl(b(u_{k_{r} - 1}) + 1\bigr)^4 \ge \bigl(\max\tilde\Gamma_{r-1} + 1\bigr)^4 \qquad (2 \le r \le MQ).
\end{equation}
Here $u_{k_r - 1}$ is the block with the original index $k_r - 1$, which need not be among the selected ones.
For $1 \le t \le M$ let $S_t = \{(t-1)Q + 1, \dots, tQ\}$ and $T_t = \bigcup_{r \in S_t} U_{k_{r}}$. Then $T_1 < \dots < T_M$ lie in $(N_0, \infty)$, and $V_t = V(T_t) = \sum_{r \in S_t}\mu_{r} \tilde u_{r}$ satisfies $s/(2M) \le \norm{V_t}_1 < 3s/(4M)$. It remains to bound $\dfc_I(V_1, \dots, V_M)$. Put $\bar\mu_t = \norm{V_t}_1$ and $\bar\mu = \sum_t \bar\mu_t$. All $\mu_{r}$ lie in $[s/(2MQ), 3s/(4MQ))$, so
\begin{equation}
\label{eq:bmd-ratio}
\max_{r \in S_t}\mu_{r} \le \frac32 \cdot \frac{\bar\mu_t}{Q}.
\end{equation}

\emph{Step 3: heads, tails and three-way factors.} Write $\tilde u_{r} = \tilde u_{r}^{\mathrm{h}} + \tilde u_{r}^{\mathrm{t}}$ with $\tilde u_{r}^{\mathrm{h}} = \tilde u_{r}\mathbf{1}_{\tilde H_{r}^{\mathrm{in}}}$ (the head) and $\tilde u_{r}^{\mathrm{t}} = \tilde u_{r}\mathbf{1}_{\tilde\Gamma_{r}\setminus \tilde H_{r}^{\mathrm{in}}}$ (the tail). (The sets $H_r$ of \cref{cor:bmd-select} for the outer selection are not used.) By Step 1, $\norm{\tilde u_{r}^{\mathrm{t}}}_1 \le \eta/\max(1, \log f(M)) < 1$, so the heads are nonzero. Let $\hat x_{k_r}$ and $x_{r}^*$ be the maximizers of $\omega_{W_*}(\tilde u_{r}; K)$ and $\omega_{W_{r-1}}(\tilde u_{r}; K)$, as in \cref{lem:bmd-stab} and \cref{cor:bmd-select}, and put
\[
\bar x_{r} = \tfrac13\bigl(x_{r}^* + \tilde x_{r}^{\mathrm{gl}} + \hat x_{k_r}\bigr),
\qquad
\bar y_{r} = \tilde u_{r}^{\mathrm{h}}/\bar x_{r},
\qquad
z_{r} = \tfrac13 \bar y_{r} .
\]
The three summands of $\bar x_{r}$ lie in $\mathcal{B}_{W_{r-1}}(\tilde\Gamma_{r}; K)$: the first by definition, the second because it lies in $B_X^+(\tilde\Gamma_{r})$, and the third because $W_* \le W_{r-1}$. Hence $\bar x_{r} \in \mathcal{B}_{W_{r-1}}(\tilde\Gamma_{r};K)$, and $\bar x_{r}$ is positive on $\tilde\Gamma_{r}$. Each summand gives one property.

\begin{claim}
For $1 \le r \le MQ$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:cl-a} $\norm{z_{r}}_Z \le 1$ and $d_w(z_{r}) \le \gamma_w(K)^{-1}$ for $0 \le w \le W_{r-1}$;
\item\label{it:cl-b} $\ip{z_{r}}{h} \le \kappa = 193/\sqrt{f(K_1)}$ for every $q \ge 0$, every $l \in \cP_1$ with $K_1 \le l \le \max\tilde\Gamma_{r-1} + 1$ and every special $l$-form $h$ of stage $q$ (for $r \ge 2$);
\item\label{it:cl-c} $\ip{\tilde u_{r}^{\mathrm{h}}}{\log\bar x_{r} - \log\hat x_{k_r}} \le 3\varepsilon + \eta\log 3$.
\end{enumerate}
\end{claim}

\begin{claimproof}
\ref{it:cl-a} Since $\bar x_{r} \ge x_{r}^*/3$, we have $0 \le z_{r} \le \tilde u_{r}/x_{r}^*$, which is the vector $y_r$ of \cref{cor:bmd-select} for the outer selection, and the bounds follow from \cref{cor:bmd-select}\ref{it:sel-dual}, because $\norm{\cdot}_Z$ is a lattice norm and $d_w$ is monotone on $\coop$.

\ref{it:cl-b} Since $\bar x_{r} \ge \tilde x_{r}^{\mathrm{gl}}/3$, \cref{lem:bmd-subdivided}\ref{it:sub-dom} with $\rho = 3/2$ gives $z_{r} \le \tilde u_{r}/\tilde x_{r}^{\mathrm{gl}} \le 12\,(f(\tilde n_{r})/\tilde n_{r})\, \tilde y_{r}^{\mathrm{in}}$ on $\tilde H_{r}^{\mathrm{in}}$, and $z_{r}$ vanishes off $\tilde H_{r}^{\mathrm{in}}$. By \eqref{eq:bmd-subdivision}, $l \le \max\tilde\Gamma_{r-1}+1 \le \tilde n_{r}^{1/4}$. \Cref{lem:bmd-subdivided}\ref{it:sub-special} with $c_{\mathrm{dom}} = 12$ gives $\ip{z_{r}}{h} \le 193/\sqrt{f(l)} \le \kappa$.

\ref{it:cl-c} Since $\bar x_{r}$ belongs to the body $\mathcal{B}_{W_{r-1}}(\tilde\Gamma_{r};K)$, the choice of $k_{r}$ in \cref{cor:bmd-select} and \cref{lem:bmd-stab}\ref{it:bs-low} give
\[
\ip{\tilde u_{r}}{\log\bar x_{r}} \le I(\tilde u_{r}) + \omega_{W_{r-1}}(\tilde u_{r};K) \le I(\tilde u_{r}) + \omega_* + \varepsilon,
\qquad
\ip{\tilde u_{r}}{\log\hat x_{k_r}} \ge I(\tilde u_{r}) + \omega_* - 2\varepsilon.
\]
Moreover $\bar x_{r} \ge \hat x_{k_r}/3$, so $\ip{\tilde u_{r}^{\mathrm{t}}}{\log\hat x_{k_r} - \log\bar x_{r}} \le \norm{\tilde u_{r}^{\mathrm{t}}}_1\log 3 \le \eta\log 3$. Adding, $\ip{\tilde u_{r}^{\mathrm{h}}}{\log\bar x_{r} - \log\hat x_{k_r}} = \ip{\tilde u_{r}}{\log\bar x_{r} - \log\hat x_{k_r}} + \ip{\tilde u_{r}^{\mathrm{t}}}{\log\hat x_{k_r} - \log\bar x_{r}} \le 3\varepsilon + \eta\log 3$.
\end{claimproof}

\emph{Step 4: the group estimate.} Fix $t$ and put $\Xi_t = \sum_{r \in S_t}\bar y_{r}$. The vectors $z_{r}$, $r \in S_t$, satisfy the hypotheses of \cref{prop:bmd-ris} with the sets $\tilde\Gamma_{r}$ and levels $W_{r}$ ($r \in S_t$), by the claim, by $\min\tilde\Gamma_{r} \ge \log_2 Q$, and by the choice of the $W_{r}$ in \cref{cor:bmd-select}. Here the vectors are reindexed by $1, \dots, Q$ within $S_t$. Since $S_t$ consists of consecutive indices, every $r \in S_t$ other than the first keeps the same preceding set $\tilde\Gamma_{r-1}$ and level $W_{r-1}$ as in the whole sequence, and conditions \ref{it:ris-octave} and \ref{it:ris-special} of \cref{prop:bmd-ris} involve only the preceding vector and are not imposed on the first one. So the hypotheses survive the passage to $S_t$. Since $2\kappa Q \le Q/\log_2 Q$ by \cref{lem:bmd-gap}, the proposition gives
\[
\norm{\Xi_t}_Z = 3\Bigl\lVert\sum_{r \in S_t} z_{r}\Bigr\rVert_Z \le \frac{51\, Q}{\log_2 Q}.
\]
Let $V_t^{\mathrm{h}} = \sum_{r \in S_t}\mu_{r}\tilde u_{r}^{\mathrm{h}}$ and $\bar\mu_t^{\mathrm{h}} = \norm{V_t^{\mathrm{h}}}_1 \ge (1 - \eta)\bar\mu_t$. On $\tilde H_{r}^{\mathrm{in}}$ we have $V_t^{\mathrm{h}} = \mu_{r}\bar x_{r}\bar y_{r} \le \bar x_{r} \cdot \bigl(\max_{S_t}\mu\bigr) \Xi_t$. The factor inequality (\cref{lem:factor-ineq}) with $\phi = \bar x_{r}$ on $\tilde H_{r}^{\mathrm{in}}$ and $w = (\max_{S_t}\mu)\, \Xi_t$, together with \eqref{eq:bmd-ratio}, gives
\begin{equation}
\label{eq:bmd-upper}
I(V_t^{\mathrm{h}}) \le \sum_{r \in S_t}\mu_{r}\ip{\tilde u_{r}^{\mathrm{h}}}{\log\bar x_{r}} + \bar\mu_t^{\mathrm{h}}\log\frac{76.5}{(1-\eta)\log_2 Q}.
\end{equation}

\emph{Step 5: the gluing estimate.} By \cref{cor:bmd-select}\ref{it:sel-glue} there is $x^{\mathrm{h}} \in B_X^+$ with $x^{\mathrm{h}} \ge \hat x_{k_r}/(2f(MQ))$ on $\tilde\Gamma_{r}$ for every $r$. Hence, with $V^{\mathrm{h}} = \sum_t V_t^{\mathrm{h}}$ and $\bar\mu^{\mathrm{h}} = \norm{V^{\mathrm{h}}}_1$,
\begin{equation}
\label{eq:bmd-lower}
\ip{V^{\mathrm{h}}}{\log x^{\mathrm{h}}} \ge \sum_{r=1}^{MQ}\mu_{r}\ip{\tilde u_{r}^{\mathrm{h}}}{\log\hat x_{k_r}} - \bar\mu^{\mathrm{h}}\log\bigl(2f(MQ)\bigr).
\end{equation}

\emph{Step 6: tails, and the end of the proof.} Let $A$ be the union of the sets $\tilde H_{r}^{\mathrm{in}}$, so that $V_t^{\mathrm{h}} = V_t\mathbf{1}_A$, and let $\lambda = 1 - \bar\mu^{\mathrm{h}}/\bar\mu$ be the proportion of mass in the tails. By Step 1, $\lambda\log f(M) \le \eta$ and $\lambda \le \eta \le \frac12$. By \ref{it:K2}, the first inequality of~\cite[Lemma~3.3]{Kalton1995}, applied to the successive vectors $V_t/\bar\mu$ and the set $A$, and homogeneity give $\dfc_I(V_1, \dots, V_M) \le \dfc_I(V_1^{\mathrm{h}}, \dots, V_M^{\mathrm{h}}) + \bar\mu\bigl(\lambda\log f(M) + \ent(\lambda)\bigr)$. Since $I(V^{\mathrm{h}}) \ge \ip{V^{\mathrm{h}}}{\log x^{\mathrm{h}}}$ and $\ent$ is increasing on $[0, \frac12]$, combining this with \eqref{eq:bmd-upper}, \eqref{eq:bmd-lower} and part \ref{it:cl-c} of the claim gives
\begin{align*}
\dfc_I(V_1, \dots, V_M)
&\le \sum_t I(V_t^{\mathrm{h}}) - \ip{V^{\mathrm{h}}}{\log x^{\mathrm{h}}} + \eta\bar\mu + \ent(\eta)\bar\mu \\
&\le \sum_{r}\mu_{r}\ip{\tilde u_{r}^{\mathrm{h}}}{\log\bar x_{r} - \log\hat x_{k_r}} + \bar\mu^{\mathrm{h}}\log\frac{153\, f(MQ)}{(1-\eta)\log_2 Q} + (\eta + \ent(\eta))\bar\mu \\
&\le \bar\mu\Bigl(3\varepsilon + \eta\log 3 + \log\frac{153 \cdot 2.0001}{0.99} + \eta + \ent(\eta)\Bigr).
\end{align*}
In the last step we used $\bar\mu^{\mathrm{h}} \le \bar\mu$, which is allowed because the logarithm is positive. With $\varepsilon = \eta = 1/100$ we have $3\varepsilon + \eta\log 3 + \eta + \ent(\eta) < 0.03 + 0.011 + 0.01 + 0.057 < 0.11$ and $\log(153 \cdot 2.0001/0.99) < \log 310 < 5.74$. Hence $\dfc_I(V_1, \dots, V_M) < 5.85\,\bar\mu \le 6\norm{V_1 + \dots + V_M}_1$, which proves \cref{thm:bmd}.
\end{proof}

\appendix
\crefalias{section}{appendix}
\section{Lacunary sections}
\label{app:lacunary}

The theorem of Kechris quoted in the introduction gives more than a countable section. Every Borel action of a locally compact Polish group admits a complete Borel section that is lacunary with respect to a single neighbourhood of the identity. In this appendix we show that, for abelian Polish groups, this stronger property does characterize local compactness (\cref{thm:lacunary}). The weaker property, in which the neighbourhood is allowed to vary from one part of the section to another, follows from $\EC(G)$ by a theorem of Greb\'ik, so the groups $Y/D$ with $D$ discrete and $\pi(D)$ dense separate lacunary from $\sigma$-lacunary sections (\cref{cor:lacunary-kalton}). Nothing in this appendix is used in the rest of the paper.

Let $G$ be a Polish group with identity element $1$ and let $X$ be a Borel $G$-space.

\begin{definition}[label=def:lacunary]
Let $U$ be an open neighbourhood of $1$ in $G$. A set $S\subseteq X$ is \emph{$U$-lacunary} if $(U\cdot s)\cap S=\{s\}$ for every $s\in S$. A set is \emph{lacunary} if it is $U$-lacunary for some open neighbourhood $U$ of $1$, and \emph{$\sigma$-lacunary} if it is a countable union of lacunary Borel sets. A \emph{complete section} is a set that meets every orbit.
\end{definition}

The neighbourhoods that witness the lacunarity of the pieces of a $\sigma$-lacunary set may be different. Every Borel $G$-space of a locally compact Polish group $G$ admits a lacunary complete Borel section (see~\cite[Theorem~1.1 and Corollary~1.2]{Kechris1992}), and a lacunary set, hence also a $\sigma$-lacunary set, meets every orbit in a countable set~\cite[p.~283]{Kechris1992}.

By a theorem of Greb\'ik, if $X$ is a Polish $G$-space such that $E_G^X$ is essentially countable, then $X$ admits a $\sigma$-lacunary complete Borel section~\cite[Theorem~0.1]{Grebik2020}. Together with the theorem of Becker and Kechris (\cref{sec:actions-background}), it shows that if $G$ has property $\EC(G)$, then every Borel $G$-space admits a $\sigma$-lacunary complete Borel section. For a dichotomy describing $\sigma$-lacunarity of actions of groups with a compatible two-sided invariant metric, see Miller~\cite{Miller2020}. By \cref{thm:main}, the existence of $\sigma$-lacunary complete Borel sections for all Borel actions of a Polish group does not imply that the group is locally compact. The situation is different when a single neighbourhood is required.

\begin{theorem}[store=thm-lacunary,label=thm:lacunary]
For an abelian Polish group $G$ the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G$ is locally compact;
\item every Borel $G$-space admits a lacunary complete Borel section;
\item every Polish $G$-space $X$ such that the action is free and $E_G^X$ is Borel bireducible with $E_0$ admits a lacunary complete Borel section.
\end{enumerate}
\end{theorem}

Here two equivalence relations are \emph{Borel bireducible} if each is Borel reducible to the other, and $E_0$ is the equivalence relation on $2^\N$ given by $x\mathrel{E_0}y$ if and only if $x_m=y_m$ for all but finitely many $m$. The implication from (i) to (ii) is the theorem of Kechris, and (iii) is a special case of (ii). For the remaining implication we build, for a non-locally compact group $G$ and each $\varepsilon>0$, a free Borel $G$-space in which the orbits are indexed by the classes of $E_0$ and in which changing one coordinate of $x\in 2^\N$ corresponds to acting by an element of $G$ whose distance from $0$ is less than $\varepsilon$ and bounded away from $0$. A Baire category argument then shows that no lacunary set at scale $\varepsilon$ can meet all orbits.

For abelian groups we use additive notation, as in \cref{sec:actions}, so that the identity element is $0$. Throughout the proof $d$ is a compatible invariant metric on $G$, and $B(r)=\{g\in G : d(0,g)<r\}$. The metric $d$ is complete~\cite[Corollary~1.2.2]{BeckerKechris1996}.

Let $\Gamma$ be the group of all finitely supported sequences in $\{0,1\}^\N$ with coordinatewise addition modulo $2$. It acts freely on $2^\N$ by coordinatewise addition modulo $2$, written $(\gamma,x)\mapsto\gamma+x$, and the orbit equivalence relation of this action is $E_0$. We write $e_m\in\Gamma$ for the sequence whose only nonzero coordinate is the $m$-th one, and $p\colon 2^\N\times G\to 2^\N$ for the projection to the first coordinate.

\begin{lemma}[label=lem:lacunary-space]
Let $G$ be a non-locally compact abelian Polish group and let $\varepsilon>0$. There are $r_0\in(0,\varepsilon/16]$ and a map $c\colon\Gamma\times 2^\N\to G$ with the following properties.
\begin{enumerate}[label=\textup{(L\arabic*)}]
\item\label{it:lac-cont} For every $\gamma\in\Gamma$ the map $x\mapsto c(\gamma,x)$ is continuous.
\item\label{it:lac-cocycle} For all $\gamma,\gamma'\in\Gamma$ and $x\in 2^\N$ we have $c(\gamma+\gamma',x)=c(\gamma,\gamma'+x)+c(\gamma',x)$.
\item\label{it:lac-far} For all $\gamma\in\Gamma\setminus\{0\}$ and $x\in 2^\N$ we have $d(0,c(\gamma,x))\ge 2r_0$.
\item\label{it:lac-small} For all $m\in\N$ and $x\in 2^\N$ we have $d(0,c(e_m,x))<\varepsilon/4$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $d$ is complete and the closure of $B(\varepsilon/4)$ is not compact, $B(\varepsilon/4)$ is not totally bounded, so it contains a sequence $(v_i)$ with $d(v_i,v_j)\ge\zeta$ for all $i\ne j$, for some $\zeta>0$. Put $r_0=\min(\zeta/4,\varepsilon/16)$, so that $d(v_i,v_j)\ge 4r_0$ for $i\ne j$. An open ball of radius $2r_0$ contains at most one of the points $v_i$. We can therefore choose recursively points $w_m$ ($m\in\N$) among the $v_i$ so that
\begin{equation}
\label{eq:lac-separation}
d\Bigl(w_m,\ \sum_{k<m}\delta_kw_k\Bigr)\ge 2r_0\qquad\text{for all } m\in\N \text{ and all } \delta_k\in\{-1,0,1\}\ (k<m),
\end{equation}
because at each step only finitely many balls have to be avoided. For $\gamma\in\Gamma$ and $x\in 2^\N$ put
\[
c(\gamma,x)=\sum_{m}\bigl((\gamma+x)_m-x_m\bigr)\,w_m ,
\]
where the coordinates $(\gamma+x)_m,x_m\in\{0,1\}$ are regarded as integers. The coefficient of $w_m$ is $\pm1$ if $\gamma_m=1$ and $0$ otherwise. So the sum is finite and depends only on $\gamma$ and on the coordinates $x_m$ with $\gamma_m=1$, which gives \ref{it:lac-cont}. The identity \ref{it:lac-cocycle} holds because the coefficients telescope. For \ref{it:lac-far}, let $m$ be the largest index with $\gamma_m=1$. Then $c(\gamma,x)=\eta w_m+q$ with $\eta\in\{-1,1\}$ and $q=\sum_{k<m}\delta_kw_k$ for some $\delta_k\in\{-1,0,1\}$. By the invariance and the symmetry of $d$ we get $d(0,\eta w_m+q)=d(-\eta q,w_m)$, which is at least $2r_0$ by~\eqref{eq:lac-separation}. Finally, $c(e_m,x)=\pm w_m$ and $w_m\in B(\varepsilon/4)$, which gives \ref{it:lac-small}.
\end{proof}

For each $\varepsilon>0$ fix $r_0$ and $c$ as in \cref{lem:lacunary-space}. The next step is the construction of a Borel $G$-space $T=T_\varepsilon$. It is the standard Mackey action induced by the cocycle $c$; the new point is the choice of $c$ in \cref{lem:lacunary-space}. Let $M=2^\N\times G$. By \ref{it:lac-cont} and \ref{it:lac-cocycle}, the group $\Gamma$ acts on $M$ by the homeomorphisms
\[
\gamma\cdot(x,h)=\bigl(\gamma+x,\ h-c(\gamma,x)\bigr).
\]
By \ref{it:lac-cocycle} and \ref{it:lac-far}, distinct points of a $\Gamma$-orbit have second coordinates at distance at least $2r_0$. Fix a dense sequence $(k_j)$ in $G$ and let $U_j=2^\N\times(k_j+B(r_0))$. These open sets cover $M$, and each of them contains at most one point of each $\Gamma$-orbit. Hence
\[
T=\bigcup_j\Bigl(U_j\setminus\bigcup_{i<j}\Gamma\cdot U_i\Bigr)
\]
is a Borel set meeting every $\Gamma$-orbit in exactly one point, and the map $\tau\colon M\to T$ sending a point to the point of $T$ in its $\Gamma$-orbit is Borel, since $\tau(w)=\gamma\cdot w$ on the Borel set $(-\gamma)\cdot T$. The action $g\cdot(x,h)=(x,g+h)$ of $G$ on $M$ commutes with that of $\Gamma$, so $g*z=\tau(g\cdot z)$ ($g\in G$, $z\in T$) defines a Borel action of $G$ on $T$. Since $g*(x,h)$ is the point of $T$ in the $\Gamma$-orbit of $(x,g+h)$, for $(x,h),(y,h')\in T$ and $g\in G$ we have
\begin{equation}
\label{eq:lac-orbit}
g*(x,h)=(y,h')\iff\text{there is }\gamma\in\Gamma\text{ with } y=\gamma+x \text{ and } g=h'-h+c(\gamma,x).
\end{equation}
By~\eqref{eq:lac-orbit} and $c(0,x)=0$, the action is free, and two points $z,z'\in T$ lie in the same orbit if and only if $p(z)\mathrel{E_0}p(z')$. So $E_G^T$ is Borel, $p$ restricted to $T$ is a Borel reduction of $E_G^T$ to $E_0$, and $x\mapsto\tau(x,0)$ is a Borel reduction of $E_0$ to $E_G^T$. Thus $E_G^T$ is Borel bireducible with $E_0$.

\begin{lemma}[label=lem:lacunary-meager]
Let $S\subseteq T_\varepsilon$ be a $B(\varepsilon)$-lacunary Borel set. Then the set of all $x\in 2^\N$ for which there is $s\in S$ with $p(s)\mathrel{E_0}x$ is meager. In particular, $S$ is not a complete section.
\end{lemma}

\begin{proof}
Let $A$ be this set. The set $R=\{(x,s)\in 2^\N\times S : p(s)\mathrel{E_0}x\}$ is Borel, and for each $x$ the section $R_x$ is the intersection of $S$ with a single orbit, as shown above. This section is countable, because $S$ is lacunary. By the Lusin--Novikov theorem~\cite[Theorem~18.10]{Kechris1995}, $A$ is Borel and there is a Borel map $\sigma\colon A\to S$ with $p(\sigma(x))\mathrel{E_0}x$ for all $x\in A$.

For $x\in A$ write $\sigma(x)=(y,h)$, let $\gamma\in\Gamma$ be the element with $\gamma+y=x$, and put $t(x)=h-c(\gamma,y)$. Then $(x,t(x))=\gamma\cdot\sigma(x)$, so that $\sigma(x)=\tau(x,t(x))$. The map $t\colon A\to G$ is Borel by \ref{it:lac-cont}, since $\Gamma$ is countable.

We claim that $d(t(e_m+x),t(x))\ge r_0$ whenever $m\in\N$ and both $x$ and $e_m+x$ lie in $A$. Suppose that this fails for some $m$ and $x$, and put $x'=e_m+x$ and $g=t(x')-t(x)+c(e_m,x)$. Since $(x',t(x'))=e_m\cdot(x,t(x')+c(e_m,x))=e_m\cdot\bigl(g\cdot(x,t(x))\bigr)$, we get
\[
\sigma(x')=\tau\bigl(x',t(x')\bigr)=\tau\bigl(g\cdot(x,t(x))\bigr)=g*\tau\bigl(x,t(x)\bigr)=g*\sigma(x).
\]
By \ref{it:lac-far}, \ref{it:lac-small} and the invariance of $d$,
\[
d(0,g)\ge d(0,c(e_m,x))-d(t(x'),t(x))>2r_0-r_0>0
\quad\text{and}\quad
d(0,g)<\frac{\varepsilon}{4}+r_0<\varepsilon .
\]
Thus $g\in B(\varepsilon)$ and $g\ne0$. Since the action is free, $g*\sigma(x)\ne\sigma(x)$, and both points lie in $S$. This contradicts the $B(\varepsilon)$-lacunarity of $S$.

Suppose now that $A$ is not meager. Cover $G$ by countably many open sets $O_j$ of diameter less than $r_0$. One of the Borel sets $A_j=t^{-1}(O_j)$ is not meager, so it is comeager in a basic clopen set $N_u=\{x\in 2^\N : x \text{ extends } u\}$ for some finite binary sequence $u$. Take $m$ larger than the length of $u$. The map $x\mapsto e_m+x$ is a homeomorphism of $N_u$ onto itself, so $A_j\cap(e_m+A_j)$ is comeager in $N_u$ and in particular nonempty. For $x$ in this set both $t(x)$ and $t(e_m+x)$ lie in $O_j$, which contradicts the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:lacunary}]
It remains to show that (iii) implies (i). Suppose that $G$ is not locally compact. For each $n\ge1$ let $T_n=T_{1/n}$ be the Borel $G$-space constructed above for $\varepsilon=1/n$, and let $X$ be the disjoint union of the spaces $T_n$. It is a Borel $G$-space with a free action. Interleaving $p(z)$, for $z\in T_n$, with a fixed tag $a^{(n)}\in 2^\N$, where the tags are pairwise $E_0$-inequivalent, gives a Borel reduction of $E_G^X$ to $E_0$, so $E_G^X$ is Borel. Conversely, $E_0\leB E_G^{T_1}$, as shown above, and hence $E_0\leB E_G^X$, since $T_1$ is an invariant Borel subset of $X$. By the theorem of Becker and Kechris we may regard $X$ as a Polish $G$-space.

Suppose that $S\subseteq X$ is a $U$-lacunary complete Borel section for some open neighbourhood $U$ of $0$. Choose $n$ with $B(1/n)\subseteq U$. Then $S\cap T_n$ is a $B(1/n)$-lacunary Borel subset of $T_n$ that meets every orbit of $T_n$, which contradicts \cref{lem:lacunary-meager}. Hence $X$ witnesses the failure of (iii).
\end{proof}

\begin{corollary}[label=cor:lacunary-kalton]
Let $D$ be a discrete subgroup of Kalton's space $Y$ such that $\pi(D)$ is dense in $\ell^1$, and let $G=Y/D$. Every Borel $G$-space admits a $\sigma$-lacunary complete Borel section. There is a Polish $G$-space with a free action and with an orbit equivalence relation Borel bireducible with $E_0$ that admits no lacunary complete Borel section.
\end{corollary}

\begin{proof}
By \cref{thm:main}, $G$ is a non-locally compact abelian Polish group with property $\EC(G)$. Apply the theorem of Greb\'ik, as explained before \cref{thm:lacunary}, and \cref{thm:lacunary}.
\end{proof}

\begin{remark}[label=rem:lacunary-sin]
The three conditions of \cref{thm:lacunary} are equivalent for every Polish group $G$ that admits a compatible two-sided invariant metric $d$. The proof is analogous, with the following changes. Put $\varphi_N(x)=w_1^{x_1}w_2^{x_2}\cdots w_N^{x_N}$ and $c(\gamma,x)=\varphi_N(\gamma+x)\varphi_N(x)^{-1}$, where $N$ is any index such that $\gamma_m=0$ for $m>N$, and the indexing starts at $1$. This does not depend on $N$: for $N'>N$, the points $\gamma+x$ and $x$ agree beyond $N$, so $\varphi_{N'}(\gamma+x)$ and $\varphi_{N'}(x)$ are obtained from $\varphi_N(\gamma+x)$ and $\varphi_N(x)$ by multiplying on the right by the same element $w_{N+1}^{x_{N+1}}\cdots w_{N'}^{x_{N'}}$, which cancels in $\varphi_{N'}(\gamma+x)\varphi_{N'}(x)^{-1}$. It satisfies $c(\gamma+\gamma',x)=c(\gamma,\gamma'+x)\,c(\gamma',x)$. The group $\Gamma$ acts on $2^\N\times G$ by $\gamma\cdot(x,h)=(\gamma+x,h\,c(\gamma,x)^{-1})$ and $G$ acts by $g\cdot(x,h)=(x,gh)$. The element $c(e_m,x)$ is a conjugate of $w_m$ or of $w_m^{-1}$, and for $\gamma\ne0$ with largest nonzero coordinate $m$ the element $c(\gamma,x)$ has the form $a\,w_m^{\pm1}b^{-1}$ with $a,b\in\{\varphi_{m-1}(y) : y\in 2^\N\}$. Since $d$ is two-sided invariant, $d(1,a\,w_m b^{-1})=d(a^{-1}b,w_m)$ and $d(1,a\,w_m^{-1}b^{-1})=d(b^{-1}a,w_m)$. Accordingly, in~\eqref{eq:lac-separation} the point $w_m$ is chosen at distance at least $2r_0$ from the finitely many elements $a^{-1}b$ with $a,b\in\{\varphi_{m-1}(y) : y\in 2^\N\}$. In the proof of \cref{lem:lacunary-meager} the translating element is $g=t(e_m+x)\,c(e_m,x)\,t(x)^{-1}$. It satisfies $\sigma(e_m+x)=g*\sigma(x)$ and, by the two-sided invariance of $d$,
\[
\abs{d(1,g)-d\bigl(1,c(e_m,x)\bigr)}\le d\bigl(t(e_m+x),t(x)\bigr),
\]
which gives the two bounds on $d(1,g)$ used there.
\end{remark}

\end{document}